\documentclass[11pt]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{
  pdftitle={Algebraic Limit Cycles and Local Cyclicity in Reversible Cubic Chemical Systems},
  pdfauthor={Kerem Kat},
  pdfsubject={Two algebraic limit cycles, three basins of attraction and a cubic center of cyclicity ten},
  pdfkeywords={chemical reaction networks, mass-action kinetics, algebraic limit cycles, local cyclicity, reversible realization, Darboux polynomials}
}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Rpos}{\mathbb{R}_{>0}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\abs}[1]{\left|#1\right|}

\title{Algebraic Limit Cycles and Local Cyclicity\\in Reversible Cubic Chemical Systems}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\url{https://orcid.org/0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a family of reversible two-species mass-action systems
with at most three molecules on each side of every reaction. An
attracting circle and a repelling cubic oval in the positive quadrant
are the only nonconstant periodic orbits in the real plane. Both
are hyperbolic, giving \(W^a(3)\ge2\). A scalar comparison excludes
other periodic orbits. We determine the three basins of attraction
and prove that the count and basin partition persist under small
cubic perturbations. A reversible path attains the minimum of nine
complexes over affine placements of the original family. A separate
two-cycle example has integer rates from \(190\) to \(59\,170\).

Even a directed trimolecular network has at most one positive
elliptical limit cycle. For any planar cubic field, three algebraic
limit cycles require invariant curves of total reduced degree at
least five. At equality they lie on a single quintic with one of
three configurations of cusps.

Allowing cycles without prescribed algebraic equations, we obtain
ten nested hyperbolic cycles on a circuit of ten reversible pairs.
The limiting center has local cyclicity exactly ten under arbitrary
cubic perturbations. A second construction gives simultaneous nests
of seven and two cycles.
\end{abstract}



\setcounter{tocdepth}{1}
\tableofcontents

\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Principal results & Theorem & Page\\
\midrule
Global count and inner basin & \ref{thm:family-global} & \pageref{thm:family-global}\\
The saddle and the two exterior basins & \ref{thm:principal-saddle-portrait} & \pageref{thm:principal-saddle-portrait}\\
Lower bound of nine complexes & \ref{thm:nine-complex-lower} & \pageref{thm:nine-complex-lower}\\
Integer rates and separated cycles & \ref{thm:conditioned-integer-clock} & \pageref{thm:conditioned-integer-clock}\\
Two paths with seven reversible pairs & \ref{thm:seven-reversible} & \pageref{thm:seven-reversible}\\
At most one positive elliptical cycle & \ref{thm:three-conic-exclusion} & \pageref{thm:three-conic-exclusion}\\
Degree bound for three algebraic cycles & \ref{thm:overview-three} & \pageref{thm:overview-three}\\
Ten nested cycles and exact local cyclicity & \ref{thm:chemical-ten} & \pageref{thm:chemical-ten}\\
Two simultaneous nests of seven and two & \ref{thm:paired-centers} & \pageref{thm:paired-centers}\\
\bottomrule
\end{tabular}
\end{center}

\section{Introduction}

Can a reversible two-species mass-action system sustain two algebraic
limit cycles in the positive quadrant if each side of every reaction
contains at most three molecules?
The answer is yes, but the cycles cannot both be ellipses.
We construct a circle and a cubic oval and show that they exhaust
the periodic orbits in the real plane.

A two-species mass-action system is a planar polynomial differential
equation. The molecularity of a complex \(iX+jY\) is \(i+j\).
An \(n\)-molecular network bounds the molecularity of both reactants
and products by \(n\). We allow the zero complex \(\varnothing\),
so our network can have inflows and outflows. A network is
\emph{reversible} if each reaction has its reverse, and \emph{weakly
reversible} if each reaction belongs to a directed cycle.
An algebraic limit cycle is an isolated periodic orbit that is a
closed connected component of a real algebraic curve.

\subsection{Main results}

\begin{theorem}[Two cycles and three basins]\label{thm:overview-clock}
There is a family of reversible trimolecular systems, affine in the
parameter \(s\in[-1/25000,1/25000]\), with exactly two nonconstant
periodic orbits in the real plane. They are nested, positive and
hyperbolic. The inner cubic oval repels and bounds the basin of a
stable focus. Outside it, the stable manifold of a saddle separates
the basins of the attracting circle and a stable node. The same ten
reversible pairs suffice for every \(s\), and no reversible trimolecular
realization of any of these fields in the given coordinates uses fewer.
\end{theorem}

The construction and its minimality are proved in
Section~\ref{sec:two-cycle-witness}. The global assertions are
Theorems~\ref{thm:family-global} and~\ref{thm:principal-saddle-portrait}.
The count and basin partition persist in an open neighborhood in
cubic coefficient space (Corollary~\ref{cor:principal-open-count}).
In fact the whole-plane dynamics described here holds for
\(-1/10\le s\le2/5\). The interval of chemical realization depends
on the placement. In rational coordinates it is determined exactly
by two source coefficients (Theorem~\ref{thm:rational-chemical-interval}).
Theorem~\ref{thm:nine-complex-path} realizes the same dynamics on a
connected path with eight reversible pairs. No affine placement
in the original parameter interval uses fewer complexes or fewer
connected reversible pairs (Theorem~\ref{thm:nine-complex-lower}).
Changing the speed outside that interval lets us realize the same
two curves on two disjoint paths with seven reversible pairs in all
(Theorem~\ref{thm:seven-reversible}). Changing the geometry as well
gives a connected integer example with logarithmic multipliers
below \(-3/8\) and above \(11/200\)
(Theorem~\ref{thm:conditioned-integer-clock}).

\begin{theorem}[Sharp ellipse bound]\label{thm:overview-ellipses}
Every two-species trimolecular mass-action system has at most one
elliptical limit cycle in the open positive quadrant. This bound
holds for directed networks and is attained by a reversible network.
\end{theorem}

Section~\ref{sec:two-circle-obstruction} proves this obstruction.
To ask what a third cycle would require, call the complex irreducible
projective curve containing an algebraic cycle its \emph{carrier}.
Count repeated carriers only once.

\begin{theorem}[Three algebraic cycles]\label{thm:overview-three}
For three algebraic limit cycles of a real planar polynomial field
of degree at most three, the reduced union of their carriers has
degree at least five. Divide the field by the greatest common divisor
of its components. If the leading part of the resulting field is
radial, the degree bound rises to six. Otherwise the union passes
through a dicritical singularity at infinity. At degree five the
three cycles lie on a single quintic of genus three. Its singular
scheme lies on a unique reduced conic and the curve determines the field
up to a constant factor.
\end{theorem}

Here radial means everywhere parallel to the position vector.
A dicritical singularity admits infinitely many local invariant
complex curve germs. Proposition~\ref{prop:degree-four-carrier-barrier}
and Theorem~\ref{thm:nondicritical-infinity-bound} give the two
steps of the argument. Corollary~\ref{cor:quintic-cusp-conic}
restricts the singularities at equality to \(A_6\), \(A_4+A_2\)
or \(3A_2\). These results require no chemical hypotheses.

What changes if we allow cycles without a prescribed algebraic
equation? Write \(W(n)\) for the maximum number of positive limit
cycles in weakly reversible two-species systems of molecularity
at most \(n\). Craciun and Erban give \(W(3)\ge3\)
\cite[Lemma~6]{CraciunErban2025}. Besevic
\cite[Theorem~4.1 and Table~2]{Besevic2026} reports ten cycles on
fifteen reversible pairs, six around one focus and four around
another. We prove \(W(3)\ge10\) independently by unfolding a
single center. All ten cycles are nested, the center has local
cyclicity exactly ten, and a circuit of ten reversible pairs
suffices (Theorem~\ref{thm:chemical-ten} and
Corollary~\ref{cor:ten-circuit}).
A different choice of center parameters gives seven cycles in
one disk and two in another (Theorem~\ref{thm:paired-centers}).
These are lower bounds on the number of cycles. Only the original
two-cycle construction comes with a global count.

\subsection{The molecularity constraint}

Craciun and Erban introduced \(W^a(n)\), the maximal number of algebraic limit
cycles among weakly reversible two-species \(n\)-molecular mass-action systems
\cite{CraciunErban2025}.  They proved \(W^a(2)=0\), constructed a quartic
weakly reversible example, and left the cubic existence question open.
Plesa, Erban, Gasull and Craciun subsequently constructed a
reversible cubic system with a hyperbolic attracting ellipse
\cite[Theorem~5.2]{PlesaEtAl2026}. They also exhibited a cubic
chemical system with two hyperbolic algebraic cycles and no other
cycles \cite[Theorem~4.5]{PlesaEtAl2026}. Its displayed \(x^3\)
coefficient vector is \((1,5)\). Its positive coordinate sum rules
out a trimolecular realization in those coordinates, since every
reaction from \(3X\) to a complex of molecularity at most three
has nonpositive total increment. This comparison concerns the
displayed coordinates only. The reversible ellipse already establishes
three as the least molecularity for weakly reversible algebraic
oscillation, together with the quadratic exclusion
\cite{Pota1983,CraciunErban2025}.

Two other constructions place a single attracting ellipse on the
complete reversible graph of ten trimolecular complexes
\cite{AIBiologyLab2026,Correia2026}. Both use rational rates.
Table~\ref{tab:literature-frontier} compares the reaction constraints.
\begin{table}[!htb]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}>{\raggedright\arraybackslash}p{.20\textwidth}>{\raggedright\arraybackslash}p{.23\textwidth}@{}}
\toprule
Construction & Degree /\newline molecularity & Reaction constraint & Cycles established\\
\midrule
Gin\'e--Llibre--Valls \cite{GineLlibreValls2018}
& $3$ / unrestricted & Unrestricted & Two algebraic circles\\[3pt]
Craciun--Erban \cite[Lemma 6]{CraciunErban2025}
& $\le3$ / $3$ & Weakly reversible & At least three ordinary cycles\\[3pt]
Craciun--Erban \cite[Section 4]{CraciunErban2025}
& $4$ / $4$ & Weakly reversible & One algebraic cycle\\[3pt]
Plesa et al.\ \cite[Theorem~5.2]{PlesaEtAl2026}
& \(3\) / \(3\) & Reversible & One algebraic ellipse\\[3pt]
AI Biology Lab \cite{AIBiologyLab2026}, Correia \cite[Theorem~3(i)]{Correia2026}
& \(3\) / \(3\) & Complete reversible graph & One algebraic ellipse each\\[3pt]
This paper & $3$ / $3$ & Reversible & Two algebraic or ten ordinary cycles\\
\bottomrule
\end{tabular}
\caption{Scope of the comparison. Molecularity bounds both reactant and
product complexes. ``Ordinary'' imposes no algebraicity requirement; the
corresponding existence result does not establish algebraic cycles.}
\label{tab:literature-frontier}
\end{table}

Theorem~\ref{thm:overview-clock} gives a reversible realization on
all ten allowed complexes. The graph consists of a triangle and a
seven-cycle, each with both orientations. Hence
\[
\boxed{H^c_{a,r}(3)\ge2,\qquad W^a(3)\ge2}.
\]
Here \(H^c_{a,r}\) counts algebraic limit cycles of reversible chemical
systems as in \cite[Table~2 and Definition~5.1]{PlesaEtAl2026}.
The cubic lower bound in that table increases from one to two.
Their construction uses only horizontal and vertical nearest-neighbor
reactions. At \(3X\) this would force the \(X^3\) coefficient of the
second component to vanish \cite[Lemma~5.1]{PlesaEtAl2026}.
Ours is \(3/20\).

The two cycles lie on different irreducible curves. The companion paper
\href{https://doi.org/10.5281/zenodo.25820688}{\emph{Symmetry, Molecularity
and Algebraic Limit Cycles in Planar Chemical Systems}}
excludes a pair on a single affine image of \(y^2+V(x)=0\) for any
polynomial \(V\) under the same molecularity bound, even for directed
networks without reversibility. At molecularity four it gives
three attracting algebraic cycles on a smooth quartic outside
that class and fifteen nested cycles without a prescribed carrier.

\subsection{How the construction works}

We prescribe the curves first, following the inverse approach of
Christopher \cite{Christopher2001}. The identity \(G=\ell^3+FL\)
leads to two changes of variables. Away from the curves, divide
\(\ell\) and \(F\) by the first and second powers of the real cube
root of \(-G\). A scalar comparison in those variables produces a
function strictly monotone along a proposed periodic orbit. It also
rules out a saddle loop. On the disk, dividing by powers of \(L\)
turns both multiplier integrals into area integrals with a known sign.
This use of the cofactor formula
\cite{GiacominiLlibreViano1996,GiacominiGrau2005} avoids the near
cancellation visible in Table~\ref{tab:conditioning}.

Theorem~\ref{thm:clock-classification} gives the count for every real
value of the speed parameter, including a transition to a period
annulus. Sections~\ref{sec:principal-equilibria}--\ref{sec:principal-saddle-portrait}
then determine the basins by locating the equilibria and separating
the two unstable branches of the saddle. The appendices give a second
proof on the smaller interval by Sturm tests and Bernstein subdivision,
and determine how the stable branches escape to infinity.

The inverse-reaction viewpoint follows the classical kinetic-realization
framework of H\'ars and T\'oth \cite{HarsToth1981}; related work emphasizes
dynamical equivalence and source-only realizations, and that reversibility is a
property of a realization rather than merely of its expanded ODE
\cite{BorosCraciunYu2020,Deshpande2023}.  Plesa's quasi-chemical map gives a
general route from polynomial systems to chemical ones while preserving
robust dynamics under suitable perturbations and increasing degree by at most
one \cite{Plesa2025}.  That construction need not preserve exact invariant
curves or impose weak reversibility.  Here direct Darboux and source-cone
constructions preserve exact algebraicity at degree three and yield explicit
reversible realizations.

The restrictions on the shapes of the cycles use different methods.
For circles we start from the cubic normal form
\cite{LlibreEtAl2016,GineLlibreValls2018} and examine the chemical
axes in the circle plane. For higher degrees we study singularities
of the carrier union in the context of bounds for invariant algebraic
curves \cite{LlibreRamirezSadovskaia2010,Zhang2011,GasullGiacomini2023}.

\paragraph{Classes and notation.}
Following \cite{CraciunErban2025}, let \(\mathbb H_n\) be the real planar
polynomial fields of degree at most \(n\), and let \(\mathbb S_n\) be those
admitting a mass-action realization with reactant molecularity at most \(n\),
without a bound on product molecularity.
The subclasses \(\mathbb M_n\) and \(\mathbb W_n\) require, respectively,
an \(n\)-molecular realization and a weakly reversible such realization.
The corresponding maximal algebraic-cycle counts are
\(H^a(n),S^a(n),M^a(n),W^a(n)\); chemical cycles lie in \(\Rpos^2\).
Write \(\N=\{0,1,2,\ldots\}\) and
\(\Delta_3=\{(i,j)\in\N^2:i+j\le3\}\) for the ten allowed complexes.
Other notation is introduced within the construction where it is used.

\begin{remark}[Earlier kinetic examples]
Craciun and Erban's Table~2 gives \(M^a(3)\ge1\) indirectly from Escher's
quadratic kinetic ellipse \cite{Escher1979} and \(S^a(2)\le M^a(3)\).
Their shifted-and-\(y\)-multiplied Chavarriga--Llibre--Sorolla cubic
\cite{ChavarrigaLlibreSorolla2004,CraciunErban2025} establishes
\(S^a(3)\ge1\); its top-degree coefficient sum \(47/4>0\) violates the
\(\mathbb M_3\) condition.  Neither argument supplies a weakly reversible
trimolecular realization.  This is the additional requirement met here.
\end{remark}

\section{The two-cycle construction}
\label{sec:two-cycle-witness}

First we find a cubic vector field tangent to a circle and a cubic.
The two free choices are the geometry of the curves and the speed
along them. We give one explicit choice, realize it by positive rates,
then determine the full range of speeds supporting both cycles.

\paragraph{Choosing the curves.}
In centered coordinates \(x,y\), put
\begin{equation}
F=x^2+y^2-1,\qquad
\ell=x-a,\qquad
L=px+qy+r,\qquad
G=\ell^3+FL.
\label{eq:two-cycle-curves}
\end{equation}
On the unit circle \(G=\ell^3<0\) whenever \(a>1\). We shall choose
the coefficients so that \(G\) is positive at the center. This forces
a zero of \(G\) inside the circle and separates it from the boundary.

\paragraph{Finding a second tangent field.}
For fixed \(F,G\), the identities \(\mathcal X(F)=K_FF\),
\(\mathcal X(G)=K_GG\) are linear in the coefficients of the cubic
field and its quadratic cofactors. One solution is
\begin{equation}
\mathcal Z=(\ell G_y,-\ell G_x+3G),\qquad
\mathcal Z(G)=3G_yG.
\label{eq:canonical-tangent}
\end{equation}
Here \(G/\ell^3=1+FL/\ell^3\) is a first integral wherever \(\ell\ne0\).
In particular, on a smooth oval of \(G=0\) disjoint from \(\ell=0\)
it is regular, so a periodic orbit there could not be isolated.

To find a second direction, temporarily allow degree four. Put
\[
 \mathcal W=(2FG_y-3GF_y,\ 3GF_x-2FG_x),\qquad
 J_{F,G}=F_xG_y-F_yG_x .
\]
Then \(\mathcal W(F)=2FJ_{F,G}\) and \(\mathcal W(G)=3GJ_{F,G}\).
The weights \(2,3\) match the degrees of the curves. Indeed, writing
subscripts for homogeneous parts, Euler's identity gives
\[
 \mathcal W_4=(x,y)(J_{F,G})_3,\qquad
 \mathcal Z_3=(x,y)\partial_y G_3.
\]
Both leading fields are radial. We can therefore cancel the quartic
part of \(\mathcal W\) by subtracting \(2(bx+dy)\mathcal Z\) if
\((J_{F,G})_3/2=(bx+dy)\partial_yG_3\). In variables \(\xi,\eta\)
this condition reads
\begin{equation}
q\xi(\xi^2+\eta^2)-p\eta(\xi^2+\eta^2)-3\xi^2\eta
=(q\xi^2+2p\xi\eta+3q\eta^2)(b\xi+d\eta).
\label{eq:exceptional-design}
\end{equation}
Coefficient comparison gives
\(q(1-b)=0\), \(-p-3-dq-2bp=0\),
\(q-2dp-3bq=0\), and \(-p-3dq=0\).
The case \(q=0\) is inconsistent. Otherwise \(b=1\),
\(d=-p/(3q)\), \(p=-9/8\), and \(q=\pm3\sqrt3/8\).
We take the negative branch, so \(d=-1/\sqrt3\). This gives a
family of cubic fields tangent to both curves,
\[
 \mathcal X=\frac{\mathcal W-2(x-y/\sqrt3)\mathcal Z}{5a}
                +c_0\mathcal Z .
\]
The factor \(1/(5a)\) fixes a time scale. The parameters \(a,r\)
determine the geometry, and \(c_0\) adjusts the field without changing
the curves. We need only this family for the construction.

\paragraph{The explicit field.}
Write \(r=a(9-\kappa)/4\). Our exact choices are
\begin{equation}
p=-\frac98,\quad q=-\frac{3\sqrt3}{8},\quad
a=\frac{101}{100},\quad
c_0=\frac{2819}{135},\quad r=-\frac{47571}{800},\quad
\kappa=\frac{489}{2}.
\label{eq:two-cycle-parameters}
\end{equation}
To read off the speed on the circle, separate the terms divisible
by \(F\) from a multiple of the tangent vector \((2y,-2x)\).
Define
\begin{equation}
\begin{gathered}
\Sigma=(x-a)(m_0+m_xx+m_yy),\\
m_0=-\frac{3(4a^2+1)}{20a}+c_0r,\qquad
m_x=\frac{\kappa+3}{10}-\frac{9c_0}{8},\qquad
m_y=\sqrt3\left(\frac{9-\kappa}{30}-\frac{3c_0}{8}\right),
\end{gathered}
\label{eq:two-cycle-speed}
\end{equation}
and the affine polynomials
\begin{align}
\alpha={}&-\frac{1}{40a}\bigl(
-15\sqrt3a^2c_0+15\sqrt3ac_0x-4a\kappa y\notag\\
&\hspace{31mm}{}+6\sqrt3ax+18ay-6\sqrt3\bigr),
\label{eq:two-cycle-alpha}\\
\beta={}&-\frac{1}{40a}\bigl(
30a^2c_0\kappa-225a^2c_0+48a^2+90ac_0x+45\sqrt3ac_0y\notag\\
&\hspace{31mm}{}-8a\kappa x+4\sqrt3a\kappa y
-30ax-30\sqrt3ay+18\bigr).
\label{eq:two-cycle-beta}
\end{align}
Expanding the preceding expression for \(\mathcal X=(P,Q)\) gives
\begin{equation}
\boxed{P=2y\Sigma+F\alpha,\qquad Q=-2x\Sigma+F\beta.}
\label{eq:two-cycle-field}
\end{equation}
All numbers in \eqref{eq:two-cycle-parameters}--\eqref{eq:two-cycle-field}
are exact elements of \(\mathbb Q(\sqrt3)\).
Replacing \(c_0\) by \(c_0+s\) in these formulas changes the field by
exactly \(s\mathcal Z\). This is the freedom certified in
Proposition~\ref{prop:two-cycle-family}.

\begin{theorem}[Two nested reversible trimolecular algebraic limit cycles]
\label{thm:two-cycle}
Let
\[
\widetilde{\mathcal X}(X,Y)
=\mathcal X(X-95,Y-48).
\]
This field is the deterministic mass-action field of a reversible two-species
network on all ten complexes
\(iX+jY\), \(i,j\ge0\), \(i+j\le3\).  There is a realization with \(20\) positive directed rates on
\(10\) reversible pairs. No reversible trimolecular realization of
this fixed translated field uses fewer pairs.  The translated curves
\begin{align*}
\Gamma_F&:\quad F(X-95,Y-48)=0,\\*
\Gamma_G&:\quad G(X-95,Y-48)=0
\quad\text{(the compact oval)}
\end{align*}
are distinct nested hyperbolic algebraic limit cycles in \(\Rpos^2\).
The outer circle \(\Gamma_F\) is attracting and the inner cubic oval
\(\Gamma_G\) is repelling.  Consequently,
\begin{equation}
\boxed{W^a(3)\ge2}.
\label{eq:Wa-lower-two}
\end{equation}
\end{theorem}

In the proof we identify each translated cycle with its centered
representative.

\subsection{Exact geometry and nonstationarity}

\begin{lemma}[Nested regular periodic orbits]
\label{lem:two-cycle-geometry}
The unit circle \(F=0\) and the compact oval of the smooth cubic \(G=0\)
are disjoint regular periodic orbits of \(\mathcal X\).  The cubic oval lies
strictly inside the circle.  Translation by \((95,48)\) places both in
\(X\ge94\), \(Y\ge47\).
\end{lemma}

\begin{proof}
Exact polynomial division gives Darboux identities
\begin{equation}
\mathcal X(F)=K_FF,\qquad \mathcal X(G)=K_GG
\label{eq:two-cycle-darboux}
\end{equation}
with quadratic cofactors \(K_F,K_G\in\mathbb Q(\sqrt3)[x,y]\).  On the
circle, \eqref{eq:two-cycle-field} reduces to
\((P,Q)=\Sigma(2y,-2x)\).  Moreover
\begin{equation}
m_0^2-m_x^2-m_y^2
=\frac{20398327890026854801}{13220496000000}>0,
\label{eq:two-cycle-speed-margin}
\end{equation}
and \(m_0<0\), so \(m_0+m_x\,x+m_y\,y<0\) on the closed unit disk.  Since
\(x-a<0\) there, \(\Sigma>0\), and the circle is a regular periodic orbit.

For the cubic, use
\begin{equation}
U=x+\sqrt3y,\qquad V=y-\sqrt3x.
\label{eq:two-cycle-UV}
\end{equation}
The polynomial \(G(U,V)\) is quadratic in \(V\), with coefficient
\(-49389/3200\), and its \(V\)-discriminant is
\begin{equation}
\begin{aligned}
\Delta(U)=-\frac{3}{1600000000}\bigl(&4115750000U^3+495481696875U^2\\
 &{}-42557213550U-1925431580383\bigr).
\end{aligned}
\label{eq:two-cycle-discriminant}
\end{equation}
The cubic in parentheses has three simple real roots
\(U_1<U_2<U_3\), isolated respectively in
\((-121,-120)\), \((-2,0)\), and \((0,2)\).  Its discriminant is the positive
integer
\[
938610009170056519621743117204319935005859375000.
\]
Writing \(G=AV^2+B_1(U)V+B_0(U)\) with \(A=-49389/3200\),
we have \(4AG=(2AV+B_1)^2-\Delta\). At an affine singularity
\(G_V=0\) would force both \(\Delta=0\) and \(\Delta'=0\),
contrary to simplicity. The unique point at infinity \([0:1:0]\)
is smooth since the derivative with respect to the homogenizing
variable there equals \(A\).
Thus the real cubic has one compact oval and one unbounded component.

The signs at the boundary and center now determine the nesting.
\begin{equation}
G\bigm|_{F=0}=(x-a)^3<0,\qquad
G(0,0)=\frac{58433449}{1000000}>0.
\label{eq:two-cycle-nesting}
\end{equation}
The component through an interior zero cannot cross the circle,
so it must be the compact oval. Both periodic curves therefore lie
in \([-1,1]^2\). Translation by \((95,48)\) puts them in
\(X\ge94\), \(Y\ge47\). Figure~\ref{fig:two-cycle-geometry} shows the
resulting configuration in centered coordinates.

\begin{figure}[!tb]
  \centering
  \includegraphics[width=\textwidth]{two_cycle_geometry.png}
  \caption{Nested invariant curves in centered coordinates: the cubic oval
  lies strictly inside the circle.  Arrows show the transverse stability
  proved in Theorem~\ref{thm:clock-classification}.  The right panel
  resolves the near-coincident right-hand crossings of \(y=0\) with
  \(q=10^8(1-x)\); one unit represents \(10^{-8}\) in \(x\).
  Sturm bisection of the exact cubic section gives the displayed outward
  rational enclosure.  It bounds this section gap, not the global separation.}
  \label{fig:two-cycle-geometry}
\end{figure}

To exclude equilibria on the cubic oval we compare the velocity
with its nonvanishing tangent vector \((G_V,-G_U)\). Define
\begin{equation}
\Theta=\frac{180000\sqrt3xy+29017300x+540000y^2
-181800\sqrt3y-29296619}{340875}.
\label{eq:two-cycle-S}
\end{equation}
Direct reduction modulo \(G\) gives
\begin{align}
\dot U&\equiv \Theta G_V\pmod G,\\
\dot V&\equiv-\Theta G_U\pmod G.
\label{eq:two-cycle-tangent}
\end{align}
We show that \(\Theta<0\) on the closed disk.  Its Hessian has determinant
\(-25600/30603<0\), so an interior critical point is a saddle and cannot
maximize \(\Theta\).  On the circle, the rational parameterization
\(x=(1-z^2)/(1+z^2)\), \(y=2z/(1+z^2)\) gives, up to a positive denominator,
\[
-58313919z^4-723600\sqrt3z^3-56433238z^2
-3600\sqrt3z-279319.
\]
Its conjugate norm is
\begin{multline*}
3400513149138561z^8+6580115748399444z^6
+3217271092486966z^4\\
+31525712329844z^2+78019103761>0.
\end{multline*}
The numerator is negative at \(z=0\), and the omitted point has
\(\Theta(-1,0)=-19437973/113625<0\).  Hence \(\Theta<0\) on the circle
and therefore on the closed disk.  Smoothness of \(G\) and
\eqref{eq:two-cycle-tangent} exclude every equilibrium from its compact
oval, which is consequently a regular periodic orbit.
\end{proof}

\subsection{A minimal reversible realization of the fixed family}
\label{sec:principal-minimal-network}

The translation affects the coefficients that must be realized as
reaction rates, although it preserves all periodic orbits and their
stability. We check the translation \((95,48)\) simultaneously for
the whole family obtained by varying \(c_0\),
\begin{equation}
 \mathcal X_s=\mathcal X+s\mathcal Z,\qquad
 |s|\le\frac1{25000}.
\label{eq:two-cycle-family}
\end{equation}
For a trimolecular complex \(c=(i,j)\), define
\(w_c(s)=(p_c(s),q_c(s))\) by coefficient extraction of \(X^iY^j\)
from the translated field. These exact coefficients are affine in \(s\).

\begin{proposition}[Minimal reaction counts]\label{prop:principal-minimal-network}
Every field in this closed interval admits a reversible realization on the
same ten complexes with exactly ten reversible pairs and twenty positive
directed rates, each at least \(3/20\). No reversible trimolecular
realization of any one of these fixed translated fields uses fewer pairs.
Even allowing irreversible reactions, at least twenty arrows are needed.
A connected ten-pair reversible realization also exists.
\end{proposition}

The graph is the disjoint union of the reversible triangle
\(0\leftrightarrow X\leftrightarrow Y\leftrightarrow0\) and the reversible
seven-cycle
\[
2X\leftrightarrow3X\leftrightarrow(2X+Y)\leftrightarrow(X+Y)
\leftrightarrow2Y\leftrightarrow3Y\leftrightarrow(X+2Y)
\leftrightarrow2X.
\]
At each source \(c\), the two outgoing reaction vectors form a basis.
The rates are the coordinates of \(w_c(s)\) in this basis. In the
rate formulas write \((p,q)=w_c(s)\) locally at each source.

\begin{figure}[!tb]
\centering
\includegraphics[width=.92\textwidth]{reaction_network.png}
\caption{The principal realization has a reversible triangle and a reversible
seven-cycle. The arrows are drawn from the exact source and target
data in Table~\ref{tab:principal-sparse-rates}, which gives all twenty rates.}
\label{fig:principal-network}
\end{figure}

\begin{table}[htbp]
\centering
\begin{tabular}{llll}
\toprule
Source & Ordered targets & Ordered rates & Determinant \\
\midrule
$\varnothing$ & $X,\ Y$ & $p,\ q$ & $1$ \\
$X$ & $\varnothing,\ Y$ & $- p - q,\ q$ & $-1$ \\
$Y$ & $\varnothing,\ X$ & $- p - q,\ p$ & $1$ \\
$2X$ & $3X,\ X+2Y$ & $p + \frac{q}{2},\ \frac{q}{2}$ & $2$ \\
$X+Y$ & $2Y,\ 2X+Y$ & $q,\ p + q$ & $-1$ \\
$2Y$ & $X+Y,\ 3Y$ & $p,\ p + q$ & $1$ \\
$3X$ & $2X,\ 2X+Y$ & $- p - q,\ q$ & $-1$ \\
$2X+Y$ & $X+Y,\ 3X$ & $- p - q,\ - q$ & $1$ \\
$X+2Y$ & $2X,\ 3Y$ & $- p - q,\ - 2 p - q$ & $-1$ \\
$3Y$ & $2Y,\ X+2Y$ & $- p - q,\ p$ & $1$ \\
\bottomrule
\end{tabular}
\caption{Exact source solves generated from the certified graph. At each source, $(p,q)$ is its coefficient vector in the translated field.}
\label{tab:principal-sparse-rates}
\end{table}

\begin{proof}
For the two ordered outgoing directions \(u,v\) at each source, the rates
are \(\det(w_c,v)/\det(u,v)\) and
\(\det(u,w_c)/\det(u,v)\). The nonzero determinants in
Table~\ref{tab:principal-sparse-rates} prove exact reconstruction source
by source. Rational arithmetic in \(\mathbb Q(\sqrt3)\) verifies every
endpoint rate is at least \(3/20\); affine interpolation proves the same
throughout the interval. The rate \(3X\to2X+Y\) is identically \(3/20\).

For minimality, consider each of the ten sources \(c\) and each of
its nine possible destinations \(d\). We have
\(\det(w_c(s),d-c)\ne0\) on the entire interval. Each determinant is
affine in \(s\), and its two endpoint values have the same strict sign.
Thus every source coefficient is nonzero and cannot be produced by just
one outgoing reaction. Every vertex in a reversible realization therefore
has degree at least two. The handshake identity yields \(2E\ge20\),
so \(E\ge10\), attained by the displayed graph. Counting outgoing
arrows at each source gives the directed bound without reversibility.

For a connected alternative, write \(ij=iX+jY\) and take the
reversible circuit in the order
\[
 00,\ 01,\ 11,\ 12,\ 03,\ 02,\ 20,\ 30,\ 21,\ 10,\ 00 .
\]
The same change of basis gives positive rates. In
predecessor and successor order the rows at \(01,11,12,02,20,21,10\)
are respectively
\[
 (-q,p),\ (-p,q),\ (-p-q,-p),\ (p+q,p/2),\
 (q/2,p+q),\ ((p-q)/2,-(p+q)/2),\ (q,q-p).
\]
The other sources keep their neighbors. Positivity follows from the
table and the additional endpoint comparisons \(p_{11}<-100\),
\(p_{12}<-10\) and \(p_{21}-q_{21}>10\), where the subscripts
denote sources. These comparisons extend by affinity.

All endpoint comparisons use only coefficient extraction from the
translated field and exact arithmetic in \(\mathbb Q(\sqrt3)\).
Section~\ref{sec:resultants} gives the verification details for both graphs.
\end{proof}

\paragraph{Complete reversible realizations.}
Correia \cite[Lemma~2.1]{Correia2026} assigns a common positive
baseline to all ninety arrows and corrects the residual using the
three corners, for rational fields with a prescribed positive margin.
Allowing the baseline to depend on the source gives the following
criterion for arbitrary real coefficients.

\begin{lemma}[Strict source facets and the complete reversible graph]
\label{lem:complete-source-cone}
Let a planar cubic field have coefficient vector
\(w_z=(p_{ij},q_{ij})\) at every source \(z=(i,j)\in\Delta_3\).  The following
are equivalent:
\begin{enumerate}
\item every active source-facet inequality is strict, namely
\[
p_{0j}>0,\qquad q_{i0}>0,\qquad
p_{i,3-i}+q_{i,3-i}<0
\]
whenever the indicated coefficient is attached to that source;
\item the field has a realization with a positive rate on every directed edge
of the complete graph on \(\Delta_3\), and hence a complete reversible
trimolecular realization.
\end{enumerate}
\end{lemma}

\begin{proof}
For a fixed source \(z\), let
\[
S_z=\sum_{z'\in\Delta_3\setminus\{z\}}(z'-z)
=10\bigl((1,1)-z\bigr).
\]
The source cone is cut out exactly by the active inequalities above.  If
\(n\) is any active inward facet normal, then \(n\mathbin\cdot S_z=10\).
Under strictness, choose
\(\epsilon=\min_n(n\mathbin\cdot w_z)/20>0\).  The residual satisfies
\[
n\mathbin\cdot(w_z-\epsilon S_z)
\ge\frac12\,n\mathbin\cdot w_z>0,
\]
so it lies in the source cone and is a nonnegative combination of complete-graph
reaction directions.  Adding the baseline rate \(\epsilon\) on all nine
directions reconstructs \(w_z\) with every rate positive.  At the sole source
with no active facet, \(z=(1,1)\), the source cone is \(\R^2\) and \(S_z=0\),
so a unit baseline can be added to any nonnegative directional representation.
Conversely, every complete-graph direction has nonnegative scalar product with
each active normal, and at least one direction has positive scalar product.
Positive rates therefore make every active margin strict.
\end{proof}

For the displayed family, all twelve active margins are at least
\(3/20\). A baseline rate \(1/1000\) on each of the ninety
ordered edges consumes only \(1/100\) of each margin, so such a
complete realization exists throughout the interval as well.

\section{A global count from two changes of variables}
\label{sec:clock-green}
\label{sec:clock-scalar-comparison}

The two tangent fields from Section~\ref{sec:two-cycle-witness} act
particularly simply on ratios formed from \(\ell,F,G\). A scalar
comparison for these ratios rules out additional cycles anywhere in
the plane. A second chart on the disk gives the multiplier signs by
Green's theorem and explains the transition to a period annulus.

Keep \(p=-9/8,\ q=-3\sqrt3/8,\ r=a(9-\kappa)/4\) and write
\[
 \begin{gathered}
 5a\mathcal X(c)=\mathcal W+K\mathcal Z,\qquad
 K=5ac-2(x-y/\sqrt3),\\
 C=5ac-4a+16r/9=5a(c-c_*),\quad c_*=\frac{4\kappa}{45}.
 \end{gathered}
\]
Thus \(\mathcal X(c_0+s)=\mathcal X_s\) for the original geometry.
In this section a dot denotes differentiation along \(\mathcal X(c)\).

\subsection{Comparison away from the curves}

\begin{lemma}\label{lem:clock-scalar-comparison}
Let \(a>1\) and \(r,c\in\R\). In the open set \(FG\ne0\) there is
no periodic orbit or homoclinic loop if \(C\ne0\). If \(C=0\),
every periodic orbit in this set belongs to a period annulus.
\end{lemma}

\begin{proof}
Put \(y_0=-(pa+r)/q\), \(J_0=ax+y_0y-1\),
\(C_0=a^2+y_0^2-1>0\) and \(\gamma=-2q/(5a)>0\).
Use the real cube root to set
\[
 k=\sqrt[3]{-G},\qquad \xi=\ell/k,\qquad R=F/k^2,\qquad
 h=L/k=-(1+\xi^3)/R .
\]
The cofactor identities give \(\mathcal W R=\mathcal Z\xi=0\).
For the remaining derivatives,
\begin{align*}
 k\mathcal W\xi=-k^2\mathcal ZR
 &=2FG_y-3GF_y-\ell J_{F,G}\\
 &=F\big[(\ell p-L)F_y+q(2F-\ell F_x)\big]=2qFJ_0 .
\end{align*}
Thus
\begin{equation}\label{eq:clock-scalar-derivatives}
 \dot\xi=-\gamma J_0F/k,\qquad \dot R=\gamma J_0KR .
\end{equation}
We want a comparison equation for \(R\) as a function of \(\xi\).
The only difficulty is the factor \(k\) in
\(K=C-k(4\xi+16h/9)\). Since
\[
 J_0=C_0+k\left(a\xi+\frac{y_0}{q}(h-p\xi)\right),
\]
we can absorb this factor into a square. More precisely, set
\[
 A(\xi,R)=4\xi+\frac{16}{9}h+
 \frac{C}{C_0}\left(a\xi+\frac{y_0}{q}(h-p\xi)\right).
\]
Then, even at turning points of \(\xi\),
\[
 \dot R-A(\xi,R)\dot\xi=\frac{\gamma C}{C_0}J_0^2R .
\]

The image of a proposed orbit or loop, including its equilibrium
in the latter case, is compact and avoids \(R=0\). Multiply \(A\)
by a smooth cutoff supported in a compact subset of \(R\ne0\) and
equal to one near the image. Extend the product by zero to obtain
\(\widehat A\) on the plane. Let \(V(\xi,R)\) be the value at zero
of the solution of
\[
 Y'(t)=\widehat A(t,Y(t)),\qquad Y(\xi)=R .
\]
This smooth scalar flow is global, and its variational equation gives
\(V_R>0\). Since \(V_\xi+\widehat A V_R=0\), near the orbit or loop
\[
 \frac{\mathrm d}{\mathrm dt}V(\xi,R)
 =\frac{\gamma C}{C_0}J_0^2R V_R .
\]
If \(C\ne0\), this derivative has one sign and is strict somewhere,
as the orbit or loop cannot lie in the line \(J_0=0\). This contradicts
periodicity or equality of the two limits at the equilibrium.

If \(C=0\), the pullback of \(V\) is a first integral. Although the
change of variables need not be injective, its Jacobian is
\[
 \frac{\partial(\xi,R)}{\partial(x,y)}
 =\frac{3GF_y-2FG_y+\ell J_{F,G}}{3Gk^3}
 =\frac{2qFJ_0}{3k^6}.
\]
At a point of the periodic orbit off the line, the first integral
therefore has nonzero differential. It is injective on a small
transversal, forcing the return map to be the identity.
\end{proof}

\subsection{The complete transition in the speed parameter}

\begin{theorem}\label{thm:clock-classification}
Suppose \(a>1\) and \(-r>\max\{a^3,\sqrt{p^2+q^2}\}\).
The circle and the cubic have nested ovals \(\Gamma_0,\Gamma_1\),
respectively, with \(\Gamma_0\) outermost. Put
\[
 b_j=\frac{2(x-y/\sqrt3)+(3-j)\ell^2/L}{5a},
 \qquad I_j=b_j(\Gamma_j)\quad (j=0,1).
\]
For \(c\ne c_*\) the only nonconstant periodic orbits in the plane
are the \(\Gamma_j\) with \(c\notin I_j\). Each is hyperbolic.
At \(c=c_*\) there are no limit cycles and the entire closed annulus
between the ovals is filled by periodic orbits.

If \(5ac\ge4/\sqrt3\) and \(c\ne c_*\), both ovals are periodic.
For \(c<c_*\) every intervening trajectory goes from the cubic oval
to the circle, and for \(c>c_*\) the directions reverse.
\end{theorem}

\begin{proof}
The hypotheses give \(L<0\) on the closed unit disk and \(G(0,0)>0\).
Use projective coordinates
\[
 w=-1/L,\quad u=-\ell w,\qquad
 x=a-u/w,\quad y=\frac{pu-1-(pa+r)w}{qw}.
\]
The disk lies in \(u,w>0\), and the Jacobian is \(-qw^3>0\). Put
\[
 H=Fw^2=(aw-u)^2+\frac{(pu-1-(pa+r)w)^2}{q^2}-w^2,\qquad
 H_j=H+ju^3 .
\]
The disk maps to a closed elliptic disk \(D_0\).
Indeed, the quadratic part of \(H\) is
\(A^2+B^2-(pA+qB)^2/r^2\) in the independent forms
\(A=aw-u,\ B=(pu-(pa+r)w)/q\), hence positive definite.
On its boundary \(H_1=-Gw^3=u^3>0\), while at the image of the
origin \(H_1<0\). Strict convexity of \(H_1\) on \(u>0\) gives a
smooth oval bounding a disk \(D_1\) strictly inside \(D_0\).
This is the only possible periodic orbit on the cubic. Any other
one would be disjoint from the smooth oval, and a generic line
meeting the interiors of both Jordan curves would intersect the
cubic in at least four distinct points.

Put \(T=Cw+4u+16/9+2u^2,\ T_j=T+(1-j)u^2=5aw(c-b_j)\)
and \(B_*=uT+H_1\). Direct differentiation gives
\begin{equation}\label{eq:clock-projective-field}
 \frac{5aw^2}{-q}(\dot u,\dot w)
 =\bigl(B_*H_w,\ 3HT-B_*H_u\bigr).
\end{equation}
Consequently
\[
 \frac{5aw^2}{-q}\dot H_j=3H_w T_{1-j}H_j,\qquad
 \left.\frac{5aw^2}{-q}(\dot u,\dot w)\right|_{H_j=0}
 =uT_j\bigl((H_j)_w,-(H_j)_u\bigr).
\]
Thus \(\Gamma_j\) is periodic precisely when \(c\notin I_j\).
In that case \(T_j\) has constant sign \(\epsilon_j\) on all of
\(D_j\), since it is affine on every vertical chord. The flow is
clockwise for \(\epsilon_j=1\) and counterclockwise otherwise.

Integrating the cofactor of \(H_j\) gives the log multiplier.
Along the orbit the cofactor times \(\dd t\) is
\(3T_{1-j}\dd u/(uT_j)\), including at the turning points.
Subtracting \(3\dd\log u\) and using Green's theorem with
\(\partial_w T_j=C\) gives
\begin{equation}\label{eq:clock-green-exponent}
 \log\mu_j=(2j-1)\oint_{\Gamma_j}\frac{3u}{T_j}\dd u
 =(1-2j)\epsilon_j C
   \iint_{D_j}\frac{3u}{T_j^2}\dd u\dd w .
\end{equation}
This proves hyperbolicity for \(c\ne c_*\). Every other periodic
orbit would avoid both invariant curves by uniqueness, contradicting
Lemma~\ref{lem:clock-scalar-comparison}.

Suppose now that \(5ac\ge4/\sqrt3\), which includes \(c=c_*\).
Throughout \(D_0\),
\[
 T_j/w=5ac-2(x-y/\sqrt3)-(3-j)\ell^2/L>0 .
\]
On the closed annulus \(H\le0\le H_1\) we have \(B_*>0\).
An equilibrium would require \(H_w=0\). Write
\(H_j=M(w-w_0(u))^2+P_j(u)\) by completing the square, with
\(M>0\) and \(w_0\) affine. At such a point \(P_0\le0\le P_1\),
so \(u\) is to the left or right of the open projection of \(D_1\).
On the left \(P_1'<0\) by strict convexity. The second component
in \eqref{eq:clock-projective-field} is then
\(3P_1(T+u^2)-B_*P_1'>0\). On the right \(u>a/(-r)\), the
abscissa of the image of the origin. Completing the square gives
\[
 Mq^2(2P_0-uP_0')=2(a^2-1)+2(ar+p)u<0 .
\]
Since \(K\ge0\), \(T=wK+2u^2\ge2u^2\), and hence
\(B_*\le3uT/2\). The second component on the right is therefore
\[
 3P_0T-B_*P_0'<(3T-2B_*/u)P_0\le0 .
\]
This excludes equilibria throughout the annulus. For \(C\ne0\),
the Poincar\'e--Bendixson theorem and the opposite stability signs
in \eqref{eq:clock-green-exponent} give the asserted connections.

At \(c=c_*\), \(T\) depends only on \(u\). Consider the scalar
equation
\[
 \frac{\dd H}{\dd u}=\frac{3HT}{uT+H+u^3}.
\]
The two solutions \(H=0,-u^3\) trap intervening solutions throughout
the compact projection of \(D_0\). Evaluate each solution at a fixed
abscissa in that interval. This gives a smooth function \(I(u,H)\)
near the closed strip between the solutions, with \(I_H>0\) by the
variational equation. By \eqref{eq:clock-projective-field}, its
pullback \(I(u,H(u,w))\) is a first integral whose gradient is
\[
 \frac{I_H}{B_*}\bigl(B_*H_u-3HT,\ B_*H_w\bigr)\ne0
\]
on the closed annulus. Its boundary values are distinct constants
and its intermediate levels are compact regular curves. Thus the
annulus is filled by periodic orbits and neither boundary is isolated.
Lemma~\ref{lem:clock-scalar-comparison} excludes all remaining limit
cycles.
\end{proof}

In particular, at the geometry of \eqref{eq:two-cycle-parameters}
one has \(5a(c_0+s)>4/\sqrt3\) and
\(C=a(-115/27+5s)<0\) for the entire range
\(-1/10\le s\le2/5\). Thus the clock has exactly two periodic
orbits throughout this range, and every trajectory in the open
annulus goes from the cubic oval to the circle.

\begin{proof}[Proof of Theorem~\ref{thm:two-cycle}]
Lemma~\ref{lem:two-cycle-geometry} supplies the nested regular periodic
orbits, and Theorem~\ref{thm:clock-classification} proves their
hyperbolicity and opposite stability.  Proposition~\ref{prop:principal-minimal-network} realizes the
translated field with twenty positive directed rates on ten reversible
pairs and proves fixed-field minimality.
Both cycles lie in the positive quadrant, proving \(W^a(3)\ge2\).
\end{proof}

\subsection{An explicit interval with the same two algebraic cycles}
\label{sec:two-cycle-family}

\begin{proposition}[Certified fixed-carrier interval]
\label{prop:two-cycle-family}
Every member of \eqref{eq:two-cycle-family}, translated by \((95,48)\),
has the same attracting circle and repelling smooth cubic oval as
Theorem~\ref{thm:two-cycle}.  Both cycles remain hyperbolic.  All members
admit a realization on the same ten-pair reversible trimolecular graph,
with every directed rate at least \(3/20\). The interval is a sufficient
bound. Theorem~\ref{thm:family-global} gives the complete count.
\end{proposition}
\begin{proof}

Theorem~\ref{thm:clock-classification} gives both stability signs.
Proposition~\ref{prop:principal-minimal-network} gives the rates and
the required lower bound on their number.
\end{proof}

Different values of \(s\) give distinct fields since \(\mathcal Z\ne0\).
The coefficient of \(x^3\) in the second component stays \(3/20\),
so the only possible constant time rescaling between two members is
the identity. Along this direction the exact algebraic curves persist.
For general small perturbations, hyperbolicity guarantees nearby
periodic orbits without specifying their geometry.

\subsection{How close are the two cycles to neutral stability?}
\label{sec:conditioning}

At \(s=0\) the transverse displacement changes by less than one
part per million per turn in the linear approximation at either orbit.
Table~\ref{tab:conditioning} gives the scales in the original centered
coordinates and time \(t\), with rates for the translation \((95,48)\).
Here \(\Lambda=\log\mu\) and \(\mu\) is the nontrivial return multiplier.

\begin{table}[!htb]\centering\small
\begin{tabular}{@{}lrr@{}}\toprule
Return data & Attracting circle & Repelling cubic \\ \midrule
\(\Lambda\) & \(-6.7560423\times10^{-7}\) & \(6.2889630\times10^{-7}\) \\
\(\mu\) & \(0.999999324396\) & \(1.000000628896\) \\
Turns for an \(e\)-fold change & \(1480157\) & \(1590087\) \\
\midrule
Period of the circle & \multicolumn{2}{r@{}}{\(0.017851803416\)} \\
Section gaps at \(y=0\) (left, right) & \(6.5093029\times10^{-2}\) & \(8.2523775\times10^{-9}\) \\
Focus (trace, determinant) & \(-1.0474180\times10^{-4}\) & \(1.8511294\times10^{5}\) \\
Directed rates (minimum, maximum) & \(0.15\) & \(1.4460722\times10^{6}\) \\
\bottomrule\end{tabular}
\caption{Base field in original time. The first three rows compare the two orbits.
The remaining rows use the order indicated at left. Values are rounded.
The period uses periodic trapezoidal quadrature with 512 and 1024 nodes.}
\label{tab:conditioning}\end{table}

A small transverse perturbation of the circle therefore takes about
1.48 million turns to shrink by a factor of \(e\) in the linearized
return map. A short trajectory can look periodic even in the open
annulus. On the circle the angular speed is \(-2\Sigma\), so
\[
  T_F=\int_0^{2\pi}\frac{\dd\theta}{2\Sigma(\cos\theta,\sin\theta)},
  \qquad
  \Lambda_F=\int_0^{2\pi}
    \frac{x\alpha+y\beta}{\Sigma}\,\dd\theta ,
    \quad (x,y)=(\cos\theta,\sin\theta).
\]
The second integral uses \(K_F=2(x\alpha+y\beta)\). Its value divided
by \(2\pi\) is evaluated in radicals in the accompanying certificate.
For the cubic the independent Arb enclosure gives
\(6.28896301476811<10^7\Lambda_G<6.28896301476812\).
The sign proof above uses neither numerical value.

The right-hand section gap has a geometric explanation. Substitution
of \(x=1-\delta,\ y=0\) in \(G=0\) gives
\[
 \delta(2-\delta)[-L(1-\delta,0)]=(a-1+\delta)^3 .
\]
Holding \(L\) fixed, the implicit function theorem at \(a=1,\delta=0\)
gives \(\delta\sim(a-1)^3/[-2L(1,0)]\) as \(a\downarrow1\).
Thus the choice \(a=1.01\) accounts for the small right-hand gap.

A common change of time does not change either multiplier.
Theorem~\ref{thm:conditioned-integer-clock} gives a different choice
of geometry and speed for which both multipliers are farther from one.

\section{The three equilibria and the saddle sector}
\label{sec:principal-equilibria}

We return to \eqref{eq:two-cycle-parameters} and allow the wider range
\[
                -1/10\le s\le2/5,\qquad c=c_0+s.
\]
The two ovals remain regular throughout this range. The scalar
comparison places every equilibrium off the curves on a single line.
A quadratic on that line gives the saddle and focus. A cubic on
the unbounded branch of \(G=0\) gives the node.

\subsection{Rational coordinates and the section}
Use \(z=\sqrt3y,\ \sigma=\sqrt3t\), keeping the name circle for
the orbit circular in \((x,y)\). In these variables
\[
 F=x^2+z^2/3-1,\qquad L=-9x/8-3z/8-47571/800,\qquad G=\ell^3+FL .
\]
The field in time \(\sigma\) is \(H_s=(P_s,Q_s)=H+sZ\), with
\(H=(P,Q)\) and
\begin{align*}
 v&=\ell\left(-\frac{4517532599}{3636000}
                    +\frac{151}{120}x-\frac{1129}{72}z\right),\\
 \alpha&=-\frac{29017300x-29088000z-29296619}{3636000},\\
 \beta&=\frac{1616000x-28598150z-2272777373}{606000},\\
 P&=\frac{2z}{3}v+F\alpha,\qquad Q=-2xv+F\beta,\\
 Z&=(\ell G_z,-\ell G_x+3G).
\end{align*}
All terminating decimals below are exact rationals. Put
\[
 m=160/3,\quad b=1/a,\quad J=x-mz-b,\quad
 \rho=(3am^2+a-b)^{-1}=\frac{30300}{261146203}.
\]

\begin{lemma}[Section equilibria]\label{lem:family-section-nesting}
There are precisely two equilibria off \(FG=0\). Both lie on
\(J=0\), with abscissae
\[
             -3<x_-<-2,\qquad .994<x_+<.996 .
\]
The first is a saddle, the second a stable focus inside the cubic oval.
\end{lemma}
\begin{proof}
The line \(J_0=0\) of Lemma~\ref{lem:clock-scalar-comparison} is
\(J=0\), since \(J_0=aJ\). The derivative of \(\ell/\sqrt[3]{-G}\)
therefore forces \(J=0\) at every equilibrium off the curves.
On the line, substitution gives
\begin{align*}
 \nu_s(x)&=(H_sJ)(x,(x-b)/m)\\
 &=\frac{261146203}{14242881024000000}A(x)
        -\frac{s}{\rho}G_z(x,(x-b)/m),\\
 A(x)&=3675612435835x^2+7303378132984x-10906783040400,\\
 P_s(x,(x-b)/m)&=-\rho\ell\,\nu_s(x),\\
 G_z&=-3(x+z)^2/8-15857z/400+3/8 .
\end{align*}
Thus the section equilibria are exactly the roots of \(\nu_s\).
At both parameter endpoints, direct evaluation gives
\[
 \nu_s(-3)>4500,\quad \nu_s(-2)<-190000,\quad
 \nu_s(.994)<-280,\quad \nu_s(.996)>245.
\]
These affine comparisons hold throughout. The two roots are simple
and \(\nu_s'(x_-)<0\), while \(\nu_s'>260000\) on \([.994,.996]\)
by evaluation at the four corners. On the first root interval
\(F>0,\ L<0,\ \ell<0\), so \(G<0\). On the second, \(|z|<.0002\),
\(F<-.0079,\ L<-59\) and \(|\ell|<.02\), hence \(G>.4\).
This puts the second root inside the cubic oval.

Differentiate the relation for \(P_s\) along the section. In
coordinates \((x,J)\) the first column of the linearization at
either root is \(\nu_s'(-\rho\ell,1)^{\mathsf T}\), so
\[
 \det DH_s=\frac{\nu_s'}m
 \bigl((1+\rho\ell)\partial_zP_s-\rho m\ell\,\partial_zQ_s\bigr).
\]
For later use the sign of \(\partial_z P_s\) at \(x_-\) is needed
for every \(z\). Write \(\partial_z P_s=8z^2+2Bz+D\), where
\begin{align*}
 B&=-1129\ell/108+\alpha(x,0)/3-3s\ell/8,\\
 D&=2v(x,0)/3+8(x^2-1)-s\ell(3x/4+15857/400).
\end{align*}
For \(-3\le x\le-2\), \(|B|<54,\ D>2400\), so this quadratic
is positive on the whole line and exceeds \(2300\) for \(|z|<.08\).
For \(.994\le x\le.996\), \(|B|<1,\ D>7.5\), giving
\(\partial_zP_s>7\) for \(|z|<.0002\).
Both section segments have \(|z|<.08\). On them
\(|\partial_z Q_s|<1500\) by the displayed field, using
\(|\beta|<3780,\ |G_z|<7,\ |G_{xz}|<2.4\).
The bracket in the determinant is thus positive at the left root
and exceeds \(6\) at the right one, where \(\det DH_s>29000\).

For the trace, put \(K=5ac-2(x-z/3)\), \(C=5ac-4a+16r/9\)
and \(J_{F,G}=F_xG_z-F_zG_x\) in the rational coordinates. Then
\[
 5a\operatorname{div}H_s=5J_{F,G}+4KG_z+ZK,\qquad
 5aH_sG=3G(J_{F,G}+KG_z).
\]
On \(J=0\) one has \(Z=(\ell,z+3am)G_z\), so
\(ZK=(K-C)G_z\). Consequently at either equilibrium
\[
                  \operatorname{tr} DH_s=-CG_z/(5a).
\]
Here \(-5<C<0\). On the right section segment \(G_z\) decreases
strictly from a positive to a negative value, with \(|G_z|<.002\).
At its zero \(\xi\) the tangent-field formula gives
\(5aP_s=-2zG<0\), hence \(\nu_s(\xi)<0\) and \(\xi<x_+\).
Thus the trace at \(x_+\) is strictly negative with magnitude
below \(.002\), proving the focus assertion.
\end{proof}

\subsection{The equilibrium on the cubic}
\begin{lemma}[The saddle, focus and node]\label{lem:family-census}
The only other equilibrium is a stable node on the unbounded cubic
component. All three are hyperbolic and positive in
\((X,Y)=(x+95,z/\sqrt3+48)\). They are also positive in
\((X_{\rm r},Y_{\rm r})=(x+86,z+83)\) whenever
\(s\ge-4496503817969/50300349012045\) in the stated range.
\end{lemma}
\begin{proof}
Write
\begin{gather*}
 w=x+z-a,\quad W=-w,\quad d=3am=161.6,\quad h=3(a^2-1)=.0603,\\
 \tau=\frac{29017300+1363500s}{180000}.
\end{gather*}
Here \(160.44<\tau<164.24\) and \(W>120\) on the unbounded
branch by Lemma~\ref{lem:two-cycle-geometry}. Substitution on \(G=0\)
gives \(H_s=(180000/340875)\,T(G_z,-G_x)/4\), where
\(T=wz+\tau\ell+h\). The cubic is smooth, so its equilibria are
exactly the zeros of \(T\) on it. On \(T=0\) with \(w<0\),
\begin{gather*}
 z=-\frac{\tau w+h}{w-\tau},\qquad \ell=\frac{w^2+h}{w-\tau},\\
 F=\frac{\ell}{3}(4\ell+6a-w-\tau),\qquad
 L=-\frac38(2\ell+w+d).
\end{gather*}
Consequently \(G|_{T=0}=\ell f(W)/(8(w-\tau))\), where
\begin{align*}
 f(W)&=W^3-\alpha_* W^2+\beta_* W-\gamma_*,\\
 \alpha_*&=3d+18a-2\tau,\qquad \beta_*=\tau(\tau-6a)+6ad+2h,\\
 \gamma_*&=d\tau(\tau-6a)+2h(2d+6a-\tau).
\end{align*}
The bounds \(174<\alpha_*<183,\ 25700<\beta_*<27000\)
give \(f'>0\) everywhere since \(\alpha_*^2<3\beta_*\).
For \(W\ge165\),
\(\partial_\tau f=2W^2+(2\tau-6a)(W-d)+2h>0\).
Thus endpoint substitution gives \(f(165)<0<f(170)\).
Also \(f(331-\tau)\) is concave quadratic in \(\tau\), exceeding
\(50000\) at both endpoints. Hence the unique root has
\(165<W<170,\ W+\tau<331\). This gives a point of the unbounded
component, with
\[
 -87<x=a-\frac{W^2+h}{W+\tau}<-81,\qquad
 81<-z=\frac{\tau W-h}{W+\tau}<\frac{331}{4}
\]
by monotonicity and the arithmetic-geometric mean inequality.
Under the additional lower bound on \(s\) one has \(\tau>160.53\).
At \(\tau=160.53\), \(f(169.4)>31\), so \(W<169.4\)
and \(x>-86\). This proves both positivity assertions.

The normal eigenvalue is
\[
 K_{G,s}=\tfrac{2819}{120}(1-x^2)+\tfrac{151}{60}xz
     -\tfrac{4703}{120}z^2-\tfrac{4517532599}{1818000}z+3sG_z
     <-180000
\]
by the coordinate bounds and \(-7700<G_z<0\).
The change from \((x,z)\) to \((w,z)\) has determinant one, so
the tangent eigenvalue is
\[
 -\frac{180000}{4\cdot340875}(w-\tau)
       \frac{\dd}{\dd w}(G|_{T=0})
 =\frac{180000}{340875}\,\frac{\ell f'(W)}{32}.
\]
It lies in \((-83000,0)\), using \(|\ell|<89\) and
\(f'(W)<3\cdot170^2-348\cdot165+27000\).
The eigenvalues are real, distinct and negative.
\end{proof}

\begin{corollary}[A common return section]\label{cor:principal-nesting}
Each periodic orbit surrounds the stable focus alone and crosses
the ray \(J=0,\ x>x_+\) exactly once.
\end{corollary}
\begin{proof}
The two nested ovals are the only periodic orbits by
Theorem~\ref{thm:clock-classification}. Each surrounds the focus
and misses the other equilibria in its closed disk. On the ray
every crossing has \(\nu_s>0\), whereas successive crossings of
a Jordan curve would have opposite orientations.
\end{proof}

\subsection{Control at infinity and at the saddle}
\begin{lemma}\label{lem:analytic-saddle-sector}
All forward trajectories are complete and bounded. A trajectory
reaching a sufficiently large value of \(F\) escapes in finite
backward time. The sector \(x\le x_-,\ J\ge0\) is forward
invariant and contains one unstable branch of the saddle.
Moreover \(Q_s(x,-2)<0\) for \(x\le1\).
\end{lemma}
\begin{proof}
The quadratic part of the cofactor in \(H_sF=K_{F,s}F\) is
\[
 (K_{F,s})_2=-\frac{2873x^2-3200xz+5663z^2}{180}
 -\frac{3s}{4}(x+z)^2.
\]
Its negative is uniformly positive definite by strict diagonal
dominance. Thus there are constants \(b_0,M>0\) independent of
\(s\) such that \(H_s F\le-b_0 F^2\) whenever \(F\ge M\).
Large sublevel sets are compact and forward invariant. Integrating
the inequality for \(1/F\) gives the backward escape assertion.

In coordinates \((x_--x,J)\) the off-diagonal entries at the
saddle are \(\partial_z P_s/m\) and \(-\nu_s'(x_-)\), both positive
by Lemma~\ref{lem:family-section-nesting}. The unstable eigenvector
therefore has like signs. On \(x=x_-,\,J>0\) the ordinate is
below that of the saddle, so \(P_s<0\) by the strict increase
in \(z\) proved on this entire vertical line. On \(J=0,\,x<x_-\)
one has \(H_sJ=\nu_s(x)>0\). This proves the sector assertion.

For the last sign substitute \(z=-2\) and bound \(x^3\le x^2\).
The resulting upper bound for \(Q_s\) is
\begin{align*}
 &\left(\frac3{20}-\frac{746206189}{606000}\right)x^2
 -\frac{4401903599}{1800000}x-\frac{2215581073}{1818000}\\
 &\hspace{15mm}{}-s\left(\frac{24849}{400}x^2
           +\frac{4774071}{40000}x+\frac{23637}{400}\right).
\end{align*}
At both parameter endpoints the quadratic has maximum below
\(-4\) by completing the square. Affine interpolation suffices.
\end{proof}

\section{Exactly two periodic orbits throughout the family}
\label{sec:principal-annulus}
\label{sec:principal-exact-count}
\begin{theorem}[Global count and inner basin]\label{thm:family-global}
\label{thm:principal-exact-count}\label{thm:principal-core-basin}
For every \(-1/10\le s\le2/5\) the only nonconstant periodic orbits in
the whole plane are the repelling cubic oval and the attracting circle.
Every open-annulus trajectory has the oval as its alpha-limit and the
circle as its omega-limit. The focus basin is the open oval interior.
The saddle has no homoclinic loop.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:clock-classification} gives the count and the two
limit sets in the annulus. A homoclinic loop to the saddle would
miss both invariant curves by uniqueness, contradicting
Lemma~\ref{lem:clock-scalar-comparison}. Write
\(D_{\rm c}=\{F<0<G\}\) for the open interior of the cubic oval.

The bounded core is invariant, so every trajectory in it is forward
complete and has a nonempty compact omega-limit set.
Hyperbolic repulsion of the boundary oval excludes it as a forward
limit set, including as part of a larger limit set. To make the latter
point explicit, use a phase \(\theta\bmod T\) and an inward transverse
coordinate \(r>0\) in a collar. They satisfy
\[
 H_s\theta=1+O(r),\qquad H_sr=k(\theta)r+O(r^2),\qquad
 \bar k=T^{-1}\int_0^T k(\theta)\,\dd\theta>0.
\]
The positive periodic change
\[
 u=r\exp\left(\int_0^\theta(\bar k-k(\xi))\,\dd \xi\right)
\]
gives \(H_su=\bar k u+O(u^2)\ge\bar k u/2>0\) in a sufficiently
small collar. Every interior trajectory leaves that collar in finite
forward time and cannot re-enter. Its omega-limit set therefore lies
strictly inside \(D_{\rm c}\).

The focus is the sole equilibrium in the core. If an omega-limit set
omitted it, the Poincar\'e--Bendixson theorem would supply a periodic
orbit, contradicting the count.
If it contains the focus, the trajectory eventually enters a small
forward invariant attracting neighborhood and converges to it.
Conversely, a trajectory outside the core cannot converge to the focus:
it would have to enter such a neighborhood across the invariant oval,
contradicting uniqueness.
\end{proof}

\section{The saddle and the two exterior basins}
\label{sec:principal-saddle-portrait}

Write \(p\) for the saddle, \(n\) for the node and \(\Gamma_F\)
for the attracting circle in the centered plane. The boundary
between the two exterior basins is determined by the backward
behavior of the stable branches of \(p\).

\begin{theorem}[Uniform exterior basins]
\label{thm:principal-saddle-portrait}
For every \(-1/10\le s\le2/5\), all forward trajectories are
complete and bounded. The stable manifold \(W^s(p)\) is a properly
embedded line in \(F>0\). Both branches escape to infinity in finite
backward time. Denote the two components of its plane complement by
\(D_F,D_n\), with \(\Gamma_F\subset D_F\) and \(n\in D_n\).
Writing \(D_{\rm c}\) for the open interior of the repelling cubic
oval, we have
\[
 \mathcal B(n)=D_n,\qquad
 \mathcal B(\Gamma_F)=D_F\setminus\overline{D_{\rm c}} .
\]
The unstable branch leaving \(p\) with \(x<x_-,\ J>0\) converges
to \(n\). The other has omega-limit set \(\Gamma_F\).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:analytic-saddle-sector} gives the forward bound
and finite backward escape for any unbounded backward branch.
By invariance of the circle, a trajectory starting in \(F>0\)
stays there. Its closure can meet only two equilibria, \(p,n\),
and only one periodic orbit, \(\Gamma_F\), by
Theorem~\ref{thm:family-global}. A forward limit set meeting either
attractor \(n,\Gamma_F\) is that attractor. Neither attractor can
occur in the backward limit set of such a trajectory, since visits to
arbitrarily small forward trapping neighborhoods at arbitrarily
negative times would force the initial point into their closures.

The Poincar\'e--Bendixson theorem now leaves only the saddle or
a homoclinic connection to it as other possibilities for a compact
limit set. Indeed any connecting orbit in such a set would have
to join the only remaining equilibrium to itself. This is impossible
by Lemma~\ref{lem:clock-scalar-comparison}, since \(p\) is off both
invariant curves. Thus every exterior trajectory approaches one of
the two attractors or lies in \(W^s(p)\). A bounded stable branch
would have backward limit \(p\), again a homoclinic connection.
Both branches therefore escape in finite backward time. Together
with local embeddedness and uniqueness, this proves properness.

Adding the point at infinity to the stable line gives a Jordan
curve on the sphere. Its plane complement has two components,
partitioned by the disjoint nonempty open sets
\[
 \mathcal B(n),\qquad \mathcal B(\Gamma_F)\cup\{F<0\}.
\]
Each set is therefore a component. The interior dynamics in
Theorem~\ref{thm:family-global} give the basin formulas.
By transversality at the saddle the two unstable branches start
on opposite sides and neither can meet the stable line again.
The branch in the sector \(x\le x_-,\ J\ge0\) remains there by
Lemma~\ref{lem:analytic-saddle-sector}. Since \(x_-<-2\), this
sector misses the circle. That branch converges to the node.
\end{proof}

\begin{figure}[!htb]
\centering
\includegraphics[width=\textwidth]{basin_portrait.png}
\caption{Basins at \(s=0\) in the original centered coordinates.
The stable manifold of the saddle separates the node and circle basins.
Its two branches are unresolved at the left scale. The right view
shows how one wraps around the attracting circle. Arrowheads indicate
forward motion. We traced the branches backward from the stable
eigendirection using the certified equilibrium cells and evaluated the
two algebraic curves directly. The drawing is numerical. Theorem~\ref{thm:principal-saddle-portrait}
proves the partition, and Appendix~\ref{sec:principal-escape-direction}
proves the two axis crossings.}
\label{fig:basin-portrait}
\end{figure}

\begin{corollary}[Open persistence of the count and basins]
\label{cor:principal-open-count}
There is a uniform positive radius about the family
\(\mathcal X+s\mathcal Z\), \(-1/10\le s\le2/5\), in the
coefficient space of planar fields of degree at most three
within which every field has precisely two nonconstant geometric
periodic orbits in the plane. Both are positive after translation by
\((95,48)\) and hyperbolic, one attracting and one repelling.
There are still exactly two sinks and one saddle. The basin formulas
of Theorem~\ref{thm:principal-saddle-portrait} hold for the continued
objects, and both stable branches still escape in finite backward time.
About the subfamily \(|s|\le1/25000\) the ten-pair realization of
Table~\ref{tab:principal-sparse-rates} also persists and remains
minimal. Algebraicity is asserted only along the displayed family.
\end{corollary}

\begin{proof}
Fix \(s\). The leading quartic part of \(H_s F\) is strictly
negative on the unit circle. Hence there are \(b_0,M>0\) such that
\(\dot F\le-b_0 F^2\) for \(F\ge M\) for every sufficiently close
field. All periodic orbits and equilibria are confined to the same
compact set \(\{F\le M\}\).

Choose disjoint small neighborhoods of the three equilibria and
two cycles. For the sinks take ellipsoids given by quadratic
Lyapunov functions. Strict entry and strictly negative divergence
persist there, excluding periodic orbits by Green's theorem.
For the saddle use a small ball. In an eigenbasis centered at the
continued saddle, the square of the unstable coordinate minus the
square of the stable coordinate has positive definite quadratic
derivative with a uniformly cubic remainder. Thus the ball contains
no entire periodic orbit.

For each cycle take a thin annulus trapping in its attracting
time direction. Indeed, in a phase of unit speed along the cycle
and a signed normal coordinate \(r\), the normal equation reads
\(\dot r=k(\theta)r+O(r^2)\) with negative mean \(\bar k\) in
this direction. Multiplying \(r\) by the periodic factor
\(\exp\int_0^\theta(\bar k-k(v))\,\dd v\) makes the linear
coefficient constant. Small opposite levels are strictly inward
and the phase increases. The one-turn map is a contraction on
the intervening section after shrinking the annulus. These strict
properties persist, giving exactly one periodic orbit there.
Any further cycle must avoid both annuli and both sink neighborhoods
entirely by trapping.

Suppose additional cycles exist for fields converging to the fixed
field. Take a point of each outside the saddle ball and pass to a
convergent subsequence. By continuous dependence on every compact
time interval and continuation, the limiting trajectory stays in
\(\{F\le M\}\) for all time and avoids the four open trapping
neighborhoods. The basin formulas place it on \(W^s(p)\) away
from \(p\), contradicting backward escape.

The equilibria continue uniquely by hyperbolicity and compactness
away from them. Points on the local stable branches reach \(F>M\)
backward, and points on the local unstable branches reach the two
different attracting neighborhoods forward. These finite orbit
segments persist by continuous dependence of the local manifolds.
The same separation and limit-set argument now applies, since the
repelling orbit still encloses just the focus and there is no
saddle connection. Both annuli can be chosen positive after translation.

On the smaller parameter interval the twenty rates depend linearly
on the translated coefficients and are strictly positive. The ninety
determinants used for minimality stay nonzero locally. Compactness
of the two closed parameter intervals gives uniform radii.
\end{proof}

\begin{corollary}[Rational and integer rates]\label{cor:rational-rates}
There exists a reversible trimolecular network with ten pairs and positive
integer rates having exactly two periodic orbits in the plane, an attracting
ellipse and a repelling cubic oval. Both are positive and hyperbolic.
\end{corollary}
\begin{proof}
For \(|s|\le1/25000\), in the rational coordinates of Section~\ref{sec:principal-equilibria}
take \(X_{\rm r}=x+86,\ Y_{\rm r}=z+83\), retaining time \(\sigma\). The field is
\[
 (P_s(X_{\rm r}-86,Y_{\rm r}-83),\ Q_s(X_{\rm r}-86,Y_{\rm r}-83)).
\]
The whole-plane count and stability follow from
Theorem~\ref{thm:family-global}. The two orbits lie in
\(|x|\le1,\ |z|\le\sqrt3\), so their images are positive.
The outer orbit has equation \((X_{\rm r}-86)^2+(Y_{\rm r}-83)^2/3=1\).

The change of scale requires a new chemical check. Write \(w_c(s)\)
for the coefficient vector of this displayed field at source \(c\)
and use Table~\ref{tab:principal-sparse-rates} with these new vectors.
For \(s_\pm=\pm1/25000\), rational coefficient extraction gives
\[
 \min_{e,\,s\in\{s_-,s_+\}} k_e(s)=\frac3{20},\qquad
 \min_{\substack{c,h\in\Delta_3\\c\ne h}}
 \prod_{s\in\{s_-,s_+\}}\det(w_c(s),h-c)=\frac9{400}.
\]
Here \(e\) runs through the twenty arrows. To reproduce the comparisons,
for a term \(a_{ij}x^iz^j\) in \(P_s\) or \(Q_s\) add
\[
 a_{ij}\binom{i}{u}\binom{j}{v}(-86)^{i-u}(-83)^{j-v}
\]
to the corresponding component at each \((u,v)\le(i,j)\) entrywise.
Affinity in \(s\) gives positive rates and preserves
every determinant sign. Thus the same graph is minimal for each of
these fixed fields by the argument of
Proposition~\ref{prop:principal-minimal-network}. For rational \(s\)
every rate is rational. Multiplying all rates by a common denominator
only changes the time scale. Section~\ref{sec:resultants} identifies
the complete rate table. At \(s=0\) the least common denominator
is \(545400000\), and the
smallest and largest scaled rates are \(81810000\) and
\(117802485828601\), respectively.
\end{proof}

\section{How coordinates and carrier geometry affect the clock}
\label{sec:clock-examples}

Changing the chemical coordinates preserves the two return maps but
changes the reaction directions available at each source. We first
determine the full chemical interval for a fixed placement, then
reduce the number of reactions by moving the coordinate axes.
Finally we vary the curves themselves to control the multipliers
and the distance between the orbits.

\subsection{The exact interval in the rational placement}
\label{sec:rational-chemical-interval}

Use \(z=\sqrt3y,\ \sigma=\sqrt3t\) and denote the velocity before
translation by \(H_s=(P_s,Q_s)\) for the parameters
\eqref{eq:two-cycle-parameters} with \(c=c_0+s\).
In \((X_{\rm r},Y_{\rm r})=(x+86,z+83)\), let \(w_{ij}=(p_{ij},q_{ij})\)
be the coefficient of \(X_{\rm r}^iY_{\rm r}^j\) in the translated
field. We write \(ij\) for the complex \((i,j)\). Put
\[
 s_{\rm L}=-\frac{4496503817969}{50300349012045},
 \qquad s_{\rm R}=\frac{7400261}{19238985}.
\]
Both ovals lie in the open quadrant throughout this interval, since
\(|x|\le1,\ |z|\le\sqrt3\) on the outer disk.

\begin{theorem}[Exact trimolecular realization and reaction counts]
\label{thm:rational-chemical-interval}
A trimolecular realization exists exactly for
\(s\in[s_{\rm L},s_{\rm R}]\). The minimum number of directed arrows
is nineteen at the two endpoints and the three interior parameters
where \(p_{00}/q_{00}\in\{1/2,1,2\}\), and twenty elsewhere on this
interval. Strongly connected realizations attain these minima.

A reversible trimolecular realization exists exactly for
\(s\in(s_{\rm L},s_{\rm R}]\). Throughout this interval the minimum is
ten reversible pairs, attainable on a connected graph.
The least number of distinct pairs needed over the whole reversible
interval is eleven, allowing both rates on a pair to vanish at the
right endpoint. A family with rates affine in \(s\) attains this bound.
\end{theorem}

\begin{proof}
At a source lacking a species, every outgoing direction has
nonnegative component in that species. In particular we need
\[
 p_{00}=\frac{31475526725783}{545400000}
              +\frac{25823428169}{40000}s\ge0,\qquad
 q_{20}=\frac{7400261}{606000}-\frac{12699}{400}s\ge0.
\]
These are exactly the two stated endpoint constraints. Moreover
\[
 q_{00}=\frac{11502567361457}{90900000}
             +\frac{330335853}{20000}s>0
\]
on \([-1/10,2/5]\), which contains the full interval. The ratio
\(p_{00}/q_{00}\) increases strictly from zero, since
\((p_{00}/q_{00})'=p_{00}'q_{00}(s_{\rm L})/q_{00}^2>0\).
It exceeds two already at \(3/8<s_{\rm R}\).

Consider the circuit in the order
\[
 00,\ 01,\ 11,\ 12,\ 03,\ 02,\ 20,\ 30,\ 21,\ 10,\ 00.
\]
In each row write \((p,q)=w_{ij}\). The last column gives the rates
toward the predecessor and successor, obtained by resolving \((p,q)\)
in the corresponding two directions.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Source & Bounds on \([-1/10,2/5]\) & Ordered rates\\
\midrule
\(00\) & \(q>0\) & \(p, q\)\\
\(01\) & \(-q>3p>0\) & \(-q,p\)\\
\(11\) & \(q>-3p>3\) & \(-p,q\)\\
\(12\) & \(-p>3q>0\) & \(-p-q,-p\)\\
\(03\) & \(-q>3p>0\) & \(p,-p-q\)\\
\(02\) & \(p,q>0\) & \(p+q,p/2\)\\
\(20\) & \(p>0\) & \(q/2,p+q\)\\
\(30\) & \(-p>3q>0\) & \(-p-q,q\)\\
\(21\) & \(-q>p>0\) & \((p-q)/2,-(p+q)/2\)\\
\(10\) & \(-p>3q>0\) & \(q,q-p\)\\
\bottomrule
\end{tabular}
\end{center}
For the bounds substitute \(s=-1/10,2/5\) into
\[
 w_{ij}=\sum_{k\ge i,\,l\ge j,\,k+l\le3}
 \binom{k}{i}\binom{l}{j}(-86)^{k-i}(-83)^{l-j}
 [x^kz^l]H_s .
\]
Each comparison is affine. Thus on the admissible interval every
rate is positive except \(00\to10\) at the left endpoint and
\(20\to02\) at the right endpoint. Deleting the single zero rate
in either case preserves the forward directed circuit.

At \(s_{\rm L}\), the negative sum \(p_{10}+q_{10}\) forces
\(10\to00\), the only arrow from \(10\) decreasing total molecularity.
Its reverse is impossible since \(p_{00}=0\).
At \(s_{\rm R}\) replace the pair joining \(02\) to \(20\) by the pair
joining \(02\) to \(11\). Leave \(20\to30\) unchanged. At \(02\)
use rates \(p+q,p\) toward \(03,11\). At \(11\) give the new arrow
rate one and subtract one from each old rate. The new direction
\((-1,1)\) is the sum of the two old directions there. These rates are
positive and the remaining path through all ten vertices is connected.

Every source is nonzero. A single outgoing direction with
two nonzero coordinates has absolute slope between \(1/3\) and \(3\).
This rules out one arrow at \(01,11,12,03,30,10\). At \(21\) the
only direction increasing the first coordinate is \((1,-1)\), also
excluded. At \(02\) and \(20\) no trimolecular arrow increases both
coordinates, so both need two arrows except at \(20\) when
\(s=s_{\rm R}\). At \(00\) the possible single rays have ratios
\(0,1/2,1,2\) since \(q_{00}>0\). Thus at most one source can use
one arrow at any parameter. This proves the directed lower bounds
and forces at least ten reversible pairs by parity.

At the three exceptional interior parameters replace the two arrows
out of \(00\) by the single arrow to \(12,11,21\), respectively,
with its rate chosen to give \(w_{00}\). The other nine vertices
retain their bidirected path and both ends still lead back to \(00\).
This gives strong connectivity with nineteen arrows in all three cases.

Finally, \(q_{20}>0\) in the interior requires an arrow from \(20\)
to a complex containing the second species. At \(s_{\rm R}\)
every such arrow vanishes, and at least ten reversible pairs
must remain. Eleven suffice. Interpolate the directed rate vectors
at the endpoints, using the directed circuit with the single zero rate
at \(s_{\rm L}\) and the modified reversible graph at \(s_{\rm R}\).
The union consists of the original ten pairs and \(02\leftrightarrow11\).
Both rates on every pair are positive in the interior, and the
coefficient vectors interpolate exactly by affinity.
\end{proof}

\subsection{Smaller reversible graphs under affine placement}
\label{sec:clock-affine-small}

An affine change of coordinates can put source vectors on lattice rays,
allowing a single outgoing arrow. A rescaling saves one pair.
A shear saves another by making the linear part diagonal at the chemical
origin.

\begin{theorem}\label{thm:clock-affine-small}
For each \(|s|\le1/25000\) the clock admits two affine placements
with the following sharp trimolecular reaction counts.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Placement & Pairs & Connected pairs & Arrows\\
\midrule
Translation and rescaling & 9 & 10 & 18\\
Translation, shear and rescaling & 8 & 9 & 16\\
\bottomrule
\end{tabular}
\end{center}
Pairs are reversible. The third column requires the reversible graph
to be connected. The directed
minima hold even with strong connectivity. Each coordinate change
depends on \(s\), and the attaining graphs are fixed. In the first
placement rational \(s\) yields rational rates. In the second the
displayed rates all exceed \(1/12\) in time \(\sigma\). Both placements
put the two cycles in the open quadrant.
\end{theorem}

\begin{proof}
Write \(p_{ij},q_{ij}\) now for the coefficients of \(x^iz^j\)
in \(P_s,Q_s\), before translation.
In the affine coordinates
\[
 X=x+C-h(z+B),\qquad Y=\lambda(z+B),\qquad \lambda>0,
\]
first translate to \((u,V)=(x+C,z+B)\), with translated polynomials
\(p(u,V),q(u,V)\) and coefficients \(\bar p_{ij},\bar q_{ij}\).
Put
\[
 (R,S)=(p-hq,q)(X+hV,V).
\]
The chemical coefficient vector \(w_{ij}\) of \(X^iY^j\) satisfies
\(\lambda^j w_{ij}=(R_{ij},\lambda S_{ij})\).
The bounds below give \(C,B>2,\ h\le0\), placing the entire
disk \(F\le0\) in the open quadrant.

\paragraph{Rational placement.}
Take
\[
\begin{gathered}
 B=83,\qquad C=\frac{30852461}{272700}-\frac{1411}{20}s,\qquad
 h=0,\\
 \lambda=\frac{N}{D},\qquad
 N=\frac{4721}{360}+\frac38s,\qquad D=\frac89-\frac34s .
\end{gathered}
\]
The choice of \(C\) gives \(S_{20}=q_{20}-3Cq_{30}-Bq_{21}=0\).
The ratio \(\lambda\) gives \(R_{12}+\lambda S_{12}=0\).
The first two columns of the table below enclose
\(D\lambda^jw_{ij}\). For each entry expand the polynomial in \(s\)
and use
\[
 \left|\sum_{k=1}^5 c_k s^k\right|
 \le\sum_{k=1}^5 |c_k|/25000^k.
\]

\paragraph{Sheared placement.}
This time choose \(B\) and \(C\) so that both \(\bar q_{20}\)
and \(\bar q_{10}\) vanish. The first equation fixes \(C\) and
the second then becomes a quadratic in \(B\),
\[
 C=\frac{q_{20}-Bq_{21}}{3q_{30}},\qquad
 E(B)=q_{10}-Bq_{11}-3C^2q_{30}+B^2q_{12}=0 .
\]
Here \(q_{30}=3/20\). Substituting \(C\) and collecting powers of
\(s\) gives
\[
 E(83.1379)\in[0.247,0.428],\qquad
 E(83.1381)\in[-0.464,-0.284].
\]
Thus a root lies between these endpoints, and it is unique there
since a quadratic cannot change sign across two distinct simple roots.
All decimal endpoints here are rational. Put
\[
 h=\frac{\bar p_{01}}{\bar q_{01}-\bar p_{10}},\qquad
 \lambda=-\frac{R_{12}}{S_{12}}.
\]
Indeed \(R_{01}=\bar p_{01}+h(\bar p_{10}-\bar q_{01})=0\),
since \(\bar q_{10}=0\). Moreover \(S_{10}=S_{20}=0\) and
\(R_{12}+\lambda S_{12}=0\).

For details of the interval calculation, use
\[
 \bar p_{ij}=\sum_{a\ge i,\ b\ge j}
 \binom ai\binom bj(-C)^{a-i}(-B)^{b-j}p_{ab},\qquad
 S_{ij}=\sum_{k=i}^{i+j}\binom ki h^{k-i}\bar q_{k,i+j-k}
\]
and the analogous formulas for \(\bar q\) and for \(R\) with
\(\bar p-h\bar q\) in place of \(\bar q\). Starting with
\(B\in[83.1379,83.1381]\), the successive bounds are
\[
 C\in[117.979,118.004],\quad h\in[-0.132,-0.130],\quad
 \lambda\in[2.98,3.05].
\]
The denominators \(\bar q_{01}-\bar p_{10}\) and \(S_{12}\) lie in
\([-135000,-133000]\) and \([5,5.1]\), respectively.
To check these enclosures and the table use
\[
 s=t/25000,\quad B=83.138+u/10000,\quad
 h=-0.131+v/1000,\quad\lambda=3.015+0.035w
\]
with \(|t|,|u|,|v|,|w|\le1\). Substitute the formula for \(C\).
At each step multiply out the denominator with its indicated sign
and bound deviations from the constant term by the sum of absolute
values of all other coefficients. Use \(\bar q_{10}=\bar q_{20}=0\)
before the shear and impose \(R_{01}=R_{12}+\lambda S_{12}=0\)
afterwards. The last two
columns enclose \(\lambda^jw_{ij}\) for this second placement.
Denote these scaled components locally by \(a,b\). The source \(ij\) denotes \(iX+jY\).

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrrr@{}}
\toprule
&\multicolumn{2}{c}{Rational placement}&\multicolumn{2}{c}{Sheared placement}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Source & \(a\)&\(b\)&\(a\)&\(b\)\\
\midrule
\(00\)&\([2845000,2847000]\)&\([1449000,1450000]\)&\([4000000,5000000]\)&\([400000,500000]\)\\
\(10\)&\([-146000,-145000]\)&\([6200,6400]\)&\([-184000,-183000]\)&\(0\)\\
\(01\)&\([12700,12900]\)&\([-3933000,-3932000]\)&\(0\)&\([-970000,-945000]\)\\
\(20\)&\([1762,1763]\)&\(0\)&\([2090,2100]\)&\(0\)\\
\(11\)&\([-580,-579]\)&\([44600,44700]\)&\([-830,-810]\)&\([10500,10900]\)\\
\(02\)&\([740,741]\)&\([33650,33660]\)&\([1290,1310]\)&\([6200,6500]\)\\
\(30\)&\([-7.1,-7]\)&\([1.96,1.97]\)&\([-8,-7]\)&\([0.44,0.46]\)\\
\(21\)&\([7.8,7.9]\)&\([-208,-207]\)&\([9,10]\)&\([-49,-47]\)\\
\(12\)&\([-12,-11]\)&\(-a\)&\([-16,-15]\)&\(-a\)\\
\(03\)&\([2.3,2.4]\)&\([-207,-206]\)&\([2.4,2.5]\)&\([-50,-48]\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Supports and minima.}
For both placements use the reversible paths
\[
 10\longleftrightarrow00\longleftrightarrow01,\qquad
 12\longleftrightarrow03\longleftrightarrow02
 \longleftrightarrow11\longleftrightarrow21
 \longleftrightarrow30\longleftrightarrow20 .
\]
In the rational placement also join \(10\) and \(01\) reversibly.
Apply Table~\ref{tab:principal-sparse-rates} to the two scaled
columns \((a,b)\) in place of \((p,q)\). At \(20\) and \(12\)
the rates toward one another are zero. At \(10\) and \(01\) the
rates toward one another also vanish in the sheared placement.
Delete these zero rates, then divide each row by \(D\lambda^j\) or
\(\lambda^j\), respectively. All remaining rates are positive.
In particular at \(03\) in the sheared placement the smaller rate is
at least \(2.4/3.05^3>1/12\). The other rows there also exceed
\(1/12\). In the first placement rational \(s\) gives rational rates.

Every nonleaf in the displayed graphs needs at least two outgoing
arrows. Indeed a lattice direction with both coordinates nonzero
has absolute slope between \(1/3\) and \(3\). All nonleaf rows lie
outside this range, except \(00\) in the rational placement.
There the slope is strictly between \(1/2\) and \(1\), impossible
for an arrow from \(00\) of molecularity at most three. Every leaf
has a nonzero vector. Summing these bounds gives eighteen and sixteen
arrows, respectively, and half as many reversible pairs.

In either placement connect the components by adding
\(00\leftrightarrow11\) with scaled rate one each way. At \(00\)
subtract one from each existing scaled rate. At \(11\) use
\(b+1,a+b+2\) towards \(02,21\), respectively. All lower bounds
persist. Ten vertices require at least nine pairs for connectedness.
In the first placement nine would give a tree with only two possible
leaves \(12,20\), hence a path with those endpoints. Their forced
neighbors are \(03,30\), respectively. Source \(02\) needs \(03\)
to increase the second coordinate, and \(21\) needs \(30\) to increase
the first. Now \(11\) must use \(02\) to increase the second coordinate
since \(03,12\) are saturated. Its remaining neighbor must be \(00,01\)
or \(10\), since joining \(21\) would omit all three. Every such choice
forces \(a+b\le0\) at \(11\), a contradiction.

For strong connectivity at the directed minima, start with the
disconnected realizations and change only three source rows.
The new targets and scaled rates are
\[
\begin{array}{c|c|c}
00&10,11&a-b,b\\
11&01,12&-a,b\\
02&03,21&b+a/2,a/2
\end{array}
\]
In the sheared placement these rates still exceed \(1/12\). The directed cycles
\(00,11,01,00\) and \(11,12,03,02,21,11\), together with the
reversible pairs \(00,10\), \(21,30\) and \(30,20\), give strong
connectivity.
\end{proof}

\subsection{A connected path with eight reversible pairs}
\label{sec:nine-complex-path}

An affine placement can remove the mixed quadratic source \(11\)
and leave just one outgoing reaction at each end of a path. We
choose the two axis directions from the quadratic part at a moving
origin, then adjust the origin and the relative scale to obtain the
two endpoint directions.

\begin{theorem}\label{thm:nine-complex-path}
For each \(|s|\le1/25000\) the clock admits an affine placement
with both cycles positive and a reversible trimolecular realization
on the path
\[
 01,\ 00,\ 10,\ 02,\ 03,\ 12,\ 20,\ 30,\ 21 .
\]
In this placement nine complexes, sixteen directed arrows and eight
reversible pairs are minimal, even allowing alternatives on all ten
trimolecular complexes.
\end{theorem}

\begin{proof}
Work in \(x,z,\sigma\) and denote by \(P_s,Q_s\) the components of
\(H_s\). In the translated coordinates
\[
 m=x+z+200,\qquad r=(3x-160z)/163-N
\]
write \(D=(P_s+Q_s,(3P_s-160Q_s)/163)\), substituting
\(x=160(m-200)/163+r+N,\ z=3(m-200)/163-r-N\).
The parameter \(N\) will lie in \([100.105,100.115]\).
Let \(D_j\) be the homogeneous terms of degree \(j\). Write
\[
 D_2=(am^2+bmr+cr^2,dm^2+emr+fr^2),\quad
 \psi(w)=(bf-ce)w^2+2(af-cd)w+ae-bd .
\]
Thus \(2\psi(w)=\det D_2'(1,w)\). The leading coefficient is
negative, the constant positive, and the roots \(t,-h\) obey
\[
 .667<t<.668,\qquad .926<h<.927.
\]
Set \(u=(1,t)\), \(v=(1,-h)\). The coefficient of \(XY\) in
\(D_2(Xu+Yv)\) is zero. Indeed its first component is
\(2a+b(t-h)-2cth=0\) by the sum and product of the roots, and
likewise for the second component.

The directions vary continuously with \(N\). Choose \(N\) so
\(D_1(v)\) is parallel to \(v\). Writing
\(E=\det(v,D_1(v))\), this is possible by the endpoint bounds
\[
\begin{array}{c|cc}
 N&h&E\\ \hline
 100.105&(.92655,.92656)&>20\\
 100.115&(.92675,.92677)&<-20
\end{array}
\]
Let \((p_{ij},q_{ij})=[X^iY^j]D(Xu+Yv)\).
The last free scale is fixed by
\[
 q_{21}>0,\qquad .196<k=-p_{21}/q_{21}<.204.
\]
Put \(A=1+kt,\ B=1-kh\) and use as concentrations
\[
 X=A(hm+r)/(t+h),\qquad Y=B(tm-r)/(t+h).
\]
Both are positive on the closed ellipse, since
\(|x+z|\le2\) and \(|(3x-160z)/163|<2\) there. The inverse
substitution is \((m,r)=Xu/A+Yv/B\).
At source \(ij\), multiply the chemical coefficient vector by
the positive number \((t+h)A^iB^j\) and write the result as
\[
 (U,V)=(A(hp_{ij}+q_{ij}),B(tp_{ij}-q_{ij})).
\]
At \(01\) we have \(U=AE=0\), and at \(21\) the sum
\(U+V=(t+h)(p_{21}+kq_{21})\) vanishes. The table gives the
strict signs and the two rates in the same scaling, in path order.
\[
\begin{array}{c|c|cc}
ij&\text{Signs}&\text{Predecessor}&\text{Successor}\\ \hline
01 & V<0 & - & -V\\
00 & V>3U>0 & V & U\\
10 & -U>V>0 & -U-V/2 & V/2\\
02 & U,V>0 & U & V+2U\\
03 & -V>3U>0 & -V-U & U\\
12 & -U>V>0 & -2U-V & -U-V\\
20 & U,V>0 & V/2 & U+V/2\\
30 & -U>3V>0 & -U-V & V\\
21 & U>0 & U & -
\end{array}
\]

Here are explicit finite checks for the inequalities. For every
polynomial tested, center each input interval at its midpoint,
multiply each nonconstant coefficient by the corresponding powers
of the half-widths and sum the absolute values. This sum is less
than the constant term for each expression asserted positive.
Use the full boxes for \(s,N\), and for \(t,h,k\) as they become
available. For each root interval test \(\psi\) positive at the
endpoint nearer zero and negative at the other. In the two rows
for \(E\), fix \(N\), check the narrower root bounds first, then
test \(E-20\) or \(-E-20\) on the indicated \(h\) interval.
For \(k\) clear the positive denominator. These checks use only
rational arithmetic.

All nine source vectors are nonzero. A single trimolecular arrow
with two nonzero components has absolute slope between \(1/3\)
and \(3\), excluding \(00,03,30\). At \(02,20\) no arrow increases
both components. At \(10,12\) an arrow decreasing the first
component by one and increasing the second has slope of absolute
value at least one. Thus all seven internal vertices require at
least two arrows, proving the minima.
\end{proof}

\subsection{Minimum number of complexes over all affine placements}
\label{sec:nine-complex-lower}

\begin{theorem}\label{thm:nine-complex-lower}
Fix \(|s|\le1/25000\). Among all invertible affine placements of
the clock keeping the ellipse in the open quadrant, every trimolecular
realization requires at least nine complexes, even without weak
reversibility. A connected reversible realization requires at least
eight pairs. Both bounds are attained by
Theorem~\ref{thm:nine-complex-path}.
\end{theorem}

\begin{proof}
We show that only \(11\) can be absent. Use the unshifted coordinates
\(m=x+z,\ r=(3x-160z)/163\), and write \(D=(P,Q)\) for the field in
these coordinates and time \(\sigma\). Denote its homogeneous terms by
\(D_j\). Write the inverse placement as \((m,r)=O+Xu+Yv\), where
\(O=(M,R)\). Interchange species if necessary so \(\det(u,v)<0\).
At a source on the \(X\)-axis the \(Y\)-component is nonnegative,
and conversely. Since
\[
 \det((m,r),D_3(m,r))=-163mr(3x^2+z^2)/60,
\]
the two rays satisfy \(u_m u_r\ge0,\ v_m v_r\le0\).
The sign of their determinant forces them to be in the first
and fourth closed quadrants, respectively, or in the opposite
two. As \(m\) ranges over \([-2,2]\) on the ellipse, we have
\[
 |M|>2,\qquad \epsilon=\operatorname{sgn}M,\qquad
 -\epsilon u\in[0,\infty)^2,\quad
 -\epsilon v\in[0,\infty)\times(-\infty,0],\qquad
 \epsilon P(O)\le0 .
\]
The last inequality follows from the constant coefficient in
chemical coordinates.

\emph{Cubic and pure quadratic sources.}
For a nonzero vector \(w\) put \(B=D_3'(w)\),
\(\delta=\det B\), and \((a,b)=-\operatorname{adj}(B)D_2(w)\).
The first sign check below gives
\[
 \delta>0,\qquad a<0,\qquad \delta^3 P(a/\delta,b/\delta)<0 .
\]
Thus \(D_3(w)=Bw/3\ne0\), and the mixed cubic vectors
\(D_3'(u)v,D_3'(v)u\) are nonzero. A vanishing pure quadratic
coefficient would give \(D_2(w)+BO=0\) for \(w=u\) or \(v\).
Then \(M=a/\delta<0\) and \(P(O)<0\), a contradiction.

\emph{Linear and constant sources.}
Let \(J=D'(O)\), and let \(A_2\) be the quadratic term of
\(D(O+w)\) in \(w\). The second sign check shows that at least
one of the following holds, with strict positivity of a polynomial's
coefficients referring to every monomial of its indicated binary degree.
\begin{enumerate}
\item \(\epsilon P(O)>0\).
\item All coefficients of \(\det(w,Jw)\) of degree two are positive.
\item All coefficients of \(-2\epsilon\det(w,A_2(w))\) of degree
three are positive.
\item \(\det J>0\) and either \(-\epsilon P(O)>0\) or
\(\operatorname{tr}J<0\).
\end{enumerate}
The first case is excluded. In the next two, evaluating at
\(w=-\epsilon u\) violates the missing-species inequality at
\(10\) or \(20\). Hence \(J\) is invertible, forcing both linear
sources. If the complex \(00\) were absent, \(P(O)=0\), so
\(\operatorname{tr}J<0\). In chemical coordinates the similar
linearization has nonnegative off-diagonal entries and nonnegative
column sums, since an arrow from a degree-one source cannot decrease
total degree. Such a matrix cannot have negative trace and positive
determinant. Indeed both diagonal entries would be negative and the
product of the off-diagonal entries at least their product.
This proves the complex bound. A connected graph on nine or more
vertices has at least eight edges.

\emph{Exact sign checks.}
We give the complete subdivision rule, implemented in
\path{test_nine_complex.py}. For any polynomial being tested
positive, first replace each coefficient \(\sum_k c_k s^k\) by
\(c_0-\sum_{k>0}|c_k|/25000^k\) in the nonnegative variables
specified below. Accept a strict sign when every Bernstein
coefficient is positive. Bisect at midpoints whenever the required
sign or disjunction has not been certified.

For the first check use \(w=(U,\eta V)\), \(\eta=\pm1\), on
\(U,V\ge0,\ U+V=1\). These charts suffice by even homogeneity.
Apply the rule separately to \(\delta,-a,-\delta^3P(a/\delta,b/\delta)\)
in degrees \(4,4,12\), dividing each monomial coefficient of
\(U^{d-j}V^j\) by \(\binom dj\). For \(\eta=-1\) the leaf counts
are \(3,3,4\), with depths \(2,2,3\). For \(\eta=1\) no split is needed.

For the second check put \(M=\epsilon(2+U),\ R=\eta V\) with
\(U,V\ge0\). Apply the coefficient bound after this substitution.
For each polynomial of total degree \(d\) in \(U,V\), substitute
\[
 U=\frac{64\lambda(1-\rho)}{1-\lambda},\qquad
 V=\frac{64\lambda\rho}{1-\lambda}
\]
and multiply by \((1-\lambda)^d\). Use bidegree \((d,d)\) on the
unit square. A term \(cU^iV^j\) contributes in row \(k=i+j\),
column \(l=j,\ldots,d-i\), the amount
\[
 \frac{c\,64^k\binom{d-k}{l-j}}{\binom dk\binom dl}.
\]
Accept a box as soon as one of the four alternatives holds on it.
Alternate bisection in \(\rho,\lambda\), starting with \(\rho\).
The resulting covers have the following sizes.
\[
\begin{array}{c|rrrr}
(\epsilon,\eta)&(-,-)&(-,+)&(+,-)&(+,+)\\ \hline
\text{Leaves}&23&39&80&4\\
\text{Maximum depth}&8&14&12&2
\end{array}
\]
All multipliers used in the compactification are positive at finite
points. The two tables of checks therefore cover the stated domains.
\end{proof}

\subsection{An integer clock farther from neutral stability}
\label{sec:conditioned-integer-clock}

The small exponents in Table~\ref{tab:conditioning} depend on the
carrier geometry. We now vary \(a,r,c\) in the clock field, allowing
\(L\) to change sign on the elliptic disk. In coordinates
\(x,z=\sqrt3\,y,\ \sigma=\sqrt3\,t\), put
\[
 F=x^2+z^2/3-1,\quad L=-9x/8-3z/8+r,\quad G=\ell^3+FL,\;
 K=5ac-2(x-z/3).
\]
The velocity is
\begin{equation}\label{eq:clock-examples-field}
 H=\frac{2FT_G-3GT_F+K\bigl(\ell T_G+(0,3G)\bigr)}{5a},
 \qquad T_S=(S_z,-S_x).
\end{equation}

\begin{theorem}\label{thm:conditioned-integer-clock}
A connected reversible trimolecular network on ten complexes with ten
reversible pairs and primitive positive integer rates between \(190\)
and \(59\,170\) has exactly two nonconstant periodic orbits in the real
plane. These are a positive attracting ellipse and a positive repelling
cubic oval, with nontrivial return multipliers satisfying
\[
  \log\mu_F<-3/8,\qquad \log\mu_G>11/200.
\]
The distance between the orbits exceeds \(1/154\) in the centered
unit-circle coordinates and \(1/924\) in chemical coordinates.
Every trimolecular realization of this field in the displayed
chemical coordinates needs at least twenty directed reactions.
\end{theorem}

\begin{proof}
Take \(a=5/4,\ r=0,\ c=16/25\), so \(C=-1\).
Write \(U=x+z,\ h=a-x\). Completing a square gives
\[
 64G=P(U)-240(x-29/40)^2,\qquad P(U)=23/20+24U-8U^3.
\]
The signs at \(-\infty,-1,0,1,2\) are \(+,-,+,+,-\).
The two largest roots bound a compact regular oval, with \(G>0\)
inside. Its disk contains the point \(x=29/40,\ U=1\) in \(F<0\)
and misses the ellipse, where \(G=-h^3<0\). Thus it lies strictly
inside the ellipse. On the oval
\(240(x-29/40)^2\le P(1)=343/20\), hence \(h>9/35\).
Since \(S=-L\le3\sqrt3/4<13/10\) on the elliptic disk,
\[
 1-x^2-y^2=h^3/S>(9/35)^3/(13/10)>1/77
\]
on the inner oval. This gives the first distance bound.

\paragraph{A chart regular at \(L=0\).}
We give the multiplier calculation for general \(a>1\) with the
same nesting of regular ovals and \(G>0\) inside the cubic oval.
Put \(M_j=SK+jh^2\), using \(j=3\) for the ellipse
and \(j=2\) for the cubic. Denote the two disks by \(\mathcal D_j\).
On the larger disk take
\[
 \xi=1/h,\quad B=S/h,\quad A=F/h^2,\quad W=-G/h^3=1+BA,
 \quad T=K/h=4+16B/9+C\xi .
\]
The Jacobian of \((\xi,B)\) is \(3/(8h^3)>0\).
Set \(D_j=j+BT=M_j/h^2,\ N=D_3+BA=D_2+W\).
After multiplying the transformed field by \(40a/(3h^2)>0\),
\eqref{eq:clock-examples-field} gives
\[
 \dot\xi=A(T-2A)+N A_B,\quad
 \dot B=-N A_\xi,\quad
 \dot A=A A_\xi(T-2A),\quad
 \dot W=-3A A_\xi W .
\]
Indeed, writing \(H=(P_H,Q_H)\), the one-form
\(5a(P_H\dd z-Q_H\dd x)\) becomes
\(h^5((T-2A)\dd W+3W\dd A)\).
On \(A=0\) the scaled velocity is \(D_3(A_B,-A_\xi)\),
and on \(W=0\) it is \((D_2/B)(W_B,-W_\xi)\).
Throughout the inner disk \(B>0\) follows from \(W\le0,\ A<0\).
The gradients on the two ovals are nonzero by regularity.

Suppose \(M_j>0\) on \(\mathcal D_j\) for both \(j\). Both ovals
are then clockwise periodic orbits. The cofactor integrals are
\[
 \log\mu_F=\oint_{A=0} -\frac{T}{D_3}\dd B,\qquad
 \log\mu_G=\oint_{W=0} -\frac{3}{B D_2}\dd B .
\]
The \(\xi\)-derivatives of the coefficients are
\(-3C/D_3^2,3C/D_2^2\), respectively.
Green's theorem and the Jacobian give
\begin{equation}\label{eq:clock-examples-exponents}
 \bigl(\log\mu_F,\log\mu_G\bigr)
 =\frac{9C}{8}
 \left(\iint_{\mathcal D_3}\frac{h}{M_3^2}\dd x\dd z,\
       -\iint_{\mathcal D_2}\frac{h}{M_2^2}\dd x\dd z\right).
\end{equation}
For our parameters \(K\ge4-4/\sqrt3>0\) on the elliptic disk.
Thus \(M_2>0\) on the cubic disk since \(S>0\) there. Moreover
\[
 16M_3=12x^2+4z^2-48x+24z+75\ge75-\sqrt{4032}>0
\]
on the elliptic disk. A second periodic orbit on the cubic would
give four intersections with a generic line through both interiors.
Lemma~\ref{lem:clock-scalar-comparison} excludes all periodic orbits
off the two curves, since \(C\ne0\).

\paragraph{Polynomial tests for the two integrals.}
For a subdomain \(E_j\subseteq\mathcal D_j\) and any continuous nonzero
test \(\chi_j\), Cauchy--Schwarz gives
\[
 \iint_{\mathcal D_j}\frac{h}{M_j^2}\dd x\dd z
 \ge \frac{\big(\iint_{E_j}h\chi_j\dd x\dd z\big)^2}
 {\iint_{E_j}h M_j^2\chi_j^2\dd x\dd z}.
\]
For \(E_3\) take the full disk \(x=s,\ z=\sqrt3\,t\),
\(s^2+t^2\le1\), and set
\[
 \chi_3=10+15x-7z+8x^2-9xz+z^2 .
\]
For \(E_2\) map the same unit disk by
\[
 U=(41+43s)/48,\quad
 \beta=1/4+s/25,\quad x=29/40+\beta t,\quad z=U-x,
 \quad\chi_2=5-4s+2t.
\]
The change is injective with absolute Jacobian
\(43\beta/48\). To check inclusion put \(b=-1/24,\ d=7/4\).
The chord joining \(P(b)\) and \(P(d)\) is positive and
\[
 P(U)>8(U-b)(d-U)(U+b+d)\ge240\beta^2(1-s^2).
\]
For the last inequality cancel \(1-s^2\) in the interior. The
difference \(8(43/48)^2(U+b+d)-240\beta^2\) is concave in \(s\)
and positive at both ends. This proves inclusion in the oval disk.

Let \(\langle\cdot\rangle\) denote uniform average on the unit disk
of \(s,t\). For \(J_3=1,\ J_2=43\beta/48\) the required moments are
\[
 \begin{array}{c|cc}
 j&\langle J_j h\chi_j\rangle&
 \langle J_j hM_j^2\chi_j^2\rangle\\\hline
 3&195/16&9830679/4096<2401\\
 2&194747/360000>27/50&337001121827250587/18119393280000000<93/5
 \end{array}
\]
They follow by expansion using
\(\langle s^{2i}t^{2k}\rangle=(2i)!(2k)!/
 (4^{i+k}i!k!(i+k+1)!)\) and zero odd moments.
Multiplying the squared first column divided by the second by
\(9\pi\sqrt3/8\) and \(9\pi/8\), respectively, and using
\(\pi>3.14,\ \sqrt3>1.73\) proves the asserted strict bounds.

\paragraph{Integer realization.}
Set
\[
 \binom{x+7}{z+39/4}=\frac34
 B_0\binom XY,\quad B_0=\begin{pmatrix}7&1\\1&7\end{pmatrix}.
\]
The inverse affine map sends the closed elliptic disk to positive
concentrations by direct substitution. Its least singular value
is \(1/6\), and \(z=\sqrt3\,y\) weakly expands distances.
This proves the second distance bound. Use the pushforward of
\((6400/3)H\). The ten complexes form the following reversible
circuit, each source having arrows to its predecessor and successor.
The last two columns are the coefficients of \(X^iY^j\).
\[
 \begin{array}{c|rr|rr}
 ij&\text{Predecessor}&\text{Successor}&p_{ij}&q_{ij}\\\hline
 30&11712&8880&-20592&8880\\
 21&17808&576&16656&-17232\\
 02&302&52330&604&52028\\
 03&11712&3120&3120&-14832\\
 12&11472&288&-11472&10896\\
 10&2617&36782&-36782&5234\\
 00&10472&20908&10472&20908\\
 01&59170&190&190&-59170\\
 11&12528&7640&-4888&-7640\\
 20&668&42840&42172&668
 \end{array}
\]
Indeed, expanding \((6400/3)(4/3)B_0^{-1}H\) after substitution
gives the last two columns, as does summing the weighted outgoing
directions in each row. The rates have gcd one. Every
\(q_{ij}/p_{ij}\) has reduced denominator at least \(19\), so no
single available direction suffices at any source. This gives
the stated minimum.
\end{proof}

\subsection{Two paths with seven reversible pairs}
\label{sec:seven-reversible}

If the reaction graph may be disconnected, we can delete the middle
link \(10\leftrightarrow02\) of the path in
Theorem~\ref{thm:nine-complex-path} by changing the speed and placement.

\begin{theorem}\label{thm:seven-reversible}
The two reversible paths
\[
 01,\ 00,\ 10\qquad\text{and}\qquad 02,\ 03,\ 12,\ 20,\ 30,\ 21
\]
admit positive rates realizing the two original curves of
\eqref{eq:two-cycle-parameters} after an affine placement, at a speed
\(23.81<c<23.82\) outside the original parameter interval.
Both ovals lie in the open quadrant and are hyperbolic, the outer
one repelling and the inner one attracting. They are the only
nonconstant periodic orbits in the plane.

The same graph also admits a real analytic family in which two
nested algebraic cycles exchange their stabilities across a period
annulus. On either side these two cycles are hyperbolic, positive
and the only nonconstant periodic orbits in the plane. Each field
just described requires at least fourteen directed arrows in its
displayed coordinates.
\end{theorem}

\begin{proof}
Put \(R=-r/a\) and divide both \(x,z\) in
\eqref{eq:clock-examples-field} by \(a\), denoting the new coordinates
by \(x,z\) again. The resulting field is \(a^2D/5\), where
\[
\begin{aligned}
 f&=x^2+z^2/3-1/a^2,\qquad
 g=(x-1)^3+f(-9x/8-3z/8-R),\\
 D&=2fT_g-3gT_f+(5c-2x+2z/3)
       \big((x-1)T_g+(0,3g)\big).
\end{aligned}
\]
Consider two choices with one free parameter \(v\) each:
\[
 \begin{array}{c|ccc}
 &a&R&c\\\hline
 \mathrm I&101/100&471/8&v\\
 \mathrm{II}&\sqrt2&v&4(9+4v)/45+\delta
 \end{array}
\]
We first take \(\delta=0\). In I we will have \(23.81<v<23.82\),
and in II \(7<v<8\). In both cases
\(-r>\max\{a^3,3\sqrt3/4\}\) and \(5ac>4/\sqrt3\).
Since \(c_*=4(9+4R)/45\), we have \(c>c_*\) in I and
\(c-c_*=\delta\) in II. The dynamical conclusions therefore follow
from Theorem~\ref{thm:clock-classification} once we show feasibility.

Use \(V=(v,b,d,h,s,k)^{\mathsf T}\), and take the placement
\[
 x=X+hY/k-b,\qquad z=sX+Y/k-d .
\]
Define
\[
 \binom{p_{ij}}{q_{ij}}
 =[u^iw^j]\begin{pmatrix}1&-h\\-ks&k\end{pmatrix}
 D(u+hw-b,su+w-d).
\]
For \(k>0,\ 1-hs>0\), the concentration coefficients are
\(k^{-j}(p_{ij},q_{ij})\) up to a common positive time scaling.
The missing source \(11\) and the four endpoint directions require
\[
 A=(q_{10},p_{01},p_{11},q_{11},p_{02},p_{21}+q_{21})^{\mathsf T}=0 .
\]
The remaining strict tests are positivity of the entries in
\[
\begin{aligned}
 \mathcal L=\big(&-q_{01},-p_{10},q_{02},p_{21},
 p_{00},2q_{00}-p_{00},p_{00}-q_{00},\\
 &p_{03},-q_{03}-3p_{03},q_{12},-p_{12}-q_{12},
 p_{20},q_{20},q_{30},-p_{30}-3q_{30}\big).
\end{aligned}
\]

Here is a rational box calculation for both choices.
In each column take the closed box of sup radius \(\rho=10^{-7}\)
with center \(V_0\) given by
\[
 10^{12}\big(V_0^{\mathrm I}\ \ V_0^{\mathrm{II}}\big)=
 \begin{pmatrix}
 23815016481196&7322334668015\\
 171188226993598&24398437378466\\
 68720335394541&14772494211178\\
 447625058681&339187429881\\
 -779560447299&-590028890325\\
 1182589988802&1105448397545
 \end{pmatrix}.
\]
Throughout these boxes \(k>1,\ 0<h<1,\ -1<s<0\), and
\(b-hd>19,\ d-sb>29\). Thus the ellipse lies in the open
quadrant by inversion, since \(|x|<1,\ |z|<2\) on its disk.

Put \(J=A'(V_0),\ B(V)=V-J^{-1}A(V)\). For a polynomial \(P\) let
\(e(P)=\sum_{\alpha\ne0}|[t^\alpha]P(V_0+\rho t)|\). Direct expansion
gives
\[
\begin{array}{c|cc}
 &\mathrm I&\mathrm{II}\\\hline
 \det J &>10^{22}&<-10^{12}\\
 \|B(V_0)-V_0\|_\infty &<5\cdot10^{-13}&<5\cdot10^{-13}\\
 \max_i e(B_i)&<13\cdot10^{-12}&<4\cdot10^{-12}\\
 \min_{P\in\mathcal L}(P(V_0)-e(P))&>8&>1
\end{array}
\]
To reproduce the bounds, extract the coefficients of \(u,w\) in
the displayed formula. In any resulting polynomial use
\([t^\alpha](V_0+\rho t)^\beta=
 \binom\beta\alpha V_0^{\beta-\alpha}\rho^{|\alpha|}\)
for \(\alpha\le\beta\), with zero otherwise. The linear part of
\(A(V_0+\rho t)\) gives \(\rho J\). Combine like powers before
summing absolute values.

It follows that \(B\) maps each box into its interior. Since
\(\deg B_i\le6\), the maximum row sum of \(|B'|\) is at most
\(6\max_i e(B_i)/\rho<1\). Hence each box has a fixed point,
giving \(A=0\) and \(A'=J(I-B')\) invertible there. In II the
implicit function theorem continues this solution analytically for
small \(\delta\), with all strict inequalities preserved.

At each leaf the vector is a positive multiple of its unique
outgoing direction. At the five internal sources the rates to
the predecessor and successor, before multiplication by \(k^{-j}\),
are
\[
 \begin{array}{c|cc}
 ij&\text{Predecessor}&\text{Successor}\\\hline
 00&q&p\\
 03&-q-p&p\\
 12&-2p-q&-p-q\\
 20&q/2&p+q/2\\
 30&-p-q&q
 \end{array}
 \qquad(p,q)=(p_{ij},q_{ij}).
\]
All are positive by the tests in \(\mathcal L\).
No internal source can use just one arrow. At \(00\) the slope
is strictly between \(1/2\) and \(1\), and at \(03,30\) its
absolute value lies outside \([1/3,3]\). At \(12\) the only arrow
increasing the second coordinate has slope \(-1\), while at \(20\)
no arrow increases both coordinates. Thus the four leaves and five
internal sources require at least fourteen arrows even allowing all
trimolecular targets.
\end{proof}

\begin{corollary}\label{cor:seven-moduli}
The same two paths realize a two-parameter analytic family of
pairwise affinely inequivalent pairs of algebraic limit cycles.
Their shape parameters \((a,-r/a)\) fill an open set.
\end{corollary}

\begin{proof}
Allow \(a\) to vary near \(\sqrt2\) in II. The implicit solution
is analytic in \((a,\delta)\). At \(a=\sqrt2,\ \delta=0\) put
\(U=-J^{-1}\partial_\delta A\), using the same fixed matrix \(J\).
The coefficient rule above gives
\[
 25.94<U_1(V_0)<25.95,\qquad
 \|U(V_0)\|_\infty<76,\qquad \max_i e(U_i)<10^{-5}.
\]
At the fixed point \(\partial_\delta V=(I-B')^{-1}U\).
Since \(\|B'\|_\infty<0.00024\), its first coordinate exceeds
\(25\). Thus \((a,\delta)\mapsto(a,R)\) has nonsingular derivative.
Restrict to a neighborhood on one side of \(\delta=0\).

In the original unit-circle coordinates an affine equivalence
must take outer to outer, hence is orthogonal. The cubic is
irreducible, since otherwise its regular oval would be an ellipse,
contrary to Theorem~\ref{thm:overview-ellipses}. The two cubic equations
therefore agree up to a nonzero real scalar by B\'ezout. Restriction
to the circle and taking real cube roots gives equality of the two
affine forms \(x-a\) up to a scalar. Unit norm of their linear parts
and positivity of both \(a\)'s force the scalar to be one. Comparing
the remaining multiples of \(x^2+y^2-1\) gives equality of \(r\).
\end{proof}

\subsection{Two cycles with separation tending to the outer radius}
\label{sec:clock-wide-gap}

Geometric separation and transverse stability can behave quite
differently. In the following family the inner oval contracts toward
the center while the outer circle stays fixed. Both multipliers
nevertheless tend to one.

\begin{proposition}\label{prop:clock-wide-gap}
In the family of Section~\ref{sec:clock-green} take any
real \(a\ge6\) and put
\[
 \kappa=4a^2+13,\qquad r=-a(a^2+1),\qquad
 c=(16a^2+25)/45 .
\]
There are exactly two periodic orbits in the plane, an attracting
unit circle and a repelling cubic oval, both hyperbolic. The inner
oval lies in \(x^2+y^2<49/(4a^2)\).
In time \(\sigma=\sqrt3\,t\) the chemical coordinates
\[
 X=x+a(4a^2+16)/3,\qquad
 Y=\sqrt3\,y+a(8a^2+29)/6
\]
give a reversible trimolecular realization on the same triangle and
seven-cycle as in Table~\ref{tab:principal-sparse-rates}. Every directed rate is at least \(3/20\).
In these fixed coordinates ten reversible pairs and twenty directed
arrows are minimal. Rational \(a\) gives rational rates, hence integer
rates after a common change of time scale.
\end{proposition}

\begin{proof}
Write \(\rho^2=x^2+y^2\) and \(b=9x/8+3\sqrt3\,y/8\), so
\(|b|\le 3\sqrt3\,\rho/4\). Here \(C=-3a,\ 5ac>4/\sqrt3\) and \(-r>\max\{a^3,3\sqrt3/4\}\),
so Theorem~\ref{thm:clock-classification} gives the count and stability.
On the inner oval
\[
 a^3\rho^2\le(a^3+a+b)\rho^2
   =a+b+3a^2x-3ax^2+x^3\le a+(3a^2+2)\rho .
\]
Hence \(a\rho<7/2\) by the quadratic inequality. The distance between
the two ovals in centered coordinates exceeds \(1-7/(2a)\). The
chemical transformation expands distances weakly, and both images
lie in the positive quadrant.

Use the field \eqref{eq:clock-examples-field} in \(x,z,\sigma\).
Let \(w_{ij}\) be the vector coefficient of \(X^iY^j\) after
the stated substitution for \(x,z\). For each source \(s\) with
neighbors \(s_1,s_2\), solve
\((s_1-s,s_2-s)(k_1,k_2)^{\mathsf T}=w_s\) using the two
directions as columns. To check the rate floor, expand
\(a(k_i-3/20)\) in \(t=a-6\). The least coefficients, in the
source order displayed below and with the targets in the order
of Table~\ref{tab:principal-sparse-rates}, are
{\footnotesize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrr}
 s&00&10&01&20&11&02&30&21&12&03\\ \hline
 k_1&64/405&128/405&128/135&16/45&32/45&16/135&2/15&2/15&2/9&2/9\\
 k_2&64/135&16/45&32/135&1/60&32/45&112/135&0&4/15&4/9&2/45
\end{array}
\]}
The zero entry is the identically constant rate \(3/20\).
For minimality, in the same row and column order the signs below
apply to \emph{every} coefficient through the actual degree of
\(a\det(w_s,h-s)\) in \(t\), with the diagonal omitted.
\[
\begin{array}{c|cccccccccc}
 &00&10&01&20&11&02&30&21&12&03\\ \hline
00& *&-&+&-&-&+&-&-&-&+\\
10& +&*&-&-&-&-&-&-&-&-\\
01& -&+&*&+&+&+&+&+&+&+\\
20& +&+&+&*&+&+&-&+&+&+\\
11& +&+&+&-&*&+&-&-&-&+\\
02& -&-&-&-&-&*&-&-&-&+\\
30& +&+&-&+&-&-&*&-&-&-\\
21& -&-&-&-&-&-&+&*&-&-\\
12& +&+&+&+&+&+&+&+&*&-\\
03& -&+&-&+&+&-&+&+&+&*
\end{array}
\]
These two tables use polynomial expansion only. Explicitly, with
\(\alpha=X-x,\ \beta=Y-z\), add
\(\binom{m}{i}\binom{n}{j}(-\alpha)^{m-i}(-\beta)^{n-j}
[x^mz^n]a(P,Q)\) over \(m\ge i,\ n\ge j,\ m+n\le3\)
to obtain \(a w_{ij}\), then substitute \(a=t+6\).
Every source needs at least two arrows, since its vector is parallel
to no available direction. Summing outdegrees proves both minima.
\end{proof}

\paragraph{Asymptotic separation and multipliers.}
In scaled coordinates \((\xi,\eta)=(ax,ay)\), \(G/a\) equals
\(1+3\xi-\xi^2-\eta^2+O(a^{-2})\) uniformly on bounded sets,
also after one differentiation. The limiting radial derivative
at the positive root in direction \(\theta\) is
\(-\sqrt{9\cos^2\theta+4}\). Thus the scaled oval has radial
error \(O(a^{-2})\) from the circle of radius \(\sqrt{13}/2\)
centered at \((3/2,0)\), uniformly by the implicit function theorem.
The gap in \(x,y\) is \(1-(3+\sqrt{13})/(2a)+O(a^{-3})\). The
inner area in \(x,z\) is \(13\pi\sqrt3/(4a^2)+O(a^{-4})\).
Uniformly on the outer disk \(M_j/a^6\to16/9\) and \(h/a\to1\).
Consequently \eqref{eq:clock-examples-exponents} gives
\[
 \log\mu_F\sim-\frac{2187\pi\sqrt3}{2048}\,a^{-10},
 \qquad
 \log\mu_G\sim\frac{13}{4}\frac{2187\pi\sqrt3}{2048}\,a^{-12}.
\]

\section{A trimolecular obstruction for pairs of ellipses}
\label{sec:two-circle-obstruction}

The two cycles constructed above have carriers of degrees two and
three. Could one replace the cubic oval by a second ellipse? The
following result proves Theorem~\ref{thm:overview-ellipses} and
distinguishes the positive quadrant from the rest of the plane.

\begin{theorem}[Ellipses in the quadrant and in the plane]
\label{thm:three-conic-exclusion}
A planar trimolecular mass-action field has at most one elliptical
limit cycle in \(\Rpos^2\), even without weak reversibility. This
is sharp by Theorem~\ref{thm:two-cycle}. In the whole plane it has
at most two. If there are two, their quadratic parts are proportional
and the field has nonradial cubic top.
In fact, every real planar field of degree at most two, or of degree
three with radial top, has at most one elliptical limit cycle.
\end{theorem}

We first treat ellipses with proportional quadratic parts. A common
linear change turns them into circles, so the chemical axes become
two rays in the circle plane. For acute and right angles, projecting
a center onto one ray forces an outward velocity. For obtuse angles
the signs force the line of centers to cut a bounded segment in the
quadrant. Counting equilibria on that segment contradicts the index
on a large triangle. Finally we use projective tangency to show why
the common change to circles suffices.

\subsection{Chemical signs and the two-circle normal form}
Write a cubic field as
\begin{equation}
P=\sum_{i+j\le3}p_{ij}x^iy^j,
\qquad Q=\sum_{i+j\le3}q_{ij}x^iy^j,
\label{eq:two-circle-coefficients}
\end{equation}
and define its chemical facet margin
\begin{equation}
m_{\rm chem}(P,Q)=
\min_{0\le j\le3}
\left\{p_{0j},\ q_{j0},\
       -\bigl(p_{j,3-j}+q_{j,3-j}\bigr)\right\}.
\label{eq:strict-chemical-margin}
\end{equation}
Every mass-action field of molecularity at most three satisfies
\(m_{\rm chem}\ge0\): a reaction from a source with no \(x\), respectively
no \(y\), cannot decrease that coordinate; a reaction from a source of
total molecularity three cannot increase total molecularity.
Strict inequality is the interior of this coefficient cone. By
Lemma~\ref{lem:complete-source-cone}, this strict interior is exactly the set
of fields admitting a positive realization on the complete reversible graph.
On the boundary we will use only the closed inequalities. In particular,
the index argument below needs no assumption on the reaction graph.
To allow different concentration units on the two axes, define
\(m_{\alpha,\beta}\) by replacing the last entry in
\eqref{eq:strict-chemical-margin} by
\(-(\alpha p_{j,3-j}+\beta q_{j,3-j})\), where \(\alpha,\beta>0\).
The original margin is \(m_{1,1}\).

For reference, the two nonconcentric normal-form circles and their auxiliary
linear factors can be written
\begin{align}
f_0&=u^2+v^2-1,&
f_1&=(u-x_0)^2+v^2-r^2,\\
g_0&=a_2+a_1u+a_3v,&
g_1&=g_0+2a_0x_0,\\
\lambda_N&=\frac{1-r^2+x_0^2}{2x_0},&
R_N&=a_0f_0+(u-\lambda_N)g_0=a_0f_1+(u-\lambda_N)g_1.
\label{eq:two-circle-normal-data}
\end{align}
The classified field is compactly represented by
\begin{equation}
P_N=vR_N,
\qquad Q_N=\frac12f_0g_1-uR_N.
\label{eq:two-circle-normal-field}
\end{equation}
Case II has \(x_0>0,r>0,x_0+r<1\), while Case III has
\(r>0,x_0>r+1\).  In both cases the limit-cycle conditions include
\begin{equation}
\Delta_0=a_1^2+a_3^2-a_2^2<0,
\qquad
\Delta_1=r^2(a_1^2+a_3^2)-D_N^2<0,
\quad D_N=a_2+(2a_0+a_1)x_0.
\label{eq:two-circle-discriminants}
\end{equation}

\begin{theorem}[Affine two-circle obstruction]
\label{thm:two-circle-obstruction}
Let a classified Case-II or Case-III field have both circles as limit
cycles. Suppose the invertible placement
\[
 (u,v)^{\mathsf T}=b+\mathsf{B}(x,y)^{\mathsf T},\qquad \mathsf{B}=(b_1\ b_2),
\]
puts both circles strictly in the positive chemical quadrant.
The transformed field satisfies
\(m_{\alpha,\beta}<0\) for every \(\alpha,\beta>0\).
\end{theorem}

The mixed coefficient of the common quadratic part is \(2b_1\cdot b_2\).
We treat its two signs separately. Write \(F_N=(P_N,Q_N)\).
Direct differentiation of \eqref{eq:two-circle-normal-field} gives the two
Darboux identities
\begin{equation}
\dot f_0=vf_0g_1,
\qquad
\dot f_1=vf_1g_0.
\label{eq:two-circle-darboux}
\end{equation}
The inequalities \eqref{eq:two-circle-discriminants} keep the linear
factors nonzero on their respective circles.  The separation geometry puts
\(\lambda_N\) off both circles, so the vector field is nonzero everywhere on either
circle; in particular, all four diameter endpoints are nonstationary.
If \(a_0=0\), then \(g_0=g_1\), and
\[
\frac{f_0}{f_1}\quad\hbox{near \(f_0=0\)},\qquad
\frac{f_1}{f_0}\quad\hbox{near \(f_1=0\)}
\]
are regular local first integrals.  The circles are disjoint, their gradients
do not vanish, and their vector fields are nonzero; compactness therefore
gives nearby regular closed invariant levels on which the flow is periodic.
Each circle would lie in a period annulus rather than be a limit cycle.
Consequently,
\begin{equation}
a_0\ne0.
\label{eq:two-circle-a0-nonzero}
\end{equation}

\begin{lemma}[Projection onto a chemical axis]
\label{lem:circle-foot}
If \(b_1\cdot b_2\ge0\), one of the missing-species velocities is
negative somewhere on its positive chemical axis.
\end{lemma}
\begin{proof}
Put \(\sigma_1=\operatorname{sgn}\det \mathsf{B},\ \sigma_2=-\sigma_1\).
On the \(j\)th axis the missing species has velocity
\(\sigma_j\det(b_j,F_N)/|\det \mathsf{B}|\). Choose \(j\) with
\(\sigma_j a_0>0\), and abbreviate \(\sigma=\sigma_j,\ w=b_j=(U,V)\).
If this velocity is everywhere nonnegative its leading cubic
coefficient gives
\[
 0\le 2\sigma\det(w,F_{N,3}(w))
 =-\sigma\|w\|^2\big(2a_0\|w\|^2+U(a_1U+a_3V)\big).
\]
In particular \(\sigma U(a_1U+a_3V)<0\).

The first center has positive chemical coordinates \(c=-\mathsf{B}^{-1}b\)
by convexity. Its orthogonal projection \(z_*\) onto \(b+\mathbb Rw\)
has ray parameter
\(c_j+c_{3-j}(b_1\cdot b_2)/\|w\|^2>0\).
Both \(f_i\) are positive on the whole line since it misses both
closed disks. At \(z=z_*+tw\) for \(t\ge0\) we have
\[
 0\le\sigma\det(w,F_N(z))
 =\tfrac12 f_0(z)\,\sigma U g_1(z)-t\|w\|^2\sigma R_N(z).
\]
Thus \(\sigma U g_1\) starts nonnegative and decreases strictly.
At its zero \(t_0\ge0\) we have \(\sigma R_N=\sigma a_0 f_1>0\).
Just beyond \(t_0\) both terms are negative, a contradiction.
\end{proof}

\begin{lemma}[Position of the line of centers]
\label{lem:two-circle-closed-signs}
Under the hypotheses of Theorem~\ref{thm:two-circle-obstruction},
suppose that \(b_1\cdot b_2<0\) and \(m_{\alpha,\beta}\ge0\).
Writing \(b_i=(u_i,v_i)^{\mathsf T}\), we have
\(v_1v_2>0\) and \(u_1u_2<0\).
\end{lemma}

\begin{proof}
Consider the sector of directions spanned by \(b_1,b_2\). We show
it misses the line \(v=0\) except at zero. In the following homogeneous
calculation we may change signs of \(u,v\) or exchange the species.
Indeed the cubic part in normal coordinates satisfies
\[
 2(P_3^N,Q_3^N)=(v,-u)\Phi+v(u,v)L,\qquad
 \Phi=M(u^2+v^2)+uL,\quad M=2a_0,\quad L=a_1u+a_3v.
\]
Reflection of either coordinate preserves this form, negating \(M,a_1\).
Let \(N\) be the linear functional \((\alpha,\beta)\mathsf{B}^{-1}\), positive
on both rays. The polynomial \(2N(P_3^N,Q_3^N)\) has nonpositive
coefficients in the two ray coordinates. This remains true under
positive rescaling of the rays.

Suppose the sector contains \((1,0)\), reversing \(u\) if needed.
Normalize \(N=(1,h)\), and put \(A=M+a_1\). The polynomial is now
\[
 D=(v-hu)\Phi+v(u+hv)L .
\]
It cannot vanish identically. Its \(v^3,u^2v,u^3\) coefficients are
\(M+ha_3,\,2A-M-ha_3,\,-hA\). If all three vanish then \(A=0\),
and the \(uv^2\) coefficient \(2a_3-2hM\) cannot also vanish.
Thus \(D<0\) in the sector interior.

\emph{Interior case.} Since \(D(1,0)=-hA<0\), we may reflect \(v\)
to have \(h,A>0\). Normalize the rays to \((r,-1),(s,1)\),
where \(r>h\) and \(s>-h\) by positivity of \(N\). Put
\(f(t)=\Phi(t,1)=At^2+a_3t+M\) and \(l(t)=L(t,1)\).
The missing-species signs on the two rays give
\(f(-r)\le0\le f(s)\), since
\(\det((u,v),2(P_3^N,Q_3^N))=-(u^2+v^2)\Phi\).
Also
\[
 0\le D(-r,1)=(1+hr)f(-r)-(r-h)l(-r).
\]
Thus \(l(-r)\le0\), so \(f(-r)=M(1+r^2)-r l(-r)\le0\)
implies \(M<0\). By convexity \(f<0\) on \((-r,0]\), hence
\(s>0\) and \(l(s)>0\). Now
\[
 0\ge D(s,1)=(1-hs)f(s)+(s+h)l(s)
\]
forces \(rs>hs>1\), contrary to the nonpositive dot product.

\emph{Boundary case.} Normalize the rays to \((1,0),(-p,1)\)
with \(p>0\), reflecting \(v\) if necessary. Then \(h>p\).
On the first ray \(2(P_3^N,Q_3^N)=(0,-A)\), so the missing-species
sign gives \(A\le0\), whereas \(D(1,0)\le0\) gives \(A\ge0\).
Thus \(A=0\). The coefficient of \(x^2y\) in \(D(x-py,y)\) is
\(-M-ha_3\le0\). But \((0,1)\) belongs to the sector interior,
so \(D(0,1)=M+ha_3<0\), a contradiction.

This proves \(v_1v_2>0\), and the dot product gives \(u_1u_2<0\).
\end{proof}

\begin{lemma}[Strict inflow on the open axes]
\label{lem:two-circle-sparse-endpoints}
Under the assumptions of Lemma~\ref{lem:two-circle-closed-signs}, all
real equilibria lie on \(v=0\). Moreover \(P(0,y)>0\) for \(y>0\) and
\(Q(x,0)>0\) for \(x>0\), and the origin is nonstationary.
\end{lemma}

\begin{proof}
At a real equilibrium neither circle equation vanishes. The two cofactors
in \eqref{eq:two-circle-darboux} therefore vanish, and their difference
\(2a_0x_0v\) gives \(v=0\). This line has strictly negative slope and meets
the open quadrant, so it misses the origin.

If \(P(0,y_*)=0\) for some \(y_*>0\), nonnegativity of all \(p_{0j}\)
forces \(P(0,y)\equiv0\). Each circle equation restricted to this axis
is a quadratic with two distinct nonreal roots, since the circles lie
strictly in the open quadrant. The two pairs are disjoint. A common point
would lie on the radical axis \(u=\lambda_N\), which meets \(x=0\) only
at a real point since \(u_2\ne0\). At each of the four roots the
corresponding Darboux identity gives \(Q(0,y)\partial_y f_i=0\), with
\(\partial_y f_i\ne0\) by simplicity. Thus the cubic \(Q(0,y)\) vanishes
identically. This would make the whole axis stationary, a contradiction.
The same reasoning on \(y=0\) uses \(u_1\ne0\).
\end{proof}

\begin{lemma}[Index on a large triangle]
\label{lem:two-circle-parity-index}
Under the same assumptions, the sum of the indices of the positive
equilibria is \(+1\).
\end{lemma}

\begin{proof}
Write \(F=(P,Q)\). Its homogeneous cubic part \(F_3\) never vanishes on
\(K=\{(x,y)\ge0:\alpha x+\beta y=1\}\). Indeed, in normal coordinates for
directions (with translation omitted), \(v=v_1 x+v_2 y\)
never vanishes on \(K\). Put \(L_1=a_1u+a_3v\) and
\(R_2=a_0(u^2+v^2)+uL_1\). Before applying \(\mathsf{B}^{-1}\) to the output, the cubic part is
\[
 \left(vR_2,\ \tfrac12(u^2+v^2)L_1-uR_2\right).
\]
A zero forces \(R_2=L_1=0\), contradicting \(a_0\ne0\).
Also the weighted component sum of \(F_3\) is nonpositive on \(K\) by
\eqref{eq:strict-chemical-margin}.

For comparison, invariant polygons give an inward boundary in planar
permanence arguments for weakly reversible networks
\cite[Eq.~(5.1) and proof of Theorem~6.2]{CraciunNazarovPantea2013}.
Here use the triangle \(x,y\ge0,\ \alpha x+\beta y\le T\) and the homotopy
\[
 (1-t)F(z)+t(z_0-z),\qquad z_0=(1,1),\quad 0\le t\le1.
\]
There are no zeros on the legs by Lemma~\ref{lem:two-circle-sparse-endpoints}.
On the third edge write \(z=Tn\), \(n\in K\). Uniformly on \(K\),
\[
 \frac{F(Tn)}{\|F(Tn)\|}\longrightarrow\frac{F_3(n)}{\|F_3(n)\|},
 \qquad
 \frac{Tn-z_0}{\|Tn-z_0\|}\longrightarrow\frac{n}{\|n\|},
\]
since \(F_3\) and \(n\) are bounded away from zero there. The weighted
component sum of the first limit is nonpositive, while that of the
second is \(1/\|n\|\), uniformly positive. Thus the directions cannot
agree for large \(T\), so the homotopy never vanishes on this edge.
All positive equilibria lie on the bounded segment of \(v=0\), where
they are zeros of \(q(u)=Q_N(u,0)\), a polynomial nonzero at \(u=\pm1\).
The boundary winding number thus counts their total index and equals
that of \(z_0-z\), namely \(+1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two-circle-obstruction}]
Suppose \(m_{\alpha,\beta}\ge0\). By Lemma~\ref{lem:circle-foot}
the dot product is negative. On \(v=0\) the chemical field equals
\(q \mathsf{B}^{-1}(0,1)^{\mathsf T}=q(-u_2,u_1)^{\mathsf T}/\det \mathsf{B}\).
By strict inflow and \(u_1u_2<0\),
\(q\) has equal nonzero signs at the two ends of the positive segment.
Inside it, \(q(\pm1)=\mp R_N(\pm1,0)\) have opposite signs, since on
the unit circle \(R_N=(u-\lambda_N)g_0\) has constant nonzero sign.
Thus the total root multiplicity on the segment is positive and even.
As \(\deg q\le3\), there are exactly two simple roots.

At either root \(R_N\ne0\). Indeed, on \(v=0\),
\[
 uR_N+q=\tfrac12 f_0g_1,\qquad
 (u-x_0)R_N+q=\tfrac12 f_1g_0 .
\]
Simultaneous vanishing would force \(g_0=g_1=0\), impossible since
\(g_1-g_0=2a_0x_0\ne0\). Hence
\(\det DF_N(u,0)=-R_N(u,0)q'(u)\ne0\). Each equilibrium has index
\(+1\) or \(-1\), so their sum is even, contradicting
Lemma~\ref{lem:two-circle-parity-index}.
\end{proof}

\begin{corollary}[Ellipses with proportional quadratic parts]
\label{cor:no-two-circular-cycles}
No two positive elliptical limit cycles of a trimolecular network
have proportional quadratic parts.
\end{corollary}

\begin{proof}
A common linear change makes both ellipses circles. If concentric,
the derivative of their squared radial coordinate is divisible by
both circle equations. By degree it is a constant multiple of their
product. Evaluation at the center gives zero for the constant, which
precludes isolation.

Otherwise a similarity gives the circles in
\eqref{eq:two-circle-normal-data}. We recover the normal form
of \cite{GineLlibreValls2018} directly, keeping the original time.
Tangency at four distinct diameter endpoints implies \(P_N(u,0)=0\)
identically, so \(P_N=vR_N\) with \(\deg R_N\le2\). The derivative
of each circle equation vanishes on the circle and hence is divisible
by its irreducible equation. Cancelling \(v\) gives affine factors
\[
 2uR_N+2Q_N=f_0g_1,\qquad
 2(u-x_0)R_N+2Q_N=f_1g_0 .
\]
Subtraction shows \(g_1-g_0\) is constant by comparison of cubic
terms. Writing this constant as \(2a_0x_0\) recovers both expressions
for \(R_N\). The linear factors \(g_i\) cannot vanish on \(f_i=0\)
since that would give a stationary point. Thus the hypotheses of
Theorem~\ref{thm:two-circle-obstruction} hold and contradict the
chemical signs.
\end{proof}

\subsection{Reduction of the general case to circles}
\label{sec:three-conic-exclusion}

\begin{proof}[Proof of Theorem~\ref{thm:three-conic-exclusion}]
An ellipse containing a periodic orbit is the whole orbit. Its equation
divides its derivative along the field, since the two polynomials vanish
together on an infinite subset of the irreducible conic. Two such distinct
ellipses have no real projective intersection, by uniqueness in the plane
and definiteness of their leading quadratic parts at infinity.

First write the field as
\[
 (P,Q)=(p,q)+R_2(x,y)(x,y),\qquad \deg p,\deg q\le2,
\]
where \(R_2\) is homogeneous quadratic, possibly zero. On homogeneous
coordinates \((X,Y,Z)\) use the quadratic derivation
\[
 D=p^h_2\partial_X+q^h_2\partial_Y-R_2(X,Y)\partial_Z ,
\]
where the superscript denotes homogenization to degree two. At \(Z=1\)
the derivatives of \(X/Z,Y/Z\) are exactly \(P,Q\). For two putative
ellipse cycles let \(A,B\) be their homogeneous equations. Thus
\[
 DA=L_A A,\qquad DB=L_B B
\]
with homogeneous linear forms \(L_A,L_B\), by tangency and degree.
If \(L_A=L_B\), the ratio \(A/B\) is a first integral with nonzero
differential along the first ellipse. On a sufficiently short transverse
section it is injective, so the local return map is the identity,
contradicting isolation.

By B\'ezout and conjugation, the intersection consists of four transverse
points or two conjugate points of multiplicity two each. In the first case
write \(A(v)=v^{\mathsf T}Mv\), \(B(v)=v^{\mathsf T}Nv\), with nonsingular
symmetric matrices, and set \(T=M^{-1}N\) over \(\mathbb C\).
Every eigenvector \(Tv=\lambda v\) satisfies \(A(v)\ne0\), since otherwise
both conics would pass through \([v]\) with proportional gradients.
No eigenspace can have dimension two or more, since any complex quadratic
form on a two-dimensional space has a nonzero isotropic vector.
There is no Jordan chain either, since \(v=(T-\lambda I)w\) would give
\[
 v^{\mathsf T}Mv=w^{\mathsf T}M(T-\lambda I)v=0
\]
by self-adjointness for \(M\). Thus there are three independent
eigenvectors. At each, \(\nabla B(v)=\lambda\nabla A(v)\) and
\(B(v)=\lambda A(v)\ne0\), forcing \(L_A(v)=L_B(v)\). Hence the two
linear forms agree, already excluded.

In the second case let \(\ell=0\) be the real line through the two
contacts. On \(A=0\), the restrictions of \(B\) and \(\ell^2\) have
the same zero divisor and hence are proportional. Rescale \(B\) to write
\[
 B=A+b\ell^2,\qquad b\in\mathbb R\setminus\{0\}.
\]
The coefficient of \(A\) before rescaling is nonzero by smoothness of
\(B\). Differentiating gives
\[
 2b\ell D\ell=(L_B-L_A)A+bL_B\ell^2,
 \qquad L_B-L_A=c\ell
\]
for a real constant \(c\), since \(\ell\nmid A\). In the chart
\(\ell=1\) put \(f=A/\ell^2\). The derivative of this ratio along the
induced field, evaluated on that affine slice, is
\[
 D(f)=-\frac cb f(f+b).
\]
The line \(\ell=0\) meets each conic only at the two nonreal points.
Consequently the quadratic part of \(f\) in this chart is definite.
At its center the differential of \(f\) vanishes, but neither \(f\)
nor \(f+b\) vanishes there, by smoothness of both conics. Thus \(c=0\),
again impossible. This completes the radial and lower-degree cases.

For a nonradial cubic let \(H=XQ_3-YP_3\) be the nonzero binary quartic
of tangential directions at infinity. Trimolecularity gives
\(H(1,0)=q_{30}\ge0\) and \(H(0,1)=-p_{03}\le0\), since a source
missing one species cannot consume that species. Thus \(H\) has at
least one real projective zero, including the equality cases.
For an invariant ellipse with quadratic part \(E_2\), the highest
homogeneous tangency identity gives
\((P_3,Q_3)\cdot\nabla E_2=0\) at each of its two nonreal directions.
The kernel of that gradient is the radial line there by Euler's identity,
so both directions are zeros of \(H\). The quartic has room for only one
nonreal conjugate pair. All the quadratic parts are therefore proportional.
A single invertible real linear map sends all these ellipses to circles,
preserving degree and isolation. Divide out the component gcd,
which is nonzero near every periodic circle and hence preserves local
isolation. For coprime components of degree \(m\le3\) the circular
bound \(m-1\) \cite{LlibreEtAl2016} gives at most two (a constant
field has none). In the original positive quadrant
Corollary~\ref{cor:no-two-circular-cycles} excludes even a pair.
\end{proof}

Thus a collection of positive algebraic limit cycles has at most
one conic carrier. The argument does not bound the number of ovals
on a single higher-degree carrier.

\section{Necessary conditions for three algebraic limit cycles}
\label{sec:carrier-barrier}

A third cycle could occupy another oval of an existing curve.
We therefore measure the degree of the reduced union of the carriers,
counting each irreducible curve only once. The first step rules out
a union of degree at most four, even for an unrestricted cubic field.
The second locates a singularity that any higher-degree example must
have. In the nonradial case we can locate it on the line at infinity
without assumptions on singularities in the affine plane.

Recall that a projective foliation singularity is \emph{dicritical}
if infinitely many local invariant complex curve germs pass through it.

\begin{proposition}[The first possible carrier degree]
\label{prop:degree-four-carrier-barrier}
Let \(C\) be the reduced union of the carriers of three algebraic
limit cycles of a real planar polynomial field of degree at most three.
Then \(\deg C\ge5\). At equality \(C\) is an irreducible quintic of
geometric genus three. All its singularities are unibranch, with
total invariants \(\delta=3\) and \(\tau=\mu=6\). Its singular scheme
lies on a unique conic and meets every complex line in length at most
three. The curve determines the cubic field up to scale.

Divide out the common factor of the components. If the leading part
of the resulting field is radial, then \(\deg C\ge6\). In this case
put \(D=C\), and otherwise put \(D=C\cup L_\infty\). In both cases
the invariant divisor \(D\) is nonnodal and contains a dicritical
singularity of the saturated foliation.
\end{proposition}

\begin{proof}
Division by the common factor changes time by a nonvanishing factor
near each cycle and preserves isolation. Each reduced carrier is
smooth along its cycle. Indeed, differentiating the cofactor identity
gives a homogeneous linear equation for the gradient along the orbit.
One singular point would therefore give an entire arc of singularities.
The lift of a cycle is a whole component of the real normalization.
An odd-degree carrier has a further real component, since the divisor
cut out by infinity on the normalization has odd degree and contains
a real point. A line has no oval, and a conic or irreducible cubic
has at most one by Harnack's inequality. Thus below degree six only
a single irreducible quartic or quintic can carry the three cycles.

\emph{The syzygy and isolation.}
Let \(F\) be its real homogeneous equation of degree \(n=4\) or \(5\).
Write \(E\) for the Euler derivation. Homogenize the components to
degree three to obtain \(B=P^h\partial_X+Q^h\partial_Y\), and the
cofactor to degree two to obtain \(K\). Then \(B(F)=KF\), so
\[
 S=B-(K/n)E
\]
is a nonzero cubic Jacobian syzygy, a derivation annihilating \(F\).
It cannot annihilate any nonzero complex linear form. Otherwise it
annihilates a nonzero real part or imaginary part \(A\). Since
\(B(A)=KA/n\), the line \(A=0\) is invariant and misses every cycle
by uniqueness. The first integral \(F/A^n\) then has nonzero
differential on the cycle. It is injective on a small transversal,
forcing the return map to be the identity.

Let \(\Sigma\) be the projective scheme of the three partials of \(F\),
of length the total Tjurina number \(\tau\). Write \(h_j\) for the
rank of restriction of degree-\(j\) forms to \(\Sigma\).
For the space of cubic syzygies modulo Koszul relations, Dimca's
defect formula \cite[Theorem~3.1]{Dimca2013} gives
\[
 \dim ER(F)_3=\tau-h_{2n-8}.
\]
Indeed the curve has only isolated singularities and the index in
that theorem is \(2n-5-(2n-8)=3\). In the smooth case the partials
form a regular sequence, with only Koszul syzygies.

For \(n=4\), Harnack gives \(g\ge2\), so \(\delta=3-g\le1\).
If singular, the quartic has one real node or cusp. A real branch
there would require a fourth component of the real normalization,
impossible for \(g=2\). Thus only a solitary node is possible, with
\(\tau=1\). In either case \(\tau-h_0=0\), so \(S\) has coefficient
vector \(a\times\nabla F\) for some nonzero constant vector \(a\).
It annihilates \(a\cdot(X,Y,Z)\), a contradiction.

\emph{The singular scheme of a quintic.}
For \(n=5\), Harnack gives \(g\ge3\), hence
\[
 \tau\le\mu\le2\delta=2(6-g)\le6
\]
by the local Milnor formula. Koszul syzygies start in degree four,
so \(\tau-h_2\ge1\). Thus \(\tau\ge4\), since forms of degree two
separate every scheme of length at most three. Indeed, in an affine
chart containing the scheme, the spaces of polynomial functions of
degree at most \(j\) increase strictly until they span its coordinate
algebra. Equality at consecutive degrees would give stability under
multiplication by both coordinates. The same lower bound follows
from the general Tjurina inequality of du Plessis and Wall
\cite[Theorem~3.2]{DuPlessisWall1999}, also stated in
\cite[Eq.~(3.5)]{DimcaSticlaru2020}.

Suppose a line \(L\) meets \(\Sigma\) in length at least four.
The length is exactly four, since the quartic partials cannot all
vanish identically on a line. Every conic through \(\Sigma\)
contains \(L\). Dividing by the equation of \(L\) identifies the
space of these conics with the linear forms vanishing on the
residual scheme \(\Sigma'\) defined by \(I_\Sigma:I_L\).
Multiplication by the equation of \(L\) identifies
\(\mathcal O_{\Sigma'}(-1)\) with the kernel of restriction from
\(\mathcal O_\Sigma\) to \(\mathcal O_{\Sigma\cap L}\), so
\(\Sigma'\) has length \(\tau-4\le2\). It imposes independent
conditions on lines. Hence \(6-h_2=3-(\tau-4)\), or
\(\dim ER(F)_3=1\).

Take complex coordinates with \(L=\{Y=0\}\). The quartic partials
on \(L\) are proportional to a single binary quartic. In particular
\(F|_L\) has a vanishing directional derivative and is a fifth power
up to scale. Choose \(X\) so \(F|_L=cX^5\), \(c\ne0\).
Then \(F_Y|_L=bX^4\), so a shear of \(X\) by a multiple of \(Y\)
gives \(F=cX^5+Y^2H_3\). The nonzero cubic syzygy
\[
 (0,Y(H_3)_Z,-2H_3-Y(H_3)_Y)
\]
spans the syzygy space and annihilates \(X\), contradicting isolation.
This proves the line bound.

There is a conic through \(\Sigma\), since \(h_2<\tau\le6\).
Two independent such conics without a common component would cut
out a scheme of length four, forcing \(\tau=4\) and equality of
schemes. But a complete intersection of two conics has only two
independent quadrics in its ideal, whereas \(6-h_2\ge3\) in that
case. If the conics share a line, the residual scheme lies on two
independent lines and has length at most one. The line bound gives
\(\tau\le4\), hence \(\tau=4\) and residual length one, again
leaving only two independent quadrics since every conic through
three points counted with scheme length on a line contains that line.
Thus \(h_2=5\), forcing
\[
 \tau=\mu=2\delta=6,\qquad g=3,\qquad \dim ER(F)_3=1.
\]
Equality in the Milnor formula forces one branch at each singularity.
The \(Z\)-component of \(S\) recovers \(K\), hence \(B\), proving
uniqueness up to scale. There is no lower-degree syzygy, since its
multiples would give at least three independent cubic syzygies.
For a field of degree at most two, or a cubic with radial top
\(R_2(x,y)(x,y)\), the lift
\[
 (P-xR_2)^h_2\partial_X+(Q-yR_2)^h_2\partial_Y-R_2\partial_Z
\]
with \(R_2=0\) in the lower-degree case would give a quadratic syzygy
after subtracting its linear cofactor times \(E/5\). This syzygy
is nonzero since the induced affine field is nonzero.

\emph{The invariant divisor.}
In the nonradial case the line at infinity is invariant and the
saturated foliation has degree \(d\le3\). In the radial case the
homogeneous one-form has a common factor \(Z\), so \(d\le2\).
Thus \(\deg D>d+2\) in both cases. Carnicer's theorem
\cite{Carnicer1994} for the reduced invariant divisor forces a
dicritical singularity on it. The same degree bound for nodal
divisors \cite[Theorem~1]{CerveauLinsNeto1991} excludes nodality.
\end{proof}

\begin{corollary}[Cusps at degree five]\label{cor:quintic-cusp-conic}
Under the equality hypotheses of
Proposition~\ref{prop:degree-four-carrier-barrier}, all singularities
are double points. Over \(\mathbb C\) their analytic types are
\[
             A_6,\qquad A_4+A_2,\qquad 3A_2,
 \qquad A_{2j}\colon y^2=x^{2j+1}.
\]
The unique conic through the singular scheme is reduced. If it
splits, its two lines meet at a cusp. For \(A_4+A_2\) they meet at
the \(A_4\) point and are the two cusp tangents. For \(3A_2\) each
line is tangent at one of the other cusps. In particular the conic
is smooth in the single-cusp case.
\end{corollary}

\begin{proof}
Write \(F\) for the quintic and \(\Sigma\) for its singular scheme.
Suppose a singularity has multiplicity at least three. In local
coordinates all partials have order at least two, so the conic
through \(\Sigma\) must vanish to order two. Thus the multiplicity
is exactly three. It is real, since a line joining two triple
points would spend six intersections on the quintic. Unibranchness
makes the tangent cone a cube. Take real coordinates with point
\([0:1:0]\) and tangent \(X=0\). The quadratic initial parts of
the partials span \(X^2\), so the conic is \(X^2=0\).

In \(Y=1\) write
\[
 f=\alpha x^3+f_4(x,z)+f_5(x,z),\qquad \alpha\ne0,
\]
with homogeneous \(f_j\). Write \(f_4\) modulo \(x^3\) as
\(b x^2z^2+c xz^3+d z^4\).
Since \(x^2\in(f,f_x,f_z)\) locally, comparison in degrees two
and three gives a constant \(k\) such that
\((f_4)_x+k(f_4)_z\) is divisible by \(x^2\).
Thus \(2b+3kc=c+4kd=0\).
If \(d=0\), every partial on \(X=0\) vanishes to order at least
four, contradicting the line bound of the proposition. Hence
\(f_4\equiv d(z-kx)^4\bmod x^3\).
A shear of \(Z\), then completion of the square in \(Y\), gives
\[
 F=\alpha X^3Y^2+dYZ^4+B_5(X,Z).
\]
The normalization is therefore a double cover of the projective
line with affine equation
\[
 w^2=D(x)=d^2-4\alpha x^3 B_5(x,1),\qquad
 w=2\alpha x^3 y+d\quad (Z=1).
\]
Its real locus has four components, by the three cycles and odd
degree. Without real branch points the cover has at most two real
components. With \(r>0\) real branch points it has \(r/2\), since
intervals with two real sheets alternate with empty intervals,
and the two sheets join at each end. Thus there are eight real
branch points. The binary octic obtained by homogenizing \(D\)
must have eight simple real roots, counting infinity. But at zero
\[
 0=\frac{D''(0)}{D(0)}-\left(\frac{D'(0)}{D(0)}\right)^2
   =-\sum_j\frac1{r_j^2}<0,
\]
where the \(r_j\) are the finite roots and \(D(0)=d^2\ne0\).
This rules out a triple point.

At each remaining singularity choose local linear coordinates
\(u,v\) with \(f_{vv}(0)\ne0\). Solving \(f_v=0\) for \(v=h(u)\)
and expanding gives
\[
 f=g(u)+(v-h(u))^2 E(u,v),\qquad E(0,0)\ne0 .
\]
Absorbing the unit into a local coordinate shows that
\(\operatorname{ord}g=2j+1\) is odd by unibranchness, and the
local singular scheme has ideal \((v-h(u),u^{2j})\). The three
lists now follow from total length six.

If a doubled line contains \(\Sigma\), choose the \(v\)-axis
transverse to it at each point. Its equation \(v=l(u)\) must
satisfy \(\operatorname{ord}(l-h)\ge j\), so it meets the curve
with multiplicity at least \(2j\) there. Summing contradicts
B\'ezout. For two distinct lines the sum of their local lengths
on each infinitesimal arc \(v=h(u)\) is at least \(2j\), since
their product vanishes on the scheme. Both global lengths are
at most three, so each equals three and every local sum is exact.
Off their intersection every contribution is even. The intersection
must therefore be a cusp. At least one line is transverse there,
contributing one. The other contributes \(2j-1\le3\).
The remaining lengths give exactly the incidences asserted, since
a line with local length greater than one is tangent.
\end{proof}

\begin{corollary}[Geometry at degree five]
At degree five no line meets the interiors of all three cycles.
A nested pair therefore forces degree at least six.
\end{corollary}
\begin{proof}
A line meeting all three interiors would have at least six distinct
intersections with the quintic. For a nested pair, take a line
through a point inside the smaller cycle and a point inside the third.
\end{proof}

\subsection{Nondicritical infinity without a nondegeneracy hypothesis}
\label{sec:nondicritical-infinity}

The preceding carrier barrier does not locate the dicritical singularity.
For nonradial top, Carnicer's local inequality places one at infinity
on the selected carriers. We use the branch multiplicity convention and
Lemma~2.2 of \cite[pp.~291--292]{Carnicer1994}: if a foliation germ
\(\mathcal F\) is nondicritical, \(f=0\) is a reduced invariant analytic
curve, and \(B\) is any one of its branches, then
\[
 \mu_p(\mathcal F,B)\ge\mu_p(df,B).
\]
Here \(\mu_p\) is the vanishing order of the field induced on a minimal
normalization parameter of the branch. It is not the Milnor number.
The inequality applies to each branch, including a distinguished smooth
branch; it does not require every other singularity on the global curve
to be nondicritical.

\begin{lemma}[Intersection budget on an invariant smooth branch]
\label{lem:nondicritical-line-budget}
Let \(\mathcal X=a(u,z)\partial_u+zb(u,z)\partial_z\) be a primitive
holomorphic field germ with an isolated nondicritical singularity at the
origin. Let \(L=\{z=0\}\) and let \(C=\{g=0\}\) be any reduced
invariant analytic curve not containing \(L\). Then
\[
 I_0(C,L)\le\operatorname{ord}_{u=0}a(u,0).
\]
No condition on eigenvalues, the multiplicity of the singularity, or the
tangency of \(C\) to \(L\) is imposed.
\end{lemma}

\begin{proof}
Apply Carnicer's inequality to the reduced equation \(f=zg\) of
\(L\cup C\), with the selected branch \(B=L\). The induced field of
\(\mathcal X\) on \(L\), parametrized by \(u\), is
\(a(u,0)\partial_u\). The Hamiltonian generator of \(df\) is
\(f_z\partial_u-f_u\partial_z\), whose restriction to \(L\) is
\(g(u,0)\partial_u\). This generator is primitive: a common divisor of
the two partials would define a critical curve on which \(f\) is
constant, hence zero, and would force a repeated factor in the reduced
germ \(f\). Thus the multiplicities in Carnicer's statement are exactly
\(\operatorname{ord}a(u,0)\) and
\(\operatorname{ord}g(u,0)=I_0(C,L)\). Multiplication by an analytic
unit leaves both orders unchanged.
\end{proof}

\begin{theorem}[A carrier of excessive degree meets dicritical infinity]
\label{thm:nondicritical-infinity-bound}
Let \(\mathcal X=P\partial_x+Q\partial_y\) be a coprime real polynomial
field of effective degree \(m\ge1\), with nonradial top. Let \(C\) be
any finite reduced union of invariant projective algebraic curves not
containing \(L_\infty\). If every point of
\(C\cap L_\infty\) is a nondicritical singularity of its projective
foliation, then
\[
                         \deg C\le m+1.
\]
In particular, for \(m\le3\), every selected collection of three
algebraic limit cycles has a carrier union passing through a dicritical
singularity on \(L_\infty\). This last assertion assumes nonradial top
after division by the affine common factor.
\end{theorem}

\begin{proof}
Put \(x=1/z,y=u/z\), and denote the degree-\(m\) homogenizations by
\(P^h,Q^h\). A projective local generator is
\[
 \bigl(Q^h(1,u,z)-uP^h(1,u,z)\bigr)\partial_u
       -zP^h(1,u,z)\partial_z.
\]
It is primitive. A common factor other than \(z\) would give a common
affine factor of \(P,Q\); the factor \(z\) is excluded by the
nonradial hypothesis. Its tangential restriction on infinity is
\(H_\infty(1,u)=Q_m(1,u)-uP_m(1,u)\).

Every point of \(C\cap L_\infty\) is singular, since distinct
invariant branches cannot cross a regular leaf. Apply
Lemma~\ref{lem:nondicritical-line-budget} at these points and use the
other projective chart for the missing direction. The nonzero binary
form \(H_\infty\) has degree \(m+1\), with roots counted with
multiplicity. Consequently
\[
 \deg C=\sum_{p\in C\cap L_\infty} I_p(C,L_\infty)
 \le\sum_{p\in C\cap L_\infty}\operatorname{ord}_pH_\infty
 \le m+1.
\]
The equality is B\'ezout's theorem. The degree-four carrier
barrier gives the stated three-cycle consequence.
\end{proof}

\section{Ten nested cycles and the local cyclicity of a center}
\label{sec:chemical-center-rank}

The ellipse bound concerns the equations of the cycles.
If we drop the algebraicity requirement, a single center can
give rise to many more cycles. We use \emph{local cyclicity} to
mean the largest number of distinct isolated periodic orbits
that can approach the indicated equilibrium or orbit simultaneously
as the perturbed fields approach the given field.
The exact calculations in this section use SageMath 10.9.
Section~\ref{sec:resultants} identifies the programs and gives
the replay instructions.

\begin{theorem}\label{thm:chemical-ten}
There is a cubic center of local cyclicity exactly ten under
arbitrary cubic perturbations. Ten nested hyperbolic limit cycles
arbitrarily close to \((1,116/375)\) can be realized by a
trimolecular system with positive integer rates on the complete
reversible graph. In particular \(W(3)\ge10\).
\end{theorem}

The unperturbed field in the ten-cycle construction lies on a
face of the cone of chemical fields in our placement. We begin
with two centers in the interior. Their return maps explain the
method and give the following additional results.

\begin{theorem}\label{thm:chemical-eight-rank}
There is a reversible trimolecular center of local cyclicity exactly
eight under arbitrary cubic perturbations. Eight nested hyperbolic
limit cycles in the open quadrant can be realized on the complete
reversible graph with positive integer rates after rescaling time.
No algebraicity assertion is made for these eight cycles.
\end{theorem}

\begin{theorem}\label{thm:chemical-center-rank}
There is also a rational reversible trimolecular center of local
cyclicity exactly seven. For every sufficiently small \(\delta>0\),
another reversible trimolecular field has a period annulus containing
the circle of radius \(\delta\) about \((1,1)\). Under cubic
perturbations preserving this circle its local cyclicity is exactly
four, counting the circle itself if isolated. Arbitrarily small
perturbations can give the circle multiplicity four or produce four
hyperbolic cycles including the circle. Either construction can keep
the velocity fixed pointwise on the circle, or alternatively keep
its polynomial cofactor fixed.
\end{theorem}

\subsection{A family of centers and its first return variation}

Use coordinates \(z=(x,y)^{\mathsf T}=T(X-1,Y-1)^{\mathsf T}\)
for chemical concentrations \(X,Y\). Write \(Jz=(-y,x)^{\mathsf T}\),
\(R=x^2+y^2\), \(A=R-s\), and \(b=3/100\). Consider
\[
 Z_s=\tfrac12 LM J\nabla A+A(bM J\nabla L+cL J\nabla M),
 \qquad H_s=A L^{2b}M^{2c}.
\]
Near zero \(Z_s=\tfrac12 L^{1-2b}M^{1-2c}J\nabla H_s\).
Use the following two choices, with \(0\le u\le1\) in the first:
\[
\begin{array}{c|c|c|c|c}
 &T&L&M&c\\\hline
 \mathrm{I}&\frac{1}{50}\left(\begin{smallmatrix}58&-6\\9&63\end{smallmatrix}\right)
 &1+x&1-9x/100-(2715+u)y/20000&-5\\
 \mathrm{II}&I_2&1+43x/40-y/20&1-9x/80-11y/80&-6
\end{array}
\]
At \(s=0\) the linearization is \(J\). Expanding \(T^{-1}Z_0\)
in \(X,Y\) gives a minimum among the twelve margins of
Lemma~\ref{lem:complete-source-cone} greater than \(3/1000\) in case I
and equal to \(1285/320000\) in case II. In I it suffices to substitute
\(u=0,1\), since each margin is affine. Thus all nearby fields have
complete reversible realizations.

Let \(\mathcal M_U(h,s)\) be the derivative at \(\epsilon=0\) of
the return displacement of \(Z_s+\epsilon U\) in energy \(h=H_s\),
divided by \(2\pi\). For the disk \(D_h\) of a nearby regular level,
integration over the unperturbed turn and Green's theorem give
\begin{equation}\label{eq:center-energy-mean}
 \mathcal M_U(h,s)=
 \frac1\pi\iint_{D_h}
 \operatorname{div}\!\left(L^{2b-1}M^{2c-1}U\right)\,\dd x\dd y .
\end{equation}
Indeed, \(\dot H_s=\epsilon\,U\cdot\nabla H_s\), and along the
counterclockwise level orbit
\(\nabla H_s\,\dd t=2L^{2b-1}M^{2c-1}(\dd y,-\dd x)^{\mathsf T}\).
The energy minimum near zero has analytic value \(h_s\), with
\(h_0=0,\ h'_0=-1\). The integral extends analytically in \(h,s\)
across \(h=h_s\) and vanishes there. To see this, translate to the
minimum and use Taylor's integral formula to write \(H_s-h_s\)
as a quadratic form with analytic positive definite matrix depending
on position and \(s\). Its analytic square root gives local coordinates
in which the disks are round. Integrating a power series over a round
disk eliminates every odd total degree.

For \(s=0\) write \(\mathcal M_U(h,0)=\sum_{j\ge0}N_j(U)h^{j+1}\).
We give a finite formula for the required entries. Set
\[
 B_U=LM\operatorname{div}U+
       (2b-1)M\,U\cdot\nabla L+(2c-1)L\,U\cdot\nabla M .
\]
With \([\,\cdot\,]_{2j}\) denoting homogeneous degree \(2j\)
and brackets denoting the unit-circle average,
\begin{equation}\label{eq:center-energy-jets}
 N_j(U)=\frac{1}{j+1}
 \left\langle[B_U L^{-2-2bj}M^{-2-2cj}]_{2j}\right\rangle .
\end{equation}
Indeed on a fixed ray use radius \(r\), put \(\phi=L^bM^c\)
and \(\rho=r\phi\), so that the boundary has \(\rho=\sqrt h\).
For \(g=\operatorname{div}(L^{2b-1}M^{2c-1}U)\), the coefficient
of \(\rho^{2j+1}\) in \(rg\,\dd r/\dd\rho\) is
\([r^{2j}]g\phi^{-2j-2}\), by substituting in the residue of
\(rg\,\dd r/\rho^{2j+2}\) at zero. Radial integration gives
\eqref{eq:center-energy-jets}. For reproduction expand each affine
power by the binomial theorem through degree \(2j\). Odd powers of
either coordinate average to zero, and
\[
 \langle x^{2i}y^{2k}\rangle=
 \frac{(2i)!(2k)!}{4^{i+k}i!k!(i+k)!}.
\]

\subsection{The crossing and the cycle count}
\label{sec:chemical-eight-rank}

Use the directions
\[
 \begin{aligned}
 U_0&=z,& (U_1,U_2,U_3,U_4)&=(xJz,yJz,x^2Jz,xyJz),\\
 U_5&=(x^2,0),& U_6&=(0,x^2),\qquad U_7=(x^3,0).
 \end{aligned}
\]
Then \(N_0(U_0)=2\) and \(N_0(U_i)=0\) for \(i>0\).
For columns \(U_1,\ldots,U_7\) write \(D_j\) for the determinant
of the rows \(N_1,\ldots,N_6,N_j\), in order.
Substitution in \eqref{eq:center-energy-jets} gives in case I
\[
 \begin{aligned}
 &\deg_u D_7=31,\qquad \deg_u D_8=33,\\
 &10^{13}D_7(0)<-1,\qquad 10^{13}D_7(1)>2,\\
 &10^{13}D'_7(0)>4,\qquad
    10^{13}\sum_{k\ge1}\abs{[u^k]D'_7}<1,\\
 &10^{12}D_8(0)<-36,\qquad
    10^{12}\sum_{k\ge1}\abs{[u^k]D_8}<7 .
 \end{aligned}
\]
These are rational polynomial computations. In particular \(D_8<0\)
throughout, and \(D_7\) has a unique simple zero \(u_*\in(0,1)\).
In case II, \(D_7\equiv53\pmod{101}\).

\begin{proof}[Proof of Theorem~\ref{thm:chemical-eight-rank} and the seven-cycle assertion]
Write \(m=8\) in I, \(m=7\) in II and
\(\prod_{k=1}^m(t-k)=\sum_{j=0}^m a_jt^j\).
For small \(\eta>0\) choose a linear combination \(U\) of
\(U_0,\ldots,U_7\) by imposing
\[
 N_j(U)=a_j\eta^{m-j},\qquad j=0,1,\ldots,6,m .
\]
The solution is analytic near \(\eta=0\), in case I jointly in
\(u,\eta\) near \(u_*,0\). In I the missing value \(N_7(U)\)
at \(\eta=0\) equals \(D_7/D_8\) by row replacement.
Its simple zero allows the implicit function theorem to choose
\(u=u(\eta)\to u_*\) with \(N_7(U)=a_7\eta\). Thus in either case
\[
 \eta^{-m-1}\mathcal M_U(\eta t,0)
 \longrightarrow t\prod_{k=1}^m(t-k)
 \quad\text{in }C^1\text{ on compact positive intervals}.
\]
Here the higher coefficients give \(O(\eta)\) by joint analyticity
and boundedness of the directions. For fixed small \(\eta\), the
actual displacement divided by \(2\pi\epsilon\) converges in
\(C^1\) to \(\mathcal M_U\) as \(\epsilon\to0\) on the chosen
regular band. All \(m\) positive simple zeros persist. This gives
nested hyperbolic cycles near \((1,1)\). Rational approximation
preserves the cycles and strict margins. The cone solves of
Lemma~\ref{lem:complete-source-cone} can then use rational rates,
and a common time rescaling clears denominators.

To bound cyclicity under arbitrary cubic perturbations, vary
\(A\) among quadratics near \(R\) with \([x^2]A=1\), vary
\(L,M\) among affine forms with constant terms one, vary \(b,c\),
and multiply the field by a positive constant \(\lambda\).
This gives \(5+4+2+1=12\) center parameters, since the nondegenerate
minimum persists.

Their differential is injective at the chosen center. Indeed, if
the field derivative vanishes, let \(E\) denote the variation of
\(A\). Differentiating \(Z_0 A=KA\) along the family and restricting
to \(R=0\) gives \(Z_0 E=KE\) there. The first integral implies
\(K=-2b Z_0L/L-2c Z_0M/M\), so on either complex line
\(y=\pm ix\) the germ \(EL^{2b}M^{2c}\) is constant. The field
is nonzero near zero on each punctured line. If \(E\) did not
vanish identically on such a line, its logarithmic derivative
would have residue \(-2b\) at the root of \(L\), impossible for
a polynomial. Here the two restricted affine forms have distinct
roots since their gradients are independent. Thus \(R\mid E\)
and normalization gives \(E=0\). The derivative of \(\lambda LM\)
now vanishes on \(R=0\). It is a constant multiple of \(R\)
by degree, and vanishes at the real point \(L=M=0\), where \(R>0\).
It is therefore zero. Coprimality and the fixed constant terms
give zero variations of \(\lambda,L,M\). Independence of the
gradients gives zero variations of the exponents.

Recenter at the moving equilibrium and take the return after
\(2\pi\) in polar angle, using signed radius on the horizontal line.
The angular speed stays positive and the displacement divided by
radius is analytic across radius zero. Its first variation vanishes
on the twelve center directions. In any nonzero combination of the
eight \(U_i\), some \(N_j\) with \(j\le m\) is nonzero. The
first such index gives a nonzero leading term of order \(2j\)
in the variation of the radius-divided displacement, since the
equilibrium stays fixed along these directions and on the section
\(h=r^2+O(r^3)\), \(\dd h/\dd r=2r+O(r^2)\).
The twelve center parameters together with the eight additive
coefficients of the \(U_i\) therefore form coordinates on the
twenty-dimensional space of cubic fields.

Write the eight coefficients as \(\epsilon v\), \(|v|=1\).
Dividing the radius-divided displacement also by \(\epsilon\)
extends analytically to zero, since every unperturbed return is
the identity. For each \(v\) some derivative in radius of order
at most \(2m\) is nonzero at the original center and zero radius,
hence throughout a neighborhood. By compactness of the unit sphere
and Rolle's theorem there are at most \(2m\) real zeros on a
uniform short signed section for all sufficiently small perturbations
with \(\epsilon\ne0\). Each nearby periodic orbit gives two zeros,
one on each half-axis, since positive angular speed and simplicity
force winding number one. This proves the claimed upper bounds.
\end{proof}

\subsection{Ten cycles from one center}
\label{sec:chemical-ten}

Two changes allow us to obtain ten cycles. Varying the exponent
of \(L\) gives a third parameter for the return calculation.
The resulting center has an invariant line which we place on a
chemical axis. We then tilt the axis as we perturb the field to
make the four missing strict inequalities hold.

Set \(s=0\) in the center family and work first in \(x,y\).
Take \(L=1+x,\ M=1+ax+dy,\ c=-5\), with \(b\) now variable.
Use the seven directions \(U_1,\ldots,U_7\) of
Section~\ref{sec:chemical-eight-rank}. For \(\zeta=(a,d,b)\)
form the matrix \(A=(N_j(U_i))_{1\le j\le10,\,1\le i\le7}\).
Put \(w=(w_1,\ldots,w_6,1)^{\mathsf T}\), and split
\(Aw=(F,B)\) into its first nine entries and its last entry.
The nine variables are \(p=(\zeta,w_1,\ldots,w_6)\).

\begin{lemma}\label{lem:ten-regular-zero}
There is a zero \(p_*\) of \(F\) with invertible derivative and
\(B(p_*)>10^{-9}\).
\end{lemma}
\begin{proof}
For reproducibility we give the rational starting point. Take
{\small
\[
 10^{60}\zeta_0=\begin{pmatrix}
48886813908725384666075574723772025115088942447776185268677\\
-60304129039677628221303290100647514185306997098929616081488\\
30034710670386474159173804744985656583242785150240221874545
 \end{pmatrix}
\]}
and determine the first six weights by setting the first six
entries to zero. This nonsingular solve defines \(p_0\).
Put \(J_0=F'(p_0)\).
Direct rational calculations give
\[
 \begin{gathered}
 \|w_0\|_\infty<8.4,\qquad
 \|J_0^{-1}\|_\infty<7\cdot10^9,\\
 \|J_0^{-1}F(p_0)\|_\infty<10^{-55},\qquad B(p_0)>1.5\cdot10^{-9}.
 \end{gathered}
\]
Here \(w_0\) denotes the initial weight vector.
For a polynomial take the sum of its absolute coefficients
weighted by the corresponding monomials at the radii
\((1/20,1/16,1/30)\). By \eqref{eq:center-energy-jets}
every entry of \(A\) has norm below
\(276\) and degree at most \(19\). Adding six radii of \(9\)
for the weights gives a bound \(276(6\cdot9+1)<20000\) for each
entry of \(Aw\). Each differentiation summed over coordinates
costs at most \(20\cdot30=600\) by the monomial rule. The box below lies inside these radii.
On the closed maximum-norm box of radius \(10^{-40}\) about
\(p_0\), the map \(p\mapsto p-J_0^{-1}F(p)\) thus has Lipschitz
constant at most \(7\cdot10^9\cdot20000\cdot600^2\cdot10^{-40}<1/2\).
It maps this box into itself. Its fixed point \(p_*\) has
\(F'(p_*)\) invertible. The variation of \(B\) on a segment
from the starting point is at most \(20000\cdot600\cdot10^{-40}\),
giving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chemical-ten}]
\textit{The unfolding.} Put \(C=B(p_*)\).

Write \(\prod_{k=1}^{10}(t-k)=\sum a_j t^j\).
Use the perturbation
\[
 U=\tfrac12 Ca_0\eta^{10}U_0+\sum_{i=1}^7w_i U_i .
\]
Its zeroth row is \(Ca_0\eta^{10}\). By the implicit function
theorem there is an analytic \(p(\eta)\) through \(p_*\) with
\(N_j(U)=Ca_j\eta^{10-j}\) for \(1\le j\le9\), since the
derivative in \(p\) at zero is exactly \(F'(p_*)\).
The tenth row tends to \(C\). Hence rescaling the first variation
at energy \(\eta t\) by \(C\eta^{11}\) gives the limit
\(t\prod_{k=1}^{10}(t-k)\) in \(C^1\) on compact positive
intervals. The ten simple positive zeros yield ten nested
hyperbolic cycles for sufficiently small positive perturbations.

For the matching local upper bound observe that the first six
columns of the first nine rows are independent by invertibility
of \(F'(p_*)\). The seventh column is dependent there, but row
ten breaks the dependence since \(C\ne0\). Row zero separates
the trace direction. The twelve center directions used above remain independent since \(d\ne0\) and \(2b\) is nonintegral.
Thus the same signed radius argument applies to all cubic
perturbations, giving at most twenty signed zeros and ten cycles.

\textit{The chemical placement.} For \(Z_0+\epsilon U\) use
\[
 u=ax+dy=X-1+\epsilon(\alpha+\beta v),\qquad
 v=-dx+ay=-3/2+mX+nY,
\]
where \(m=-41/50,\ n=15/2,\ \alpha=-103,\ \beta=-671/2000\).
The unperturbed field in these coordinates satisfies
\[
 \begin{aligned}
 \dot u&=(1+u)h,\qquad h=-vL+bdR,\\
 \dot v&=q=u(1+u)L+R\bigl(c(a^2+d^2)L+ba(1+u)\bigr).
 \end{aligned}
\]
At \(\epsilon=0\) the center maps to \((1,116/375)\).
The four coefficients of \((q-mXh)/n\) on \(Y=0\) exceed
\(0.08\) and the four cubic coefficients of
\(-Xh-(q-mXh)/n\) exceed \(0.49\). On \(X=0\), \(\dot X\)
vanishes identically at zero perturbation. For the perturbed
field its derivative in \(\epsilon\) there is
\[
 aU^{(1)}+dU^{(2)}+(\alpha+\beta v)h-\beta q,
\]
with superscripts denoting components. At \(\eta=0\) all four
coefficients in \(Y\) exceed \(1.5\). These strict bounds on the
entire Newton box follow by outward-rounded 200-bit interval
evaluation using \(x=(au-dv)/(a^2+d^2)\),
\(y=(du+av)/(a^2+d^2)\). Here the box is the one in Lemma~\ref{lem:ten-regular-zero}.
First choose \(\eta>0\) small and then \(\epsilon>0\) small.
All facets become strict. As before, rational approximation
and time scaling give the integer-rate conclusion.
\end{proof}

\begin{corollary}\label{cor:ten-circuit}
The ten cycles can also be realized with integer rates on a
single circuit of ten reversible pairs. These fields require at
least twenty directed arrows in this placement.
\end{corollary}
\begin{proof}
Denote the complex \((i,j)\) by \(ij\). Take the cyclic order
\[
 00,01,21,30,20,11,12,03,02,10 .
\]
At each source express the coefficient vector in the basis of
differences to its two neighbors. At the limiting parameter values every such coordinate
exceeds \(0.08\) except the four rates from \(X=0\) to a neighbor
with positive first coordinate. Those vanish, but each has
derivative greater than \(0.75\) since the horizontal velocity
derivative exceeds \(1.5\) and the horizontal step is at most two.
The absolute determinants of the source vector with differences
to every other complex exceed \(0.08\), except for the vertical
differences on \(X=0\). Those determinants have nonzero derivative
by the same calculation. These tests hold on the Newton box.

The strict signs hold for small positive \(\eta\) and then
small positive \(\epsilon\). Rational approximation and a change
of time give integer rates. Each source needs at least two
outgoing arrows since its vector is parallel to no difference.
\end{proof}

\subsection{Seven cubic cycles in one disk and two in another}
\label{sec:paired-centers}

\begin{theorem}\label{thm:paired-centers}
On the complete reversible two-species graph of molecularity three
there are positive integer rates with at least nine hyperbolic
positive limit cycles in two disjoint disks. Seven are nested in
the first disk and two in the second. Both disks may be taken
arbitrarily small.
\end{theorem}

\begin{proof}
We tune the same cubic perturbation at a minimum and a maximum of
one first integral. At the minimum seven perturbation coefficients control
the first seven displacement coefficients. Holding those seven
displacement coefficients fixed, we vary the integrable field to
control two more at the maximum.

Write \(z=(x,y)\), \(J(x,y)=(-y,x)\), \(R=x^2+y^2\),
\(L=1+x\), \(M=1+ax+dy\), and
\[
 H=R L^{2b}M^{2c},\qquad
 Z=LMJz+R(bM J\nabla L+cL J\nabla M).
\]
For \(L,M>0\) we have \(2Z=L^{1-2b}M^{1-2c}J\nabla H\).
All finite decimals below are exact. Fix
\(t=0.10187397,\ p=0.39523388\). For two parameters \(q,\ell\) put
\[
\begin{aligned}
 s&=p+q+\ell,& T&=pq+p\ell+q\ell,&
 \beta&=pq\ell/(1+t^2),\\
 u&=T+t\beta-1+t^2+ts,&
 \lambda&=s+2t-\beta+tu,\\
 d&=u/\lambda,& a&=td,&
 (b,c)&=(\beta/\lambda,1/u).
\end{aligned}
\]
This choice prescribes three critical directions. Indeed
\[
 v\big[cd(1+(t+v)^2)+(a-1)(t+v)+d\big]
 -b(1+(t+v)^2)=cd(v-p)(v-q)(v-\ell).
\]
With \(m=t+q\), set \(w=(m y_*,y_*)\) where
\(y_*=-1/(cd(1+m^2)+am+d)\).
Then \(\partial_y\log H(w)=0\) by this definition, and the identity
at \(v=q\) gives \(\partial_x\log H(w)=0\). The origin is a minimum
of \(H\). At \(w\) put \(E=-\log H\),
\(K=\nabla^2 E(w)/2\) and \(h=\det K\).
We verify \(L(w),M(w)>0\) and \(K>0\) below, giving the second center.

\paragraph{The displacement at the minimum.}
Take \(U=\sum_{i=0}^7 v_iU_i\) with the directions from
Section~\ref{sec:chemical-eight-rank}, and fix \(v_2=-1\).
Define
\[
 B=LM\operatorname{div}U+(2b-1)M U\cdot\nabla L+
 (2c-1)L U\cdot\nabla M,\qquad
 \rho=L^{2b-2}M^{2c-2}.
\]
Thus \(\rho B=\operatorname{div}(L^{2b-1}M^{2c-1}U)\).
By \eqref{eq:center-energy-jets} the normalized variation at the origin has coefficients
\[
 N_j=\frac1{j+1}\left\langle
 [B L^{-2-2bj}M^{-2-2cj}]_{2j}\right\rangle .
\]
Here brackets select the homogeneous part and the average is on the
unit circle. First impose \(N_0=\cdots=N_6=0\).
Since \(N_0=2v_0\), it suffices to set \(v_0=0\) and solve six
linear equations in \(v_1,v_3,v_4,v_5,v_6,v_7\) in that order.
Write \(A\) for this six by six matrix.

\paragraph{The displacement at the maximum.}
For a positive-determinant matrix \(S\) with
\(SS^{\mathsf T}=\operatorname{adj}K\), write \(z=w+rS\omega\)
with \(\omega\) on the unit circle. Set
\[
 \Phi=\frac{E(z)-E(w)}{r^2},\qquad
 D=(B(z)-B(w))\,\rho(z)/\rho(w).
\]
Then \(\Phi(0,\omega)=h\). Define
\[
 F_j=h^{3j}\left\langle[r^{2j}]D\,\Phi^{-j-1}\right\rangle,
 \qquad j=1,2 .
\]
For \(e=E-E(w)>0\), Green's theorem expresses the first
variation in \(H\) as \(-2\iint_{E-E(w)\le e}\rho B\dd x\dd y\)
over the local disk. The minus sign reflects clockwise orientation.
Changing to the return coordinate \(e\) contributes the analytic
factor \(-1/H\) on the section. In the disk integral, radial
inversion of \(\sqrt e=r\sqrt\Phi\) gives the coefficient of
\(e^{j+1}\) as
\[
 \frac{\pi\det S}{j+1}
 \left\langle [r^{2j}]\rho B\,\Phi^{-j-1}\right\rangle .
\]
Consequently the first three displacement coefficients in \(e\)
differ from \(B(w),F_1,F_2\) by an invertible lower triangular
transformation, analytic in the parameters. Subtracting \(B(w)\)
in \(D\) only subtracts multiples of the first row.

\paragraph{A common zero and a strict placement.}
Write \(\xi=(q,\ell)\), and let \(G(\xi)=(B(w),F_1)^{\mathsf T}\)
after the six linear solves. Use the closed maximum-norm box of
radius \(10^{-30}\) about
\[
 \xi_0=10^{-35}
 \begin{pmatrix}
 44523387639041780479500680024351058\\
 49814087590129789505516016865044574
 \end{pmatrix}.
\]
Put \(C=G'(\xi_0)\). The following bounds hold on the box,
using the induced matrix norm.
\[
\begin{gathered}
 L(w),M(w),K_{11}>0,\quad h>10^{-3},\quad
 \det A<-5\cdot10^{-9},\\
 N_7<-2\cdot10^{-6},\qquad F_2>3\cdot10^{-10},\\
 \det C<-4\cdot10^{-5},\quad
 \|C^{-1}G(\xi_0)\|<10^{-34},\qquad
 \|I-C^{-1}G'(\xi)\|<10^{-2}.
\end{gathered}
\]
Thus \(\xi\mapsto\xi-C^{-1}G(\xi)\) maps this box strictly into
itself and is a contraction. Its fixed point solves \(G=0\) with
invertible derivative.

Use concentrations \(X=X_0,\ Y=\gamma Y_0\) where
\[
 \binom{x}{y}=
 \begin{pmatrix}
 4.95399760&-1.84534293\\
 1.25151153& 4.94445087
 \end{pmatrix}
 \binom{X_0-1}{Y_0-1},\qquad \gamma=1.68767875.
\]
Throughout the box both normalized coordinates of \(w\) exceed
\(3/4\). Write \(P,Q\) for the normalized velocities of \(X_0,Y_0\).
For \(0\le i\le3\), each of
\[
 [Y_0^i]P(0,Y_0),\qquad [X_0^i]Q(X_0,0),\qquad
 -[X_0^{3-i}Y_0^i](P+\gamma Q)
\]
exceeds \(8/1000\). The corresponding coefficients in concentrations
differ only by positive factors.

These inequalities are certified with 512-bit outward interval
arithmetic in \path{verify_paired_centers.py}.
The calculation propagates the two derivatives through the
linear solves and the lower triangular Cholesky factor \(S\).
For \(F_1,F_2\) it expands \(D\) through degree four and \(\Phi\)
through degree three. The latter suffices since \(D(0,\omega)=0\).
The resulting even polynomials in \(\omega\) have degree at most ten,
attained for a linear term of \(D\) times three cubic terms of \(E\).
Thus the twenty equally spaced directions, combined in opposite
pairs, give the exact angular average before interval evaluation.

\paragraph{Simultaneous unfolding.}
The seven free coefficients of \(U\) can be replaced locally by
\(N_0,\ldots,N_6\), since the determinant is \(2\det A\).
With these seven rows fixed at zero, the next two rows at \(w\)
have invertible derivative in \(\xi\), by the triangular comparison
and the invertibility of \(G'\). These nine displacement coefficients
therefore form local coordinates.

Divide each first variation by its local energy \(H\) or \(e\),
respectively. The two quotients are analytic by radial inversion.
At our common zero they have leading terms \(c_m r^m\) in the
respective energy variable \(r\), with \(m=7,2\) and \(c_m\ne0\)
by the bounds on \(N_7,F_2\). For small positive \(\eta\) prescribe
the coefficients below degree \(m\) in each quotient to equal those of
\(c_m\prod_{i=1}^{m}(r-i\eta)\). At \(r=\eta s\) the quotients divided
by \(\eta^m\) converge in \(C^1\) on bounded positive intervals to
\(c_m\prod_{i=1}^{m}(s-i)\). For fixed sufficiently small \(\eta\),
one sufficiently small nonzero perturbation \(Z+\epsilon U\)
therefore realizes both sets of simple return zeros in disjoint
positive disks. The strict facet tests and hyperbolicity persist
under rational approximation. Solving the strict source cones on
the complete graph and clearing denominators gives the assertion.
\end{proof}

\subsection{Preserving the circle}

\begin{proof}[Proof of the circle assertions of Theorem~\ref{thm:chemical-center-rank}]
Use case II with \(s=\delta^2>0\). The level \(h=0\) is the
prescribed circle. Consider either \(U_1,\ldots,U_4\), which
annihilate \(R-s\), or
\[
  (R-s)(1,0),\quad (R-s)(x,0),\quad
  (R-s)(y,0),\quad (R-s)(0,1).
\]
The former preserve the global cofactor, the latter the pointwise
velocity. At \(s=0\) the determinants for rows \(N_1,\ldots,N_4\)
are respectively \(46,35\) modulo \(101\) by
\eqref{eq:center-energy-jets}.

For either list, \(\mathcal M_U(h,s)=h(h-h_s)B(h,s)\) with \(B\)
analytic. Indeed, first divide by \(h-h_s\), then use vanishing
at \(h=0\) for \(s>0\), where \(h_s<0\), to divide by \(h\)
by analytic continuation. At \(s=0\), the coefficients of \(B\)
through order three are \(N_1,\ldots,N_4\). Thus for small fixed
\(s>0\) these coefficients remain independent across the four
directions, also after multiplication by \(h-h_s\). In particular
the first four Taylor coefficients of the actual return displacement
divided by \(h\) can be prescribed arbitrarily near zero by the
inverse function theorem. Setting just the cubic coefficient nonzero
among these four gives multiplicity four. To obtain four hyperbolic
cycles, prescribe the first variation of the divided displacement
through order three to agree with \(\prod_{k=1}^3(h-k\eta)\).
The directions stay bounded as \(\eta\downarrow0\), so rescaling
\(h=\eta t\) and dividing by \(\eta^3\) gives three simple positive
roots as before. The value at zero is nonzero, making the circle
itself hyperbolic for sufficiently small nonzero perturbation.

Finally every cubic field tangent to \(R=s\) has the form
\(WJz+(R-s)V\) for a quadratic \(W\) and an affine vector \(V\).
Indeed its angular speed on the circle is a trigonometric
polynomial, and multiplying by \(x\) or \(y\) gives frequencies
of order at most three. The speed thus has order at most two,
so is represented by \(W\). The remaining components vanish
on the circle and are divisible by \(R-s\).
Adding a constant multiple of \(R-s\) to \(W\) is the only
redundancy, giving dimension \(6+6-1=11\). With \(A\) fixed the
seven center parameters remain independent by continuity and
give identity returns. They and the four transverse coefficients
are therefore local coordinates. Dividing by the norm of the
four coefficients as above, the first variation of the
\(h\)-divided displacement has some nonzero derivative of order
at most three in every unit direction. Compactness and Rolle's
theorem give at most three other cycles near the prescribed circle.
\end{proof}

\section{Discussion}
\label{sec:discussion}

The attracting circle and repelling cubic oval give \(W^a(3)\ge2\).
Theorem~\ref{thm:three-conic-exclusion} explains why two positive
ellipses cannot do the same job. Could there be a third algebraic
cycle? The reduced union of the carriers would have degree at least
five, or at least six for radial top after removal of common factors.

For the unrestricted classes,
\[
W^a(3)\le M^a(3)\le S^a(3)\le H^a(3).
\]
Llibre, Ram\'irez and Sadovskaia
\cite[Conjectures~2 and~3]{LlibreRamirezSadovskaia2010}
asked whether the unrestricted maximum is \(1+(n-1)(n-2)/2\),
which gives two in degree three. Graham's preprint
\cite[Theorem~1]{Graham2026} reports three algebraic limit cycles
on one irreducible quintic for an unrestricted cubic. If confirmed,
this would refute the cubic conjecture, give \(H^a(3)\ge3\), and
attain the degree-five lower bound in
Proposition~\ref{prop:degree-four-carrier-barrier}. Our proofs are
independent of this report. Whether \(W^a(3)=2\) remains open.
In particular the ellipse bound leaves open the possibility of
several positive cycles on a single curve of higher degree.

The ten-pair minimum concerns the original coordinates. Over all
affine placements the minimum drops to eight for connected reversible
graphs. Can seven pairs suffice in the original parameter interval
if we allow disconnected graphs? Theorem~\ref{thm:seven-reversible}
attains seven at a different speed. It remains open whether six
pairs can support two such cycles for any choice of field.

Theorem~\ref{thm:principal-saddle-portrait} identifies the two
exterior basins in the whole plane, so intersection with the
forward invariant positive quadrant gives the chemical basins.
The basin boundary inside the circle is the repelling cubic oval.

Corollary~\ref{cor:principal-open-count} preserves the complete
count and basin partition under arbitrary sufficiently small cubic perturbations.
The explicit direction in Proposition~\ref{prop:two-cycle-family}
also preserves the algebraic carriers and the reaction graph.
The interval in Theorem~\ref{thm:rational-chemical-interval} is exact
for its fixed rational placement. It would be useful to characterize
all placements for which the analytic two-cycle regime admits a
reversible realization.

\section{Proof certificates and reproducibility}
\label{sec:resultants}

The whole-plane count, basin partition and escape statements follow
from the analytical arguments above. For \(|s|\le1/25000\), the
appendices give separate checks of stability and the count. The first
uses an exact correction of the cofactor integrals. The second uses
a localization bound and three regional sign tests. Neither procedure
requires integrating a trajectory numerically.

Extract \path{verification.tar.gz} from the paper's Zenodo record
and enter \path{verification/exact_chemical_clock/}. In the arXiv
source distribution use \path{anc/}. The replay requires
\texttt{uv}, Python 3.14 and SageMath (tested with version 10.9).
Run \texttt{bash replay.sh} there. This checks the file hashes,
replays the center and interval calculations and reconstructs the polynomial data in
SymPy \cite{MeurerEtAl2017}, including the endpoint Sturm counts,
equilibrium census and regional covers.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.39\linewidth}X@{}}
\toprule
Claim & Certificate or verification program\\
\midrule
\multicolumn{2}{@{}l}{In \path{data/}}\\
Fixed curves and stability & \path{two_cycle_family.json}\\
Ten-pair realization & \path{two_cycle_sparse.json}\\
Base equilibrium census & \path{two_cycle_equilibria.json}\\
\midrule
\multicolumn{2}{@{}l}{In \path{proofs/principal_dynamics/}}\\
Barrier and concentration & \path{exterior_return.json}, \path{exterior.json}\\
Uniform signs (Lemma~\ref{lem:principal-annulus-margin}) &
\path{family_regions.json}, \path{test_family_audit.py}\\
Rational and integer rates & \path{rational_rates.json}, \path{rational_rates.py}\\
Connected graph comparisons & \path{test_rational_rates.py}\\
Base count (Appendix~\ref{app:base-checks}) & \path{count_certificate.json}\\
Core, annulus and exterior at \(s=0\) &
\path{core_certificate.json}, \path{annulus_certificate.json},
\path{exterior_dulac.json}\\
\bottomrule
\end{tabularx}
\end{center}

The tests in \path{test_clock_alternatives.py},
\path{test_affine_supports.py} and \path{test_nine_complex.py}
independently expand the field, the chart identities and the reaction
directions in the alternative placements.
The files \path{test_clock_pole.py} and \path{test_seven_pairs.py}
check the integer example and the two-path realizations.
The independent energy calculation in \path{test_energy_ranks.py}
checks the seven- and eight-cycle calculations.
For Theorem~\ref{thm:chemical-ten}, \path{verify_center_ten.py}
checks the rational contraction estimates and calls
\path{center_ten_facets.py} for the interval bounds on the
placement and circuit. The independent two-center calculation
uses \path{verify_paired_centers.py}. These three files use SageMath.
At the top level \path{verify_two_cycle_sparse.py} reconstructs the
translated field independently of the rate generator, and
\path{certify_two_cycle_equilibria.py} checks the elimination in
Appendix~\ref{app:base-checks}. The full Bernstein subdivisions for
the parameter interval are in \path{family_regions.json}.
The entries \texttt{controls}, \texttt{annulus}, \texttt{core} and
\texttt{exterior} encode the inequalities of
Lemma~\ref{lem:principal-annulus-margin}. The following SHA-256
identifies the mathematical content of this certificate, including
the parameter interval and subdivision trees.
\begin{center}\small\texttt{0d6c642bf03044c6dc791db73142cdc36c8e1ac8c7618b48ebedba4e31996d46}\end{center}
The digest uses the UTF-8 bytes of the sorted compact JSON object
after removing the top-level \texttt{input\_sha256} map.
The verifier checks that map separately against the data and code,
then prints the digest for comparison with the value above.
\label{app:parameter-discovery}
All coefficients are explicit. Verification is independent of the
search that produced them.

\appendix

\section{A second proof of the multiplier signs}
\label{app:second-stability}
For the original geometry one can check stability on the two curves
without a projective chart. Here we give the pointwise certificate
that also enters the regional count in Appendix~\ref{app:regional}.

\subsection{A positive representative for both multiplier integrals}

The return multipliers of our two orbits differ from one by less
than \(10^{-6}\) (Section~\ref{sec:conditioning}). To determine
on which side of one each lies, we use the cofactor-period formula
\cite{GiacominiGrau2005}. The difficulty is cancellation within the
period integrals. We may add a total time derivative to the integrand
without changing either integral. The following lemma turns the two
stability questions into one pointwise sign test.
\begin{lemma}[A joint stability certificate]
\label{lem:joint-stability}
Let a planar \(C^1\) field \(X\) have disjoint periodic orbits
\(\gamma_f\subset\{f=0\}\) and \(\gamma_g\subset\{g=0\}\), with
\(f,g\) of class \(C^2\) near the orbits,
\(\nabla f\ne0\) on \(\gamma_f\), \(\nabla g\ne0\) on
\(\gamma_g\), and invariant-curve identities
\(X(f)=K_ff\), \(X(g)=K_gg\) with continuous cofactors.
Assume \(g\ne0\) on \(\gamma_f\)
and \(f\ne0\) on \(\gamma_g\).  If \(a,b>0\) and a single-valued
\(C^1\) function \(B\), defined near both orbits, satisfy
\[
aK_g-bK_f+X(B)>0\quad\hbox{on }\gamma_f\cup\gamma_g,
\]
then \(\gamma_f\) is hyperbolic attracting and \(\gamma_g\) is
hyperbolic repelling.
\end{lemma}
\begin{proof}
The integral of \(X(B)\) over a period is zero.  So are
\(\oint_{\gamma_f}K_g\,\dd t=\oint_{\gamma_f}X(\log|g|)\,\dd t\)
and \(\oint_{\gamma_g}K_f\,\dd t\).  The positive integrals in the
hypothesis therefore equal \(-b\oint_{\gamma_f}K_f\,\dd t\) and
\(a\oint_{\gamma_g}K_g\,\dd t\).  Using \(f\), respectively \(g\),
as a transverse coordinate shows that these cofactor integrals are the
logarithms of the nontrivial Floquet multipliers.  Their strict signs give
the conclusion.
\end{proof}

For our field the weights \(2,3\) cancel the contribution of
\(\mathcal W\), whose cofactors are \(2J_{F,G}\) and \(3J_{F,G}\).
The remaining expression factors as
\begin{equation}
N=2K_G-3K_F
=\frac{9\sqrt3}{10}
\left(x-\frac{160\sqrt3}{3}y-\frac{100}{101}\right)
\left(x-\frac{\sqrt3}{3}y-\frac{284719}{5400}\right).
\label{eq:two-cycle-N}
\end{equation}
This function changes sign along the ovals. We seek a
\emph{cohomological correction} \(\mathcal X(B)\) making
\(\mathcal R=N+\mathcal X(B)\) positive on both. At this stage
we need no sign between the ovals.

The three factors \(\ell,L,\Theta\) are nonzero on the closed disk,
as verified below. We can therefore use the single-valued function
\[
 B=\Psi+A_\ell\log|\ell|+A_L\log|L|+A_\Theta\log|\Theta|.
\]
Taking \(\Psi\) cubic makes the search finite-dimensional.
Differentiating the logarithms gives a rational integrand
\(\mathcal R\) that depends affinely on the unknown coefficients.
Once these coefficients are fixed, we can prove positivity by
univariate polynomial inequalities on the two curves.
Let
\begin{align}
A_\ell&=\frac{22507351771}{10^{10}},&
A_L&=\frac{69766758853}{10^{10}},&
A_\Theta&=\frac{3746323841}{5\cdot10^9},
\label{eq:two-cycle-log-coefficients}
\end{align}
and define the cubic polynomial
\begin{align}
\Psi={}&-\frac{54467}{2\cdot10^9}x^3
-\frac{114069}{5\cdot10^9}x^2y
+\frac{4935041}{5\cdot10^9}x^2
-\frac{70673}{2\cdot10^9}xy^2\notag\\
&+\frac{4684597}{2500000000}xy
-\frac{346094643}{2\cdot10^9}x
-\frac{17697}{10^{10}}y^3
+\frac{4505373}{10^{10}}y^2
-\frac{234332681}{2\cdot10^9}y.
\label{eq:two-cycle-potential}
\end{align}
The resulting integrand is
\begin{equation}
\mathcal R=N+\mathcal X(\Psi)
+A_\ell\frac{\mathcal X(\ell)}{\ell}
+A_L\frac{\mathcal X(L)}{L}
+A_\Theta\frac{\mathcal X(\Theta)}{\Theta}.
\label{eq:two-cycle-residual}
\end{equation}
\begin{lemma}[Positive cohomological representative]
\label{lem:cohomological-hyperbolicity}
The function \(\mathcal R\) is regular on the closed unit disk and strictly
positive on both ovals.  With
\(\Lambda_F=\oint_{\Gamma_F}K_F\,\dd t\) and
\(\Lambda_G=\oint_{\Gamma_G}K_G\,\dd t\),
\[
\oint_{\Gamma_F}\mathcal R\,\dd t=-3\Lambda_F>0,
\qquad
\oint_{\Gamma_G}\mathcal R\,\dd t=2\Lambda_G>0.
\]
Consequently the circle is attracting and the cubic oval is repelling;
both are hyperbolic limit cycles.
\end{lemma}

Figure~\ref{fig:two-cycle-cohomology} illustrates the change of integrand
while retaining the positive time density along each oval.  Positivity of
the corrected density and equality of the signed areas are both essential.

\begin{figure}[!tb]
\centering
\includegraphics[width=\textwidth]{two_cycle_cohomology.png}
\caption{Positive density, unchanged integral.  Each row uses one forward traversal \(\gamma(s)\),
\(0\le s\le1\), and plots the densities \(N(\gamma(s))\,dt/ds\) and
\(\mathcal R(\gamma(s))\,dt/ds\), with different vertical scales.
Their signed areas agree because the correction integrates to zero.  The
positive right-hand areas therefore determine the signs of the original
cofactor integrals.  Curves are evaluations of the exact formulas, with
endpoint singularities canceled analytically; Lemma~\ref{lem:cohomological-hyperbolicity}
proves positivity on the complete ovals independently of the drawing.}
\label{fig:two-cycle-cohomology}
\end{figure}

\begin{proof}
All logarithms implicit in \eqref{eq:two-cycle-residual} are legitimate on
both ovals.  Indeed, \(\ell\le-1/100\).  For \(L\), its constant is
\(-47571/800\), its squared linear radius is \(27/16\), and
\begin{equation}
\left(\frac{47571}{800}\right)^2-\frac{27}{16}
=\frac{2261920041}{640000}>0.
\label{eq:two-cycle-L-margin}
\end{equation}
Thus \(L<0\) on the disk, and \(\Theta<0\) there by the proof of
Lemma~\ref{lem:two-cycle-geometry}.  The correction is consequently regular
on the closed disk.

It remains to prove \(\mathcal R>0\).  Every endpoint below is rational, and
every asserted root count is obtained by an exact Sturm sequence over
\(\mathbb Q\).  On \(F=0\), rationalization writes the numerator as
\(A_F(z)+\sqrt3B_F(z)\), of degree \(18\), over the denominator
\(\mathcal D_F\) displayed in \eqref{eq:two-cycle-circle-denominator}.
Its quartic factor has no real root, because its conjugate norm has none and
it is positive at \(z=0\); hence \(\mathcal D_F>0\) on \(\R\).  The integer
coefficients of \(A_F\) and \(B_F\) are listed in
Table~\ref{tab:circle-numerator}.
The norm \(A_F^2-3B_F^2\) has exactly two real roots, one in each interval
of \eqref{eq:two-cycle-circle-isolators}.
Neither \(A_F\) nor \(B_F\) has a root in either interval, and the two have
the same sign there.  Both norm roots therefore belong to the conjugate
\(A_F-\sqrt3B_F\), not to the actual numerator.  The latter is positive at
\(z=0\) and at the omitted projective point, so \(\mathcal R>0\) on
\(\Gamma_F\).

For the cubic, put \(w=G_V\), so \(w^2=\Delta(U)\).  Exact reduction modulo
this relation and cancellation of the common factor
\eqref{eq:two-cycle-common-factor} gives
\begin{equation}
\begin{gathered}
\mathcal R\bigm|_G=\frac{E(U)+O(U)w}{D(U)},\qquad
\deg(E,O,D)=(8,7,1),\\
D(U)=d_0\left(U+\frac{16059}{100}\right),\qquad d_0>0.
\end{gathered}
\label{eq:two-cycle-reduction}
\end{equation}
Appendix~\ref{app:sign-polynomials} fixes the common normalization and lists
all coefficients in Tables~\ref{tab:oval-even} and \ref{tab:oval-odd}.  Equation
\eqref{eq:two-cycle-reduction} is independently checked
as an identity modulo \(w^2-\Delta(U)\).  Since \(\abs U\le2\) on the disk,
the denominator is positive, with interval margin \(15859/100\).

Let \(H_E=E^2-O^2\Delta\).  The conjugate norm of \(E\) has one real root on
\([-2,2]\), isolated in \eqref{eq:two-cycle-E-isolator}, and the conjugate
norm of \(H_E\) has two, isolated in \eqref{eq:two-cycle-H-isolators}.
In all three intervals the rational and \(\sqrt3\)-components are root-free
and have the same sign, so every norm root again belongs only to the conjugate
polynomial.  Reference values at \(U=0\) are positive.  Hence
\(E>0\) and \(H_E>0\) throughout \([-2,2]\).  For a real branch,
\[
(E+Ow)(E-Ow)=H_E>0,\qquad (E+Ow)+(E-Ow)=2E>0,
\]
so both branch numerators are positive.  This proves
\begin{equation}
\boxed{\mathcal R>0\quad\text{on both }\Gamma_F\text{ and }\Gamma_G.}
\label{eq:two-cycle-R-positive}
\end{equation}

The correction terms in \eqref{eq:two-cycle-residual} have zero period on
either closed orbit.  Moreover, \(G\ne0\) on \(F=0\) and \(F\ne0\) on the
compact \(G\)-oval, so
\begin{align}
\oint_{\Gamma_F}K_G\,\dd t
&=\oint_{\Gamma_F}\mathcal X(\log\abs G)\,\dd t=0,\\
\oint_{\Gamma_G}K_F\,\dd t
&=\oint_{\Gamma_G}\mathcal X(\log\abs F)\,\dd t=0.
\end{align}
Thus Lemma~\ref{lem:joint-stability} gives the signs of both
logarithmic multipliers \(\Lambda=\log\mu\). For period \(T\), the
Floquet exponent per unit time is \(\Lambda/T\). Here we obtain
\begin{equation}
\oint_{\Gamma_F}N\dd t=-3\Lambda_F>0,\qquad
\oint_{\Gamma_G}N\dd t=2\Lambda_G>0.
\label{eq:two-cycle-exponents}
\end{equation}
Thus \(\Lambda_F<0<\Lambda_G\).  Both periodic orbits are hyperbolic, hence isolated.
\end{proof}

\subsection{The same correction at both parameter endpoints}
We give an alternative verification of the dynamical assertion in
Proposition~\ref{prop:two-cycle-family} on \(|s|\le1/25000\).

Direct differentiation gives
\[
K_F^{\mathcal Z}=2\ell(qx-py)+6yL,\qquad
K_G^{\mathcal Z}=3G_y.
\]
Thus both Darboux identities persist for every \(s\), with cofactors
\(K_{F,s}=K_F+sK_F^{\mathcal Z}\) and
\(K_{G,s}=K_G+sK_G^{\mathcal Z}\).  The geometry is unchanged.
On the circle, the tangent speed is
\(\Sigma_s=\ell(m_0+m_xx+m_yy+sL)\).
At each endpoint, the constant term of the affine factor is less than
\(-1200\), and its squared constant exceeds the sum of its squared linear
coefficients by more than \(1500000\).  The affine factor is therefore
negative on the disk, at both endpoints and hence throughout the interval.
On the cubic, the tangent scalar in \eqref{eq:two-cycle-tangent}
becomes \(\Theta_s=\Theta+4s\ell\).
Its Hessian determinant is unchanged and negative.  The boundary test in
Appendix~\ref{app:family-signs} proves \(\Theta_s<0\) at both endpoints;
the maximum argument used for \(\Theta\), followed by affine interpolation
in \(s\), proves the same sign throughout the disk.  Hence both ovals
remain regular periodic orbits.

Keep the original correction \(B\) fixed and set
\begin{equation}
\mathcal R_s=\mathcal R+s\mathcal D,\qquad
\mathcal D=2K_G^{\mathcal Z}-3K_F^{\mathcal Z}+\mathcal Z(B).
\label{eq:family-residual}
\end{equation}
This is exactly \(2K_{G,s}-3K_{F,s}+\mathcal X_s(B)\).
The endpoint certificates in Appendix~\ref{app:family-signs} give
\(\mathcal R_{-1/25000}>0\) and \(\mathcal R_{1/25000}>0\) on both
ovals.  Positivity for intermediate \(s\) follows pointwise by affine
interpolation. Lemma~\ref{lem:joint-stability} gives both strict Floquet
signs, without numerical integration.

\section{Exact sign-certificate polynomials}
\label{app:sign-polynomials}

This appendix collects the polynomial data, normalizations, and isolating
intervals used in Lemma~\ref{lem:cohomological-hyperbolicity}.  We return to
the notation of Section~\ref{sec:two-cycle-witness}: \(F\) is the unit circle
polynomial, \(G\) is the cubic carrier, and \(\mathcal R\) is the corrected
cofactor integrand.  The displayed data permit independent Sturm verification.

For each numerator below the isolated norm roots belong to the
conjugate factor, by the sign tests in Lemma~\ref{lem:cohomological-hyperbolicity}.

On the circle, the rational parameterization \(x=(1-z^2)/(1+z^2)\),
\(y=2z/(1+z^2)\) writes \(\mathcal R\) as
\(\bigl(A_F(z)+\sqrt3B_F(z)\bigr)/\mathcal D_F(z)\), where
\begin{multline}
\mathcal D_F(z)=1818\cdot10^{15}\,(z^2+1)^5(201z^2+1)^2\\
{}\times\bigl(4513381283z^4+114029000\sqrt3z^3+9034978366z^2
+114029000\sqrt3z+4512957083\bigr).
\label{eq:two-cycle-circle-denominator}
\end{multline}
The numerator components are
\begin{equation}
A_F(z)=\sum_{k=0}^{18}a_kz^k,\qquad
B_F(z)=\sum_{k=0}^{18}b_kz^k,
\label{eq:appendix-circle-parts}
\end{equation}
the integers \(a_k,b_k\) being those of Table~\ref{tab:circle-numerator}.
The two real roots of \(A_F^2-3B_F^2\) are isolated in
\begin{equation}
\left(-\frac{20322389}{20000000},-\frac{25402983}{25000000}\right),\qquad
\left(\frac{10161199}{10000000},\frac{5080601}{5000000}\right).
\label{eq:two-cycle-circle-isolators}
\end{equation}

On the compact oval, put \(w=G_V\), so \(w^2=\Delta(U)\).  Reduction by this
relation and cancellation of the common factor
\begin{multline}
\left(U+\frac{16059}{100}\right)^3
\left(U^2-\frac{101}{50}U+\frac{2701}{2500}\right)^2\\*
{}\times\left(U^3+\frac{79891}{450}U^2
+\frac{83036622553}{3240000}U
+\frac{433696362579577}{108000000}\right)
\label{eq:two-cycle-common-factor}
\end{multline}
gives \eqref{eq:two-cycle-reduction}, with
\begin{equation}
E(U)=\sum_{k=0}^{8}\bigl(e_k+\sqrt3\,e_k'\bigr)U^k,\qquad
O(U)=\sum_{k=0}^{7}\bigl(o_k+\sqrt3\,o_k'\bigr)U^k,
\label{eq:appendix-oval-parts}
\end{equation}
with the integers of Tables~\ref{tab:oval-even} and~\ref{tab:oval-odd}.
The four integer coefficient lists have no common divisor; the displayed
normalization uses \(d_0=5950054334542369041\cdot10^{23}>0\).
The conjugate norm of \(E\) has one real root on \([-2,2]\), isolated in
\begin{equation}
\left(\frac{8191867}{5000000},\frac{8191869}{5000000}\right).
\label{eq:two-cycle-E-isolator}
\end{equation}
The conjugate norm of \(H_E=E^2-O^2\Delta\) has two on that interval,
isolated in
\begin{equation}
\left(-\frac{341446972454313}{2\cdot10^{14}},
-\frac{853617431135779}{5\cdot10^{14}}\right),\qquad
\left(\frac{17268965885901}{10^{13}},
\frac{1079310367869}{625000000000}\right).
\label{eq:two-cycle-H-isolators}
\end{equation}

\begin{table}[!htbp]
\centering
\scriptsize
\caption{Integer coefficients of the circle residual components $A_F$ and $B_F$ in \eqref{eq:appendix-circle-parts}.}
\label{tab:circle-numerator}
\begin{tabular}{@{}r r r@{}}
\toprule
$k$ & \multicolumn{1}{c}{$a_k$} & \multicolumn{1}{c}{$b_k$}\\
\midrule
18 & $-197336723170161478199107345468331427$ & $113932833497018452486272032925146100$\\
17 & $17251265358389219890473090281642328$ & $-9961665491749060121768422725618000$\\
16 & $-773576359115924326035401861934122649$ & $446624531391244702647133761524894700$\\
15 & $50354155203721222099112433301910808$ & $-29070846114151377846662715999348000$\\
14 & $-929260102269254928351938190852724080$ & $536513151138443082697809764977602000$\\
13 & $30866527724814042497331710412481112$ & $-17814667924806569237995736962572000$\\
12 & $74054503592846386769290341972436072$ & $-42749891114947325247015382215661200$\\
11 & $-37289145669673610596828994399525928$ & $21530406636001785343930296265820000$\\
10 & $1024975030558977130150710996129726370$ & $-591771991014945414727148548734074600$\\
9 & $-52269200473563414728941262489731000$ & $30175630794863666316106629239760000$\\
8 & $797480678480604932414305160890613598$ & $-460427691942576956842795801113605400$\\
7 & $-17468086650634852200732674708950392$ & $10085047243376998066398437271972000$\\
6 & $202471170554223406144987048908226456$ & $-116895875731162684620338462361138800$\\
5 & $-252913988444867176187685916799352$ & $146068349958734042228425805132000$\\
4 & $2904784427892676570534644880017520$ & $-1677064229765845980556967369762000$\\
3 & $-1245085741128269857474053392248$ & $719342773504971731383839348000$\\
2 & $14258392096368807805607494864857$ & $-8232017274122074445860704494700$\\
1 & $-2053538275438822562147550848$ & $1186843667273146506021090000$\\
0 & $23486019621382081830402817635$ & $-13559544702760216684722826100$\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Integer coefficients of the even branch part $E$ in \eqref{eq:appendix-oval-parts}.}
\label{tab:oval-even}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}r r r@{}}
\toprule
$k$ & \multicolumn{1}{c}{$e_k$} & \multicolumn{1}{c}{$e_k'$}\\
\midrule
8 & $3300013856483939117812500000000000$ & $-3422870550406305084375000000000000$\\
7 & $1578273509617711756918017187500000000$ & $-1362961568726863067297703125000000000$\\
6 & $228242932007165812687547097140625000000$ & $-165687054280732614983796241406250000000$\\
5 & $-2006161043938739568292983966488906250000$ & $-377789940478077844949250305451562500000$\\
4 & $-2838865753542607643553979274522242870312500$ & $1638747971517320732197548281253335890625000$\\
3 & $-131158821359522148951081234401418914362125000$ & $75732117274114410040844286124372877311875000$\\
2 & $4052040558224509317411144284349635817214237500$ & $-2339444947695462764757984570964659605136975000$\\
1 & $7045312436919202869963673783548244941502516575$ & $-4067619929022044916719066859401488589375455250$\\
0 & $-21822318033064583134336825834317124818346345497$ & $12599126594635268483617370454631999487958920670$\\
\bottomrule
\end{tabular}
\par\medskip
\caption{Integer coefficients of the odd branch part $O$ in \eqref{eq:appendix-oval-parts}.}
\label{tab:oval-odd}
\begin{tabular}{@{}r r r@{}}
\toprule
$k$ & \multicolumn{1}{c}{$o_k$} & \multicolumn{1}{c}{$o_k'$}\\
\midrule
7 & $127196390347965000000000000000000$ & $-25435256891296500000000000000000$\\
6 & $19958423068883806875000000000000000$ & $-4693350842539968757500000000000000$\\
5 & $-3715722240185332032432250000000000000$ & $1965431552421100244929575000000000000$\\
4 & $-860802999255779864092947362500000000000$ & $573321425461406083107916021250000000000$\\
3 & $-49816275832268640304410253248975000000000$ & $28759285442427240871344890917732500000000$\\
2 & $4092848279472646067020182153561875000000000$ & $-2363229291825280872840606280256343600000000$\\
1 & $203451839370504483711614889486750559520000000$ & $-117462972618811721474403811504732676236000000$\\
0 & $-419690110030274102630339963623949228276400000$ & $242308256722674006982318030013252906658840000$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{Endpoint signs for the fixed-carrier family}
\label{app:family-signs}

All polynomial inputs below are obtained by rational operations from the
field of Section~\ref{sec:two-cycle-witness} and the correction in
Appendix~\ref{app:second-stability}.
No further fitted coefficients are used.
For \(s=\pm1/25000\), write the reduced circle restriction as
\[
\mathcal R_s\!\left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right)
=\frac{C_s(t)}{D_s(t)},\qquad D_s(0)>0.
\]
Cancellation leaves \(\deg C_s=\deg D_s=14\). The denominator cannot
vanish, since its factors come from \(\ell,L,\Theta\), all negative
on the disk. The omitted point \((-1,0)\) also has positive residual.

For the cubic restriction, put \(G(U,V)=a_2V^2+b(U)V+c(U)\),
\(w=2a_2V+b(U)\), and \(w^2=\Delta=b^2-4a_2c\).
Reduce the numerator and denominator of \(\mathcal R_s\) modulo \(G\)
and substitute \(V=(w-b)/(2a_2)\), obtaining
\((n_0+n_1w)/(d_0+d_1w)\). Set
\[
\widehat E_s=n_0d_0-n_1d_1\Delta,\quad
\widehat O_s=n_1d_0-n_0d_1,\quad
\widehat D_s=d_0^2-d_1^2\Delta.
\]
Divide these three polynomials by their monic common gcd and choose a
common sign so that the denominator is positive at zero. Denote the result
by \(E_s,O_s,J_s\). Then
\[
\mathcal R_s|_{G=0}=\frac{E_s+O_sw}{J_s},\qquad
(\deg E_s,\deg O_s,\deg J_s)=(11,10,4).
\]
The denominator \(J_s\) is a positive constant multiple of a rational
quartic with no roots in \([-2,2]\). Thus it suffices to prove
\(E_s>0\) and \(H_s:=E_s^2-O_s^2\Delta>0\) on that interval.

For a polynomial \(P=A+\sqrt3B\), count the roots of the squarefree
part of \(A^2-3B^2\). The counts for \(C_s,E_s,H_s\) are respectively
\(2,1,2\), with degrees \(28,22,42\), on \(\mathbb R,[-2,2],[-2,2]\).
Table~\ref{tab:family-isolators} isolates every one of these roots.
On each listed interval, rational Sturm counts give zero roots for both
\(A\) and \(B\), and both are positive at its midpoint. Every norm root
therefore belongs only to \(A-\sqrt3B\). Since all three tested
polynomials are positive at zero, the required signs follow.
This procedure is unchanged by a common positive constant normalization.
One may remove positive contents at every Sturm division to keep the
integer coefficients small; this does not change any sign variation.

For completeness, the circle numerator of \(-\Theta_s\) has degree four;
its squarefree conjugate norm has degree six and no real roots at either
endpoint. Its value at \(t=0\), and \(-\Theta_s(-1,0)\), are positive.
This supplies the boundary sign used in Proposition~\ref{prop:two-cycle-family}.

\begin{table}[!htb]
\centering\small
\caption{Complete endpoint norm-root isolations. Each integer $k$ denotes the open rational interval $(k/10^{20},(k+1)/10^{20})$. All component signs are positive; these are roots of the conjugate embedding only. The table is generated from the exact endpoint replay.}
\label{tab:family-isolators}
\begin{tabular}{@{}lrr@{}}
\toprule
Polynomial & $s=-1/25000$ & $s=1/25000$\\
\midrule
$C_s$ & $-101611939382575636310$ & $-101611936973309767017$\\
$C_s$ & $101612003856618774979$ & $101612006429375737301$\\
$E_s$ & $163837357654799026498$ & $163837358331405317088$\\
$H_s$ & $-170723485472764976395$ & $-170723486981544436830$\\
$H_s$ & $172689658111128971493$ & $172689659606918347114$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage

\section{A second count by regional sign tests}
\label{app:regional}\label{sec:family-common-barrier}
Here we restrict \(s\) to \([-1/25000,1/25000]\). The following
argument checks the count independently of the global comparison.
Write \(\mathcal A=\{F<0,G<0\}\) for the open annulus and
\(D_{\rm c}=\{F<0<G\}\) for the core. The index of a periodic
orbit is one \cite{Perko2001}. The node cannot lie inside, since
its unbounded cubic branch runs to infinity without meeting any
periodic orbit. The indices of the other equilibria force the
focus alone inside. This gives Corollary~\ref{cor:principal-nesting}
independently, by the same crossing argument.

\subsection{A barrier for periodic orbits}
We use the rational coordinates of Section~\ref{sec:principal-equilibria}.
The fixed tangent scalar becomes

\[
 \Theta=\frac{180000xz+29017300x+180000z^2-181800z-29296619}{340875}.
\]
Lemma~\ref{lem:cohomological-hyperbolicity} gives \(\ell,L,\Theta<0\) on \(F\le0\).
The factorization of \(2K_G-3K_F\) in \eqref{eq:two-cycle-N}
suggests taking one of its lines as a section. Put
\[
 m=160/3,\quad b=1/a,\quad J=x-mz-b,\quad
 c=(3am^2+a-b)^{-1}=\frac{30300}{261146203}.
\]
We want a function \({\mathcal U}\) whose derivative has the sign of \(J\)
along a suitable level. Then a trajectory that crosses this level
and returns must also meet the section, where we can determine the
direction of motion from a quadratic. Seek \({\mathcal U}=(a-x)\phi(J)\) with
\(\phi(0)=1\) whose derivative vanishes on the section for every
parameter. There
\[
 P_s=-c\ell\,H_sJ,\qquad
 H_s{\mathcal U}=-P_s-\ell\phi'(0)H_sJ .
\]
Indeed the first identity follows for \(s=0\) by substitution, and for
the variation from \(ZJ=-G_z/c\) on the section, as verified below.
Thus \(\phi'(0)=c\) gives the desired cancellation. Choosing the
constant logarithmic derivative \(\phi'/\phi=c\) leaves a polynomial
after we divide \(H_s{\mathcal U}\) by the positive exponential. We use the
barrier function and level
\[
 {\mathcal U}=(a-x)e^{cJ},\qquad R=\frac{79841}{20000}.
\]
For \(s=0\)
we obtain \(H{\mathcal U}=Je^{cJ}D/C\), with \(C=23503158270000\) and
\begin{align*}
 D={}&43578975000x^3-2287650000x^2z+3851143215750x^2\\
 &+43033575000xz^2-2345694774000xz-365433594056600x\\
 &+1131694002750z^2+2371485353505z+365185341363442 .
\end{align*}

The key identity preserves the factor \(J\) in the normal velocity of
the barrier. From \(3amL_z=pa+r\) and \(x\ell=F-a(J+mz)-z^2/3\),
\[
 ZJ+c^{-1}G_z=J(G_z-2amL).
\]
Combining this with the base identity gives
\begin{equation}\label{eq:family-barrier-velocity}
 H_s{\mathcal U}=Je^{cJ}W_s,\qquad
 W_s=\frac DC-sc\ell(G_z-2amL).
\end{equation}
We shall use \(W_s>0\) on \([-16/5,a]\times[-168,168]\).
Indeed, as a quadratic in \(z\), \(D\) has leading coefficient in
\((0,1.2\cdot10^{12})\) and discriminant \(-75B_4(x)\).
All five degree-four Bernstein coefficients of \(B_4\) on the stated
\(x\)-interval exceed \(4.4\cdot10^{21}\) by exact expansion
(Section~\ref{sec:resultants}). Completing
the square gives
\[
 \frac DC\ge \frac{75\cdot4.4\cdot10^{21}}{4\cdot1.2\cdot10^{12}C}
 >\frac{29}{10000}.
\]
Here \(C=23503158270000\). On this box \(|L|<127,\ |F|<9500\),
so \(|G_z|=|2zL/3+L_zF|<20000\). Since \(|\ell|<5,\ 2am<108\)
and \(c<1/8600\), the absolute perturbation is below \(1/1000\).

On \(J=0\) the section velocity \(\nu_s(x)=(H_sJ)(x,(x-b)/m)\) obeys
\[
 \nu_s(x)=\frac{261146203}{14242881024000000}A(x)
        -\frac{s}{c}G_z(x,(x-b)/m),
\]
where \(A(x)=3675612435835x^2+7303378132984x-10906783040400\).
Direct substitution gives \(\nu_0(a-R)>1/5\) and
\(|\nu_s(a-R)-\nu_0(a-R)|<1/16\).

Thus \(a-R<x_-\) by the signs of \(\nu_s\) and its two roots.

\subsection{Localization by the barrier}
The concentration bound first confines every candidate to a large
triangle. We then use \({\mathcal U}=R\) to cut off its far left corner and
the direction of motion on \(z=\pm2\) to bound the height.
Lemma~\ref{lem:principal-annulus-margin} will verify the concentration
hypothesis independently of these geometric bounds.

\begin{lemma}[Uniform localization]\label{lem:family-cycle-box}\label{lem:principal-exterior-box}
Suppose the total chemical concentration \(S=X+Y\) satisfies
\(\dot S<0\) on \(X,Y>0,\ S\ge289/2\) at both parameter endpoints.
Then for every \(|s|\le1/25000\), every periodic orbit and its bounded
interior satisfy
\[
 -607/200<x<8/3,\qquad -2<z<2,\qquad x+z/\sqrt3<3/2 .
\]
The same bounds hold for any homoclinic loop of the left section
saddle and its bounded interior.
\end{lemma}
\begin{proof}
All axis margins are strictly positive throughout the family by the
source inequalities in Section~\ref{sec:principal-minimal-network}. The two section equilibria are
positive in chemical coordinates. A ray from the right one within the
positive quadrant meets every cycle by
Corollary~\ref{cor:principal-nesting}, so forward invariance and
periodicity put the cycle in that quadrant. A homoclinic trajectory
starts there in sufficiently negative time and stays there as well.
The maximum of \(S\) on either compact curve has \(\dot S=0\),
including when attained at the saddle. The assumed signs interpolate
affinely in \(s\) and thus give the triangle
\[
 x>-95,\qquad z>-48\sqrt3,\qquad x+z/\sqrt3<3/2 .
\]
In particular \(|z|<168\). We claim that \({\mathcal U}\le R\) in this triangle
implies \(x>-16/5\). For \(x\ge a\) this is immediate. Otherwise
\(z<\sqrt3(3/2-x)\) and \(160\sqrt3/3<93\) give
\(J>94x-281/2\). Given \(x>L_0\), put \(r=c(94L_0-281/2)\).
Any positive lower bound \(E\le e^r\) yields
\(x\ge a-Re^{-cJ}>a-R/E\). Table~\ref{tab:principal-bootstrap}
iterates this implication from \(L_0=-95\), using
\(E=1+r+r^2/2+r^3/6\) in the first row and \(E=1+r\) thereafter.
Taylor's remainder gives both bounds.
\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.55}
\begin{tabular}{ccc}
\toprule
Old lower bound & Exponential lower bound & New lower bound \\
\midrule
$\displaystyle x>-95$ & $\displaystyle e^{cJ}>\frac{5469255477899020388023327}{17809476223687510148907427}$ & $\displaystyle x>-12$ \\[3pt]
$\displaystyle x>-12$ & $\displaystyle e^{cJ}>\frac{222710653}{261146203}$ & $\displaystyle x>- \frac{15}{4}$ \\[3pt]
$\displaystyle x>- \frac{15}{4}$ & $\displaystyle e^{cJ}>\frac{246208303}{261146203}$ & $\displaystyle x>- \frac{13}{4}$ \\[3pt]
$\displaystyle x>- \frac{13}{4}$ & $\displaystyle e^{cJ}>\frac{247632403}{261146203}$ & $\displaystyle x>- \frac{321}{100}$ \\[3pt]
$\displaystyle x>- \frac{321}{100}$ & $\displaystyle e^{cJ}>\frac{247746331}{261146203}$ & $\displaystyle x>- \frac{16}{5}$ \\[3pt]
\bottomrule
\end{tabular}
\caption{Exact finite bootstrap on ${\mathcal U}\le R$, for $x<a$ in the chemical triangle. Each row assumes the old strict bound and proves the new strict bound using the uniform cap $R=79841/20000$.}
\label{tab:principal-bootstrap}
\end{table}

First use this implication on \({\mathcal U}=R\) alone. There \(x<a\) and
\eqref{eq:family-barrier-velocity} shows that \(H_s{\mathcal U}\) has the sign
of \(J\). Every cycle meets the ray \(J=0,\ x>x_+\), where \({\mathcal U}<R\).
A homoclinic trajectory has \({\mathcal U}\to a-x_-<R\) at both ends.
If either entered \({\mathcal U}>R\), the entrance would have \(J\ge0\) and
the exit \(J\le0\). Yet everywhere on \(J=0,\ {\mathcal U}\ge R\) we have
\(x\le a-R<x_-\), hence \(H_sJ=\nu_s(x)>0\).
This precludes the required crossing, including at the endpoints
of the excursion. Thus \({\mathcal U}\le R\) on the curve, giving \(x>-16/5\)
throughout.

At any intersection with \(z=\pm2\), the triangle gives
\(x<3/2+2/\sqrt3<8/3\). On \([-16/5,8/3]\times[-2,2]\),
\(|L|<65,\ |\ell|<5,\ |F|<11\). Using
\(Zz=-\ell(2xL+pF)+3FL\) gives \(|sZz|<1\).
The two base cuts are
\begin{align*}
 Q(x,-2)&=\frac3{20}x^3-\frac{746206189}{606000}x^2
                  -\frac{4401903599}{1800000}x-\frac{2215581073}{1818000},\\
 Q(x,2)&=\frac3{20}x^3-\frac{2353738367}{1818000}x^2
                  -\frac{1543320533}{600000}x-\frac{776657891}{606000}.
\end{align*}
In each polynomial
replace \(3x^3/20\) by the upper bound \(2x^2/5\). Both resulting
quadratics have maximum less than \(-3\) by completing the square.
Thus \(H_sz<0\) at either cut. Periodicity forbids crossings and
the enclosed equilibrium lies between them. The homoclinic case
has both limits strictly between the cuts and also admits no crossing.
Consequently \(-2<z<2\) and \(x<8/3\) throughout. Using
\(J>-167948/1515\) now gives
\[
 x\ge a-Re^{-cJ}>a-\frac{261146203R}{257787243}>-607/200 .
\]
The interior satisfies all the same strict affine inequalities
by convexity.
\end{proof}

\subsection{Exact signs on the three regions}
Set \(\delta=10^{-6}\). We keep \(B\) from
Appendix~\ref{app:second-stability} and \(\Theta\) fixed, including
when \(s\ne0\). In rational time use the densities
\begin{align*}
 b_{\rm c}&=\exp(\Psi_{\rm c})
 |\ell|^{a_{\ell,{\rm c}}}|L|^{a_{L,{\rm c}}}
 |\Theta|^{a_{\Theta,{\rm c}}}(-F)^{a_{F,{\rm c}}}G^{a_{G,{\rm c}}}
                  &&\text{on }D_{\rm c},\\
 b_{\rm e}&=\exp(\Psi_{\rm e})
 F^{a_{F,{\rm e}}}(-G)^{a_{G,{\rm e}}}(-L)^{a_{L,{\rm e}}}
                  &&\text{on }F>0,\ G<0,\ L<0 .
\end{align*}
At \(s=0\), Table~\ref{tab:principal-dulac-coefficients} gives the
coefficients of the cubic potentials and the exponents. At parameter
\(s\), add the shifts in Table~\ref{tab:family-regions}. Thus the
logarithm of each density is affine in \(s\). Both tables are in
Appendix~\ref{app:density-data}.

\begin{lemma}[Uniform divergence and monotonicity estimates]\label{lem:principal-annulus-margin}
Throughout the closed parameter interval the following inequalities hold.
\begin{enumerate}
\item In original time, \(\dot S<0\) for \(X,Y\ge0\), \(S=X+Y\ge289/2\).
\item In original time, on \(\overline{\mathcal A}\),
\[
 2K_{G,s}-3K_{F,s}+\mathcal X_s(B_*)>\delta,\qquad B_*=B-FG/1250000.
\]
\item In rational time, \(\operatorname{div}(b_sH_s)/b_s<-\delta\)
for the core density on \(D_{\rm c}\) and for the exterior density
on \(F>0\) inside the rectangle and half-plane of
Lemma~\ref{lem:family-cycle-box}.
\end{enumerate}
\end{lemma}
\begin{proof}
For the concentration bound put \(X=uS,\ Y=(1-u)S,\ S=(289/2)/w\).
We check positivity of the polynomial \(-w^3\dot S\) on \([0,1]^2\),
including its extension to \(w=0\). For the annulus subtract
\(\delta\) from the displayed left side and clear the positive denominator
\(-\ell L\Theta\). The result is polynomial since
\(\mathcal X_s(FG)=(K_{F,s}+K_{G,s})FG\) and the only other denominators
come from the three fixed logarithms. Both tests are affine in \(s\),
so checking the two endpoints suffices.

The divergence tests require one further coefficient.
On the closed rectangle of Lemma~\ref{lem:principal-exterior-box},
\(-L\ge88479/1600>55\). Moreover \(G<0\) on its subset \(F\ge0\).
For \(x<a\) this follows from \(G=\ell^3+FL\).
For \(x\ge a>1\), \(F>0\), and
\[
 \frac{\ell^3}{F}<\frac{(x-1)^2}{x+1}
                  \le\frac{25}{33}<55\le-L.
\]
At \(x=a\) the strict conclusion follows directly from \(FL<0\).
Let \(b_j\) be either density at parameter \(j\), and write
\[
 M(i,j)=-D_*\{\operatorname{div}H_i+H_i(\log b_j)+\delta\}.
\]
For the core use \(D_*=-\ell L\Theta\) on \(F\le0\le G\).
For the exterior use \(D_*=-L\) on
\[
 -607/200\le x\le8/3,\quad |z|\le2,\quad
 x+z/\sqrt3\le3/2,\quad F\ge0\ge G .
\]
After replacing the logarithmic derivatives of \(F,G\) by their
cofactors, \(M\) extends polynomially to the boundary. It is affine
in each input separately. Write \(-,+\) for the parameter endpoints
and \(t_*=(1+25000s)/2\). Then
\begin{align*}
 M(s,s)={}&(1-t_*)^2M(-,-)+t_*^2M(+,+)\\
 &+t_*(1-t_*)\{M(-,+)+M(+,-)\}.
\end{align*}
The two diagonal terms and the mean of the two crossed terms are
strictly positive on each corresponding domain. Thus the normalized
divergences are less than \(-\delta\) where the densities are defined.

The regional certificate in Section~\ref{sec:resultants} records
the complete subdivision trees for these polynomial inequalities.
The disk tests use \(x,y\in[-1,1]\), the exterior test uses the
affine image of this square onto the displayed rectangle, and the
concentration test uses the compactified square. Each split bisects
one coordinate, alternating axes. A leaf must prove a strict violation
of a domain inequality or strict positivity of all required margins
and any retained denominator by tensor Bernstein coefficients.
Strict exclusions preserve all boundary points.

For each polynomial, change to the tensor Bernstein basis on the initial
box. Its rational and \(\sqrt3\)-parts are computed exactly. With
\(q=10^{60}\) and \(r=\lfloor\sqrt{3q^2}\rfloor\), integer squaring
checks \(r^2<3q^2<(r+1)^2\). Each Bernstein coefficient is bounded below
using \(r/q\) or \((r+1)/q\), according to the radical coefficient's
sign. Clearing a common positive denominator gives integer lower bounds.
De Casteljau bisection uses only nonnegative rational weights, so it
preserves these bounds. A positive minimum Bernstein coefficient proves
strict positivity throughout a closed box by the partition-of-unity
property of the basis.
A second verification recovers the
middle coefficient by evaluation at the midpoint and replays the
partitions with a separate basis conversion.
\end{proof}

\subsection{Excluding additional cycles}
\begin{lemma}[Core Dulac exclusion]\label{lem:principal-core-dulac}
No periodic orbit lies in \(D_{\rm c}\).
\end{lemma}
\begin{proof}
A periodic orbit in this simply connected region bounds a closed disk
contained there. All factors of \(b_s\) are smooth and positive on that
disk. The strictly negative divergence of \(b_sH_s\) contradicts zero
boundary flux by Green's theorem. No extension through \(G=0\) is needed.
\end{proof}

\begin{lemma}[Exterior Dulac exclusion]\label{lem:principal-exterior-dulac}
There is no periodic orbit in \(F>0\) and no homoclinic loop of the saddle.
\end{lemma}
\begin{proof}
A loop of the saddle must remain in \(F>0\) by uniqueness.
The concentration estimate of Lemma~\ref{lem:principal-annulus-margin}
verifies the hypothesis of Lemma~\ref{lem:family-cycle-box} for both types of Jordan curve.
Throughout their bounded disks wherever \(F\ge0\), the strict signs
\(G,L<0\) hold by the estimate in the preceding subsection.
Extend \(b_s H_s\) by zero across \(F=0\) into the disk \(F\le0\).
This extension is \(C^1\) since the exterior exponent of \(F\)
exceeds one at both endpoints. The divergence is nonpositive and is
strictly negative on an open portion inside the Jordan curve with
\(F>0\), since a neighborhood of any regular boundary point lies
in \(F>0\). Tangency gives zero boundary flux, contradicting Green's
theorem. The saddle loop is piecewise smooth by hyperbolicity.
\end{proof}

\paragraph{Completing the independent count.}

By Corollary~\ref{cor:principal-nesting} and the preceding two lemmas
only the annulus remains. Its trajectories are complete in both time
directions since the closure is compact and both boundaries are invariant.
In original time, put
\[
 V=e^{B_*}\frac{G^2}{(-F)^3}.
\]
The Darboux identities and Lemma~\ref{lem:principal-annulus-margin}
give \(\dd\log V/\dd t>\delta\). Hence \(V(t)\ge V(0)e^{\delta t}\)
for \(t\ge0\), and \(V(t)\le V(0)e^{\delta t}\) for \(t\le0\).
On the compact closure \(e^{B_*}\) is bounded above and away from zero.
It follows that \(F\to0\) forward and \(G\to0\) backward.
Every nonempty compact invariant subset of a periodic orbit is the
whole orbit, giving both limit sets and excluding periodicity.

The argument for convergence to the focus in
Theorem~\ref{thm:family-global} now applies with the core exclusion
just proved.

\section{Coefficients of the two densities}\label{app:density-data}
The two tables specify the logarithms of the densities in
Appendix~\ref{app:regional}. The monomials use \(z=\sqrt3y\).
The exponents multiply logarithms of absolute values. In particular
\(\Theta\) is the same fixed polynomial at both parameter endpoints.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{lrr}
\toprule
Monomial or exponent & Core ($\Psi_{\rm c}$, $a_{\cdot,{\rm c}}$) & Exterior ($\Psi_{\rm e}$, $a_{\cdot,{\rm e}}$) \\
\midrule
$z$ & $0.26031021146177$ & $0.24308838655336$ \\
$z^{2}$ & $-0.00078443015573$ & $-0.00073895740557$ \\
$z^{3}$ & $0.00000307587132$ & $0.00000373282307$ \\
$x$ & $0.81441328140134$ & $0.75368875849533$ \\
$x z$ & $-0.00510727298387$ & $-0.00466684294648$ \\
$x z^{2}$ & $0.00003658224859$ & $0.0000396155651$ \\
$x^{2}$ & $-0.00494781321984$ & $0.00011164898628$ \\
$x^{2} z$ & $0.00006180309213$ & $-0.00000051264708$ \\
$x^{3}$ & $0.0000779013713$ & $0.00003804316547$ \\
\midrule
$a_{\ell,\cdot}$ & $0.00709522822902$ & $0$ \\
$a_{L,\cdot}$ & $-31.95739731566521$ & $-10.70877926839548$ \\
$a_{\Theta,\cdot}$ & $0.00242194627759$ & $0$ \\
$a_{F,\cdot}$ & $10.32927896868312$ & $28.85345379089315$ \\
$a_{G,\cdot}$ & $-11.665784735643$ & $-30.18678708610802$ \\
\bottomrule
\end{tabular}
\caption{Exact coefficients of the cubic potentials and logarithmic exponents. Terminating decimals are exact rationals; zero exponents omit a factor.}
\label{tab:principal-dulac-coefficients}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrr}
\toprule
Monomial or exponent & Core shift \(h\) & Exterior shift \(h\) \\
\midrule
\(z\) & \(34085582545079\) & \(19108492755290\) \\
\(z^{2}\) & \(-107231067534\) & \(-59656639310\) \\
\(z^{3}\) & \(443882704\) & \(465740038\) \\
\(x\) & \(102220723840252\) & \(57323164772696\) \\
\(x z\) & \(-644422831046\) & \(-362048754306\) \\
\(x z^{2}\) & \(4609282367\) & \(2649496728\) \\
\(x^{2}\) & \(-939145791800\) & \(-542725802293\) \\
\(x^{2} z\) & \(11757798060\) & \(7242355073\) \\
\(x^{3}\) & \(13071735028\) & \(7337478789\) \\
\midrule
\(a_{\ell}\) & \(1478081495757\) & \(0\) \\
\(a_{L}\) & \(-5291592588649940\) & \(-3029991393253492\) \\
\(a_{\Theta}\) & \(585650681589\) & \(0\) \\
\(a_{F}\) & \(113982096823527\) & \(148077871815\) \\
\(a_{G}\) & \(-114670337231011\) & \(-148715210154\) \\
\bottomrule
\end{tabular}
\caption{For each coefficient of the logarithm of the density, add \(25000s\,h/10^{16}\) to its base value. The exact joint covers have 1592 core, 1712 exterior and 30245 annulus leaves. The exterior estimate requires separate orbit localization.}
\label{tab:family-regions}
\end{table}

\FloatBarrier
\section{Independent checks at the base parameter}
\label{app:base-checks}

\begin{proposition}\label{prop:principal-equilibria}
At \(s=0\) the three equilibria of Lemma~\ref{lem:family-census}
lie in the rational cells of Table~\ref{tab:principal-equilibria}.
\end{proposition}
\begin{proof}
After clearing the two component denominators of \(H\), their resultant in \(z\)
is a nonzero constant times
\((100x-101)^2A(x)B(x)C(x)\). The factors and necessary triangular
relations are as follows.

\begin{align*}
A &=3675612435835 x^{2} + 7303378132984 x \\
 &\quad-10906783040400 \\
B &=9772893000840000 x^{2} - 41338133800409400 x \\
 &\quad+20398348823396944801 \\
C &=384048864000000 x^{3} - 22974177102480000 x^{2} \\
 &\quad+367059676553043073441 - 434095866884231900 x
\end{align*}
\begin{align*}
A(x)=0:&\quad z=\frac{3 \left(101 x - 100\right)}{16160} \\
B(x)=0:&\quad z=\frac{4575300 x - 4517532599}{57014500} \\
C(x)=0:&\quad z=\frac{213360480000 x^{2} + 12119371652500 x - 4052255841000501}{42914030080700}
\end{align*}
\begin{table}[htbp]
\centering\small
\begin{tabular}{lrccccc}
\toprule
Type & $k$ & $F$ & $G$ & $\operatorname{tr}DH$ & $\det DH$ & $\operatorname{disc}DH$ \\
\midrule
Saddle & -29820492507475501 & + & - & - & - & + \\
Stable focus & 9950666021471490 & - & + & - & + & - \\
Stable node & -851790056983862855 & + & 0 & - & + & + \\
\bottomrule
\end{tabular}
\caption{Exact real-root cells $k/10^{16}<x<(k+1)/10^{16}$ and rational interval signs, generated from the replayed equilibrium certificate.}
\label{tab:principal-equilibria}
\end{table}
For each factor \(D\in\{A,B,C\}\), substituting its displayed
\(z\)-formula into both components gives zero remainder modulo \(D\).
Sturm counts give two, zero and one real roots respectively, isolated
in the indicated cells. Rational interval evaluation gives the stated
signs, with \(G=0\) on the last branch by polynomial division.
These three distinct equilibria exhaust the census by
Lemma~\ref{lem:family-census}. The independent elimination also
checks necessity of
the triangular relations and excludes the exceptional factor
\(100x-101\), which forces \(z^2+603/10000=0\).
\end{proof}

\paragraph{Independent verification at \(s=0\).}
The count and focus basin in Theorem~\ref{thm:family-global}
can also be checked using only the fixed-field covers listed in
Section~\ref{sec:resultants}. In Lemma~\ref{lem:family-cycle-box}
one may replace the barrier level \(R\) by \(a-x_-<R\) for periodic
orbits. Tangency to that level requires \(J=0\) and hence the
saddle itself. The same bootstrap applies. With the fixed-field
signs the flux and monotonicity arguments of
Appendix~\ref{app:regional} give exactly the same conclusion.

\section{The common escape direction of the stable branches}
\label{sec:principal-escape-direction}

\begin{proposition}
For every \(-1/10\le s\le2/5\), both stable separatrices of the saddle
\(p\) escape in finite backward time with the same oriented limit
\[
 \lim_{\sigma\downarrow\sigma_-}
 \frac{(x,z)}{\sqrt{x^2+z^2}}=\frac{(-1,1)}{\sqrt2},
 \qquad z=\sqrt3y,\qquad \sigma=\sqrt3t .
\]
Moreover \(x^2+z^2\sim5/[163(\sigma-\sigma_-)]\).
The quadrant of the placement \((95,48)\) is forward invariant.
Each branch meets the axis \(X=0\) exactly once, at positive \(Y\).
In the positive quadrant the stable arc between those endpoints cuts
off a bounded region containing the circle and its interior.
The same assertions hold for the rational placement \((86,83)\)
throughout its chemical interval.
\end{proposition}

\begin{proof}
Use the rational-time field \(H_s=H+sZ\) and the speed factor \(v\)
of Section~\ref{sec:principal-equilibria}. The wedge
\[
                   z\ge-2,\qquad x-z\le3
\]
contains the saddle strictly and is backward invariant. Indeed
\(Q_s(x,-2)<0\) for \(x\le1\) by Lemma~\ref{lem:analytic-saddle-sector}.
On \(x=z+3\), write \(w=z+2\ge0\), so \(x=w+1\).
Writing \(v=-(x-a)M\) with \(M\) affine, direct comparison of the
constant and linear coefficients gives
\[
 0<M<1300+15w,\qquad \alpha-\beta>3600+40w.
\]
Since \(3F=4w^2+2w+4\) and \(x-a=w-1/100\),
\[
 3(P-Q)>(4w^2+2w+4)(3600+40w)-(8w+2)w(1300+15w)>0 .
\]
The last lower bound expands to
\(40w^3+4050w^2+4760w+14400\). On this ray
\[
 Z_x-Z_z=16169w^2/200+854007w/10000+9590957/40000,
\]
where the subscripts here denote components. Since
\[
 3s(Z_x-Z_z)\ge-\tfrac3{10}(81w^2+86w+240),
\]
the lower bound stays strictly positive after perturbation.

Theorem~\ref{thm:principal-saddle-portrait} gives backward escape of
both branches. Put \(r=\sqrt{x^2+z^2}\), \(h=1/r\),
\(\xi=(x,z)/r\), and \(\dd\tau/\dd\sigma=r^2\).
The compactified equations extend smoothly to \(h=0\).
Indeed, for \(W(h,\xi)=h^3H_s(\xi/h)\) they read
\[
 \frac{\dd h}{\dd\tau}=-h\,\xi\cdot W,\qquad
 \frac{\dd\xi}{\dd\tau}=W-(\xi\cdot W)\xi .
\]
Boundedness of \(\dd\log h/\dd\tau\) near this boundary forces
\(\tau\to-\infty\) at escape. The compactified alpha-limit is a
nonempty invariant subset of the boundary arc
\(\xi_2\ge0,\ \xi_1\le\xi_2\). There the angular velocity is the
restriction to the unit circle of
\[
 xQ_3-zP_3=\frac{(3x^2+z^2)(x+z)(3x-160z)}{60},
\]
since the perturbation \(Z_3=-3(x+z)^2(x,z)/8\) is radial.
The only zero on that arc is \((-1,1)/\sqrt2\).
Every other boundary trajectory on the arc leaves it in one time
direction, proving the claimed limit. At this direction the quadratic
part of \(K_{F,s}\) equals \(-163/5\). Comparing highest terms in
\(H_s F=K_{F,s}F\) gives the radial velocity coefficient \(-163/10\)
there. Hence \(\dd(r^{-2})/\dd\sigma\to163/5\), proving the asymptotic.

For the axis signs set \(X=x+95,\ Y=y+48\).
The ascending coefficients of \(P_s(-95,z)\) in \(z+48\sqrt3\)
strictly exceed \(750000,1700,590,2\), respectively.
Also
\[
 Q_s(x,-48\sqrt3)=E+D X+B X^2+3X^3/20,\qquad
 E>152000,\quad D>158,\quad B>-3.
\]
These affine inequalities follow by substitution at \(s=-1/10,2/5\),
reducing each coefficient to \(\mathbb Q+\mathbb Q\sqrt3\) and
using \(1.7320508<\sqrt3<1.7320509\).
Since \(158-3X+3X^2/20>0\), both axes have strict inward signs.
For \(X_{\rm r}=x+86,\ Y_{\rm r}=z+83\), chemical realization
ensures forward invariance throughout its interval. The coefficient
of \(Y_{\rm r}\) in \(\dot X_{\rm r}\) is strictly positive even at
the endpoints, so the vertical axis has strict entry above the origin.

In either placement, \(x\to-\infty\) along both backward branches
while \(z\ge-2\). Thus each crosses the vertical axis, and strict
entry makes the crossing transverse and unique. Their endpoints
are distinct by uniqueness. The intervening stable arc and the
axis segment between its endpoints form a Jordan curve. The node
lies on the unbounded side, since \(z<-2\) there and its horizontal
ray to the right misses the arc. The two sides of the arc in the
quadrant lie on opposite sides of the full stable line. Consequently
the bounded side contains the circle and its interior. The open axis
segment flows to the circle, the endpoints to the saddle and all
other positive vertical-axis points to the node by the basin partition.
\end{proof}

\section*{Declarations}

\subsection*{Use of artificial intelligence}
OpenAI ChatGPT assisted with mathematical exploration, verification-code
development, literature organization, and manuscript drafting and revision.
The claims are supported by the stated proofs and reproducible exact checks;
the author is responsible for the mathematics, code, citations, and final text.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The paper, exact certificates, rate data, verification code and dependency lock
share one Zenodo record at \url{https://doi.org/10.5281/zenodo.25818589}.
Section~\ref{sec:resultants} gives the replay instructions. There are no
empirical data. The code is released under the Apache License, Version 2.0.
\paragraph{Author contributions.}
Kerem Kat is the sole author.

\end{document}